\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,booktabs,xcolor,fancyhdr,tikz,needspace,microtype}
\definecolor{sea}{HTML}{006862}
\definecolor{ink}{HTML}{192F42}
\definecolor{rust}{HTML}{963F1F}
\definecolor{mist}{HTML}{EDF5F4}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Graph Balancing},pdfauthor={Klaus Jansen}}
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}
\newcommand{\chapterstart}[2]{\clearpage\markboth{#1}{}\section{#2}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\OPT}{\operatorname{OPT}}

\newcommand{\txt}[1]{\par\Needspace{3\baselineskip}\noindent\textbf{\color{sea}#1}\quad}
\newcommand{\note}[1]{\par\medskip\noindent\begingroup\setlength{\fboxsep}{9pt}\colorbox{mist}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{#1}}\endgroup\par\medskip}

\allowdisplaybreaks[1]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{theorem}[thm]{Theorem}
\usetikzlibrary{positioning,arrows.meta,calc}
\newcommand{\partguide}{\clearpage\begingroup\small\setlength{\parskip}{0pt}\tableofcontents\endgroup\clearpage}
\newtheorem{headline}{Theorem}

\begin{document}
\thispagestyle{empty}
{\sffamily\bfseries\color{sea}PAPER II\hfill RESEARCH DRAFT\quad / \quad 2 JANUARY 2027\par}
\vspace*{5mm}
{\LARGE\bfseries\color{ink}Graph Balancing\par}
\vspace{2mm}
{\large\color{sea}A strongly polynomial \(5/3\)-approximation\par}
\vspace{3mm}
{\large Klaus Jansen\par}
\vspace{3mm}\hrule\vspace{2mm}
\paragraph{Problem.} Each job \(j\) has a nonnegative rational weight \(w_j\) and one or two eligible machines. We represent the job by an edge between its eligible vertices, or by a loop for a fixed choice. An orientation assigns the job to its head. We minimize the maximum incoming load, counting loops once. Write \(\OPT\) for the minimum and \(|I|\) for the binary input length. Parallel edges are allowed.

\paragraph{Main result.} A configuration at a machine is a set of eligible jobs fitting within a trial height. Let \(T_{\rm conf}\) be the smallest height admitting local distributions on configurations which cover each job in total probability at least one. We construct an orientation of height at most
\[
                        \frac53 T_{\rm conf}\le\frac53\OPT.
\]
The number of arithmetic operations is polynomial in the numbers of vertices and edges, independent of weight precision. Intermediate numbers have encoding length polynomial in \(|I|\).

\paragraph{Dependence on the largest weight.}
Writing $w_{\max}$ for the largest two-choice weight, Section~\ref{sec:saving} improves the bound in strongly polynomial time by $10^{-9}(T_{\rm conf}-w_{\max})$. Theorem~\ref{saving:ties} gives necessary local patterns for equality. Section~\ref{nine:section} gives height at most fourteen whenever the configuration LP for integer weights is feasible at nine. Section~\ref{twelve:section} gives a computer-assisted bound of nineteen at height twelve with a restriction on how jobs of weights five and twelve meet.

\paragraph{How sharp is the method?}
For a specified vector of marginals, even one obtained from optimal orientations, no rule based only on the edge weight and the marginal at its endpoint can guarantee a smaller constant by the consecutive-slot construction. Section~\ref{sec:universal} proves this even when one may choose the rule, the order and the matching after seeing the vector. Section~\ref{sec:forced} also rules out a better uniform ratio when the algorithm can choose any optimal configuration LP solution. For an $8/5$ guarantee, some tiny jobs with equal marginal would need lengths differing by nearly $1/5$.

\paragraph{Idea.} A tiny fractional share of a large job can expose a machine to the whole job in a matching. We change both endpoint shares before building the matching. To bound the resulting loads we keep track of the space left for small jobs conditional on the larger jobs present. The proof of the operation bound then compresses all weights while preserving the comparisons used by the algorithm.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{Introduction and main results}
\markboth{Main results}{}
{\Large\sffamily\bfseries\color{ink}Introduction and main results\par}\medskip

Each edge represents a job and its head is the machine receiving that job. An orientation is feasible at height $T$ if every vertex receives weight at most $T$. The configuration threshold $T_{\rm conf}$ allows local distributions on feasible incoming edge sets, requiring each edge to be covered in total probability at least one.

\paragraph{Earlier bounds.}
Ebenlendr, Kr\v{c}'al and Sgall~\cite{eks} gave a polynomial $7/4$ approximation and proved hardness below $3/2$. Jansen and Rohwedder~\cite{jr} obtained a configuration LP bound below $7/4$ by local search. Here we study an algorithm that actually returns the orientation, including its dependence on the encoding of weights.

\begin{headline}[Constructing the orientation]
For arbitrary nonnegative rational weights there is a deterministic strongly polynomial algorithm that constructs an orientation of maximum incoming load at most
\[
                (5/3)T_{\rm conf}\le (5/3)\OPT .
\]
Loops and parallel edges are allowed.
\end{headline}
Theorem~\ref{polytheorem} gives the bit-polynomial bound. Theorem~\ref{seriesstrong} establishes the stronger operation count. The proof changes the fractional lengths at both ends of an edge before forming consecutive slots. A weight reduction preserves the comparisons needed by the algorithm.

\begin{headline}[Dependence on the largest two-choice job]
For positive rational weights let $w_{\max}$ be the greatest two-choice weight, or zero if there is none. A strongly polynomial algorithm attains
\[
  \frac53 T_{\rm conf}-10^{-9}(T_{\rm conf}-w_{\max}).
\]
\end{headline}
The saving in Theorem~\ref{saving:th} vanishes at $w_{\max}=T_{\rm conf}$. At integer scale, Theorems~\ref{nine:th} and~\ref{twelve:th} give height fourteen at LP height nine and, under the latter theorem's restriction $b=0$, nineteen at twelve.

\begin{headline}[Choosing the LP solution]
For every $\varepsilon>0$ there is a connected simple bipartite graph with three weights on which every optimal configuration LP solution, every complementary scalar length rule of Section~\ref{sec:forced}, every order and every covering slot matching give height at least $(5/3-\varepsilon)\OPT$.
\end{headline}
Take $K\ge\max\{3,20/\varepsilon\}$ in Theorem~\ref{forced:th}. Theorem~\ref{forced:robust} quantifies how much the lengths of tiny jobs with equal marginals must differ to escape this obstruction.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{Comparison with earlier rounding methods and Paper I}
{\Large\sffamily\bfseries\color{ink}Comparison with earlier rounding methods and Paper I\par}
\paragraph{Constructing an orientation.}
Ebenlendr, Kr\v{c}\'al and Sgall~\cite{eks} achieved $7/4$ in polynomial time. Jansen and Rohwedder~\cite{jr} bounded the configuration LP gap by $1.749$ using local search. D'Ambrosio~\cite{da} gave a polynomial-time $(7/4-10^{-8})$-approximation and a Lean verification of the rounding guarantee for feasible rational LP inputs. His algorithm changes the fraction of a job according to its weight and marginal, forms unit slots and bounds the largest weight available in each slot. We use these ideas as well.

Our analysis also tracks the remaining capacity conditional on the larger jobs present. For the ordered list of small jobs, a witness records which job is first absent. Lemma~\ref{oracle} explains why a failed trial certifies infeasibility of the full configuration LP even though the required list depends on the marginals. Theorem~\ref{seriesstrong} then preserves the final load comparisons under weight compression. These steps give the guarantee against $T_{\rm conf}$ and the strongly polynomial operation count.

\paragraph{What can better matching accomplish?}
Shavit~\cite{shavit1,shavit2} analyzes the $11/6$ guarantee of Wang and Sitters~\cite{ws}. Even an optimal completion by matching can have ratios approaching $11/6$ when the starting solution is allowed to vary adversely. In Theorem~\ref{forced:th} the algorithm may choose the optimal configuration LP solution itself, the complementary scalar functions, the orders and the matching. The obstruction holds for all those choices. Its examples have $\OPT/T_{\rm conf}=1+1/(6K)^2$, tending to one. Thus this result concerns the rounding method and gives no lower bound of $5/3$ on the LP gap.

\begin{headline}[Separation from three choices]\label{sepGB}
Let $G_k$ be the supremum of $\OPT/T_{\rm conf}$ over finite instances with positive rational weights, positive threshold and at most $k$ eligible machines per job. Together with Theorem A of Paper I~\cite{paperI}, Theorem A here implies
\[
 G_2\le\frac53<\frac{27}{16}\le G_3,\qquad G_3-G_2\ge\frac1{48}.
\]
\end{headline}
\begin{proof}
Every two-choice instance admits an orientation of height at most $5T_{\rm conf}/3$. Its optimum is at most this height. Paper I supplies three-choice instances with ratios $(27r+5)/(16r+3)$ for all positive integers $r$. The first ratio is $32/19>5/3$ and the sequence converges to $27/16$. Taking suprema gives the result.
\end{proof}
This deduction uses only the universal upper bound proved here and the explicit family in Paper I. Neither proof depends on the separation. A larger gap example common to the two classes would still obey the two-choice upper bound.

\partguide
\section{Introduction}\label{intro}
Ebenlendr, Kr\v{c}\'al and Sgall~\cite{eks} obtained the \(7/4\) approximation and hardness below \(3/2\). Jansen and Rohwedder~\cite{jr} bounded the configuration LP gap by \(1.749\) using local search. The guarantee here improves the constructive bound and the relaxation bound for arbitrary edge weights.

Asahiro et al.~\cite{asah} also established hardness below \(3/2\), with the opposite orientation convention. Wang and Sitters~\cite{ws} give \(11/6\), and Huang and Ott~\cite{ho} give a combinatorial \(5/3+4/21\) guarantee. The feature used here is that a marginal is changed before slot matching. The additional conditional constraints control the loss from that change when the first job is very large.

\paragraph{A four-machine example.}
Take a square with four edges of weight \(1/2\) and both diagonals of weight one. The two diagonal heads are adjacent. Their connecting side forces one of them to have load at least \(3/2\). Direct the sides cyclically to meet this bound. At each vertex a local distribution can take its diagonal half the time and both incident sides the rest of the time. This covers every edge with total probability one. A unit edge forces \(T_{\rm conf}\ge1\). Hence the ratio is exactly \(3/2\) on this example.

\paragraph{The two comparisons.}
The square explains the relaxation. The lower bound in Section~\ref{sec:universal} has a different purpose. Its witnesses have $\OPT=T_{\rm conf}=1$, so all loss occurs after a particular feasible vector has been supplied. The following appendices isolate settings in which a stronger threshold test is possible. Appendix~\ref{ch:Six} treats codes up to six, Appendix~\ref{ch:Intervals} treats one interval of light weights, and Appendices~\ref{ch:Reservations} and~\ref{ch:Trees} use restrictions on the incident jobs and heavy components.

\paragraph{Execution order.}
For the strongly polynomial implementation, first compress the positive weights by Section~\ref{sec:comp-round}. Apply the integer trial search of Section~\ref{basics} and the rounding algorithm of Section~\ref{poly} to those weights. Return the resulting orientation on the original instance. Section~\ref{calc} proves the local inequality needed by the algorithm. Its case distinctions are for the proof only.
\chapterstart{Preliminaries}{From a trial value to a schedule}\label{basics}
All decimal constants in the proofs are exact rationals. A trial value $T>0$ is a proposed upper bound on the optimum. Unless we give unscaled integer sizes, divide all sizes by $T$. A loop contributes to the \emph{fixed load} $f_v$ of its machine. We can handle an edge whose direction we have already chosen in the same way. Reject a trial if a job or a fixed load exceeds one. A \emph{comparison} will mean an orientation or schedule of height at most one consistent with the decisions made so far.

\subsection{Trials and the danger of assuming monotonicity}
\begin{lem}[Search for the value]\label{bisection}
Suppose every trial either returns a schedule of height at most $\alpha T$ in the original units, or certifies that $\OPT>T$. A polynomial number of trials suffices to obtain an $\alpha$-approximation.
\end{lem}
\begin{proof}
Multiply all weights by the product of their denominators. The bit length of the product is at most the sum of their bit lengths plus one. Every attainable makespan is now integral. If there are no positive jobs, return any legal schedule. Otherwise start with lower endpoint zero and upper endpoint the sum of the weights. Any legal schedule works at the latter endpoint. Maintain the following two facts.
\begin{enumerate}
\item The lower endpoint is strictly below $\OPT$.
\item At the upper endpoint $u$ we have kept a schedule of height at most $\alpha u$.
\end{enumerate}
Test the integer midpoint while an integer lies strictly between the endpoints. On failure increase the lower endpoint. On success store the answer and decrease the upper endpoint. The interval length at least halves up to rounding. When $u$ is one more than the lower endpoint, integrality gives $u\le\OPT$. Rescale the saved schedule.
\end{proof}
A trial may succeed below the optimum. In the square in Section~\ref{intro}, an algorithm with factor $3/2$ can succeed at trial one. The proof uses the meaning of a failure only.

\txt{When a promise depends on the optimum.}
For a promise concerning which edges are heavy, split the positive integer trials at the values $2w_j$. Inside each resulting interval the heavy set is fixed, including the convention that equality makes an edge ordinary. Check the promise on each interval. If the feasibility test within an interval is monotone, find its first success by bisection. More generally, if the trial must succeed for every $T\ge\OPT$ within a promised interval, use the same two-endpoint proof with the integer just before the interval as the initial lower endpoint and test the upper endpoint first. Skip an interval whose upper endpoint fails. Success at equality is essential here because the upper endpoint could equal $\OPT$. In the interval containing $\OPT$ the initial lower endpoint is valid. In all other intervals simply keep any answers obtained. Choose the best actual schedule. This procedure never requires the optimum as input.

\subsection{Configurations, fractions and local probabilities}
A \emph{configuration} at $v$ is a subset of its eligible jobs that can be placed there together, with total size at most $1-f_v$. Jobs already included in $f_v$ are excluded. At each vertex choose a probability distribution $\lambda_{v,C}$ on its configurations. The \emph{marginal} of a job $j$ at $v$ is
\[
 x_{vj}=\sum_{C\ni j}\lambda_{v,C}.
\]
The configuration linear program (LP) asks for nonnegative probabilities summing to one at each vertex and $\sum_{v\in\Gamma(j)}x_{vj}=1$ for each remaining job. If the sum were merely required to be at least one, delete excess occurrences by splitting a configuration and removing $j$ in one piece. Other marginals do not change. Denote the least feasible threshold in original units by $T_{\rm conf}$. A comparison gives a point mass at each vertex, hence $T_{\rm conf}\le\OPT$. The distributions need not come from one joint experiment. We use expectations only at one machine at a time unless we explicitly construct a joint distribution.

\subsection{Rounding lengths by matching}
We use the slot construction of Shmoys and Tardos~\cite{st}.
For each eligible pair choose a length $y_{vj}\ge0$ so that the lengths of each job sum to one. The choice $y=x$ is the simplest one. At each machine place its positive lengths consecutively from zero, in nonincreasing order of job size, breaking ties by job index. The intervals $[i,i+1)$ for integers $i\ge0$ are the \emph{slots}. Keep only nonempty slots. The \emph{peak} of a slot is the largest job size meeting it in positive length. In particular, a job ending exactly at $i$ cannot use the slot starting at $i$.
\begin{lem}[Slot matching]\label{match}
There is a polynomial-time assignment that uses each slot at most once and places a job only in a slot it overlaps. At each machine the assigned load is at most its peak sum. For ordinary lengths $y=x$, the peak sum is at most the fractional load plus the largest positive-length size.
\end{lem}
\begin{proof}
Make a bipartite graph between jobs and slots. Put the length of their overlap on each incidence. The total is one at a job and at most one at a slot. Summing over any set of jobs shows that it has at least as many neighboring slots as jobs. For completeness, start from an unmatched job and follow unused edges to slots, then matched edges back to jobs. If no free slot can be reached, every reachable slot is matched to a distinct reachable job other than the start. All neighbors of the reachable jobs are reachable, contradicting the count. Otherwise invert the matched and unmatched edges along the path. This increases the number of matched jobs by one. Repetition covers all jobs.

Each matched job has size at most its slot peak. The slot preceding any slot after the first is full and every job in it has size at least the next peak. Its area, the sum of size times overlap, therefore pays for that next peak. Adding across distinct preceding slots proves the last assertion.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=4.2cm,y=3.1cm]
\foreach \a/\b/\v/\lab/\c in {0/.65/.5/A/sea,.65/1.45/.36/B/ink,1.45/2.2/.22/C/rust}{
\fill[\c!17] (\a,0) rectangle (\b,\v);
\draw[thick,\c] (\a,0)--(\a,\v)--(\b,\v)--(\b,0);
\node at ({(\a+\b)/2},{.50*\v}) {$\lab$};}
\draw[->] (0,0)--(2.48,0) node[right]{length};
\draw[->] (0,0)--(0,.72) node[above]{size};
\foreach \x in {1,2}{\draw[densely dashed,ink] (\x,0)--(\x,.61);\node[below] at (\x,0) {$\x$};}
\foreach \x/\v in {0/.50,1/.36,2/.22}{\fill[sea] (\x,\v) circle[radius=1.6pt];\node[above right,sea] at (\x,\v){$\v$};}
\end{tikzpicture}
\end{center}
Here the lengths are $.65,.80,.75$. The second slot starts inside $B$ and the third inside $C$. The peak sum is $1.08$, while the area is $.65\cdot .50+.80\cdot .36+.75\cdot .22=.778$. The last two peaks cost $.58\le.778$. A single job can meet two slots but can open only one since its length is at most one.

\Needspace{12\baselineskip}\txt{Costs and distributions.}
We also need integral matchings whose cost is at most the fractional cost. There are at least as many slots as jobs. Add dummy jobs of size zero to fill the spare slot capacities, splitting a dummy across slots as needed. The number of dummies is the integer difference between the two side sizes. The square matrix now has row and column sums one. Find a perfect matching of positive entries by the preceding argument. Subtract the smallest entry on it from each matching edge. All row and column sums decrease by the same amount, and an entry disappears. Repeat until the matrix vanishes. The subtracted amounts sum to one and give a distribution on perfect matchings reproducing each entry. Some member costs at most the fractional average. There are only polynomially many iterations. One can also minimize a linear cost directly by a minimum-cost flow.

\txt{An alternative expression for peaks.}
Let $Y(c)$ be the sum of the lengths of jobs of size at least $c$. They form a prefix. It intersects precisely $\lceil Y(c)\rceil$ slots. Integrating a step function counts the height of each peak once, so
\[
                   P=\int_0^\infty \lceil Y(c)\rceil\,dc .
\]
This notation is just shorthand for a finite sum. Split the integral at the distinct job sizes and multiply each interval length by its constant count. It will let us analyze the polynomial rounding rule without describing a particular matching.

\chapterstart{Polynomial rounding}{A polynomial algorithm for arbitrary weights}\label{poly}

\begin{thm}\label{polytheorem}
There is a deterministic polynomial-time algorithm constructing a Graph Balancing orientation of height at most $(5/3)\OPT$. Moreover, the configuration threshold satisfies $\OPT\le(5/3)T_{\rm conf}$.
\end{thm}

\txt{Why change lengths?}
If the first job at a machine has size one, Lemma~\ref{match} allows load two. The problem is that the first job may open a slot with only a tiny fraction. Giving that job zero length at this endpoint eliminates the peak. The opposite endpoint must receive length one, however, and making the same change to many small jobs can open a new slot there. The rule below balances these two effects.

\txt{Six steps of the algorithm.}
\begin{enumerate}
\item Divide by a trial value and charge the loops.
\item At each vertex record exactly which jobs larger than $1/7$ are present. There are at most six in a configuration. Record the smaller jobs by conditional fractions.
\item Change each marginal to a length, using the same scalar formula at both ends.
\item Check an additional ordered list of the small jobs that have positive length. Find a point passing both checks by the separation procedure below.
\item Match the jobs to the resulting slots. The only lengthy part of the proof is a bound on the peak sum for a single vertex.
\item Find the trial by Lemma~\ref{bisection}.
\end{enumerate}

\txt{Three size boundaries.}
The threshold $1/7$ controls the size of the LP. The threshold $1/3$ limits how many larger jobs can fit together. The threshold $1/2$ limits how many heavy jobs a single vertex can take. The first is a representation choice, the latter two are capacity facts. The letter $m$ in the following formulas is a small numerical constant local to this rule.

\subsection{The trial algorithm}
Divide weights by a positive trial $T$. Set aside zero jobs. Charge the loops to their endpoints and write $f_v$ for their sum at $v$. Reject if any job or loop load exceeds one. Subsequent sums range over nonloop jobs. For each job $e=uv$ use nonnegative $x_{ue},x_{ve}$ summing to one.

\txt{The relaxation.} At $v$ list all subsets $C$ of its incident jobs of weight individually above $1/7$ and total weight $w(C)\le1-f_v$, including the empty set. Require a probability distribution $p_C$ on this list. Each job above $1/7$ must have marginal $x_{ve}=\sum_{C\ni e}p_C$. For each job of weight at most $1/7$ use variables $0\le z_{Ce}\le p_C$ subject to
\[
  \sum_C z_{Ce}=x_{ve},\qquad
  \sum_{e:\,w_e\le1/7}w_e z_{Ce}\le p_C(1-f_v-w(C)).
\]
Also impose $z_{Ce}=0$ whenever $w_e>1-f_v-w(C)$. For $p_C>0$, $z_{Ce}/p_C$ is the conditional fraction of job $e$ in configuration $C$. A schedule at one supplies point masses, so infeasibility certifies $\OPT>T$. Summing gives $f_v+\sum w_e x_{ve}\le1$.

\txt{What the conditional fractions record.}
For example, a job of weight $.94$ can occur with a job of size $.04$ but cannot occur with a job of size $.08$. If the large job has probability $.7$, every $.08$ job has marginal at most $.3$. An inequality on the average load alone would miss this restriction.

\txt{The length rule.} We use these constants throughout.
\[
 \begin{gathered}
 t=1/3,\quad d=1/15,\quad g=1-2d=13/15,\quad D=d/g=1/13,\\
 a=d+g/3=16/45,\quad r=g/3=13/45,\quad
 e=1/80,\quad m=1/234,\quad k=1/3+2m=40/117,\\
 a_0=a-mg=19/54,\quad r_0=r+2mg=8/27.
 \end{gathered}
\]
For a marginal $x$ put $X=(x-d)/g$ and $F(x)=(x-a_0)/r_0=e+(1-2e)(x-a)/r$. A job of weight $w\le t$ is soft. Jobs above $t$ are hard, subdivided into medium jobs up to $1/2$ and heavy jobs above $1/2$.

\txt{Deriving the affine parameters.}
The capacity cutoffs do not determine the tuning parameters. Fix the discarded tail \(d\) and rescale the remaining width \(g=1-2d\). In this coordinate the first third ends at \(a=d+g/3\) and the central third has width \(r=g/3\). To start the heavy branch just above \(a\) at height \(e\) and end just below \(1-a\) at \(1-e\), the slope must be \((1-2e)/r\). Thus the reciprocal slope is \(r_0=r/(1-2e)\) and the zero is \(a_0=a-er_0\). This forces
\[
 m=\frac{er_0}{g}=\frac{e}{3(1-2e)},\qquad
 k=\frac{r_0}{g}=\frac13+2m,\qquad X=\frac13-m+kF(x).
\]
In particular \(m\) and \(e\) are not independent. The choices \(d=1/15\) and \(e=1/80\) are sufficient for the inequalities in Section~\ref{calc}. We do not claim uniqueness. The cutoff \(1/7\) also enters the last soft-job estimate there, so decreasing the number of enumerated jobs would require revisiting that estimate.

At $x>1/2$ use reflection $y_w(x)=1-y_w(1-x)$. For $x\le1/2$ a heavy job has length zero if $x\le a$ and $F(x)$ otherwise. For $w\le1/2$ put
\[
 b_0=\min(w,t),\quad B=1/2-w,\quad K=\max\{0,DB-(t-w)_+\},
\]
\[
 Q=1-w(1-X)/b_0,\qquad c_+=\max(c,0).
\]
Compute $S$ and then the length.
\[
 S=\min\{Q,(b_0Q-K)/(b_0-3K)\},
\]
\[
 y_w(x)=\begin{cases}
  \max\{0,S\}& w\le t,\\
  \max\{0,S,\min(F(x)+3B/5,\max(F(x),e+3B/5))\}&t<w\le1/2.
 \end{cases}
\]
The symbol $c_+$ means the positive part of any real number $c$. Here $K=0$ at $w\le w_*=23/72$, and otherwise $b_0>3K$. All lengths on the lower half are in $[0,1/2]$, with $y_w(1/2)=1/2$. Indeed $Q\le X\le1/2$ on this half, $F(1/2)=1/2$ and $e+3B/5\le9/80$ in the medium case. At the midpoint the soft branch has $Q=1/2$ and its second candidate is at least $1/2$. The medium branch contains the candidate $1/2$ there. Consequently the two lengths of any job sum to one.

\txt{How to evaluate the rule.}
For $w\le w_*$ the formula is just $y=\max(0,X)$ on the lower half. For a heavy job on that half we discard $x\le16/45$ and use the affine function $F$ above this point. Only the intervening weights need the full minimum and maximum. At $w=1/4$ and $x=1/4$ the length is $(1/4-1/15)/(13/15)=11/52$. The other end gets $41/52$. At the same marginal a unit job instead gets zero.

\txt{A stronger relaxation for ordered lists.} At each vertex order the positive-length jobs of weight at most $1/7$ by decreasing weight, with ties broken by index. We require a refinement of the distribution on $C$ for this list. Split each atom according to the first absent job on the list, including a possible outcome in which all are present. Before the specified absence, each listed job must be fully present on that atom. The first absent job must have fraction zero. All other fractions are governed by the same constraints as before. This is a linear system for any fixed list, with $O(1+\deg(v))$ times the size of the original local system. It remains valid for integral orientations, for any ordered subset.

For a list $a_1,a_2,a_3$ the four possibilities are omission of $a_1$, presence of $a_1$ and omission of $a_2$, presence of $a_1,a_2$ and omission of $a_3$, or presence of all three. Every later job remains fractional in the first three cases. This description uses only a linear number of outcomes even for a long list.

\subsection{Separation when the required list depends on the point}
The list is determined only after computing the lengths. Our algorithm must therefore find a point together with a witness for its own list. Insisting on a witness for every list would solve a stronger problem.

\begin{lem}[Early acceptance]\label{oracle}
In time polynomial in the binary trial input one can either find marginals with the basic constraints and local witnesses for their required lists or certify that the full configuration LP is infeasible at the trial value.
\end{lem}
\begin{proof}
We first specify a fixed polytope.
Write \(x\) for the entire marginal vector. Include the box \(0\le x\le1\) and the endpoint equations. Intersect the basic projection with the projections for every vertex and every ordered subset of its small jobs. Call this intersection \(P\). Each system has private auxiliary variables. Only \(x\) is shared. In particular a witness at one vertex need not determine the refinement for a different list.

Every full configuration solution gives a point in \(P\). First thin the local configurations to equality of total coverage by deleting excess job occurrences, splitting probability masses as needed. Group outcomes by the enumerated set and then by the first absence in the prescribed list. The masses and the inclusion masses satisfy the stated constraints. This argument works for each list without changing \(x\).

\paragraph{Encoding of cuts.}
A fixed local system, after replacing equalities by two inequalities and including all variable bounds, has the form
\(A x+Bz\le c\). Its dimensions and coefficient bit lengths are bounded by polynomials in the trial input uniformly over all lists. Farkas' lemma gives the inequalities
\[
 y^{\mathsf T}A x\le y^{\mathsf T}c,\qquad
 y\ge0,\quad B^{\mathsf T}y=0,\quad {\bf1}^{\mathsf T}y=1.
\]
If the multiplier set is empty there is no obstruction. Otherwise its vertices suffice, by linearity and boundedness. Clearing denominators and applying the determinant bound to a basis gives polynomial bit length for each such vertex, hence for its projected cut. More explicitly, for an integer basis of order \(b\) with entries of absolute value at most \(2^l\), each determinant is at most \(b!2^{bl}\) in absolute value. Row clearing adds at most the sum of the input bit lengths in a row. These bounds supply a common polynomial description-length bound per inequality independently of the number of lists.

\paragraph{What a query does.}
Check the box, endpoint equations and basic systems. Then apply the length rule exactly, sort the required lists with the fixed tie rule and test just those systems. For an infeasible system maximize \(y^{\mathsf T}(Ax-c)\) over the normalized multipliers, taking an optimal vertex. The positive optimum supplies a strict cut valid on \(P\). A vertex can be selected by successive coordinate minimization on the optimal face. Feasible systems supply rational witnesses. These are polynomial-size LP computations at polynomial-bit queries.

\paragraph{Why the call bound applies.}
Use rational strong feasibility for well-described polyhedra via strong separation~\cite[Section 6.4]{gls}. For the proof only, complete the query routine into an exact separation oracle for \(P\). It first performs the tests above, returning the identical cut with fixed tie breaking on failure. On a pass it tests all remaining systems before declaring membership. The completion can be slow, but has the same output-length bound. The oracle theorem bounds the number of calls, query sizes and work outside the oracle, including for a lower-dimensional or empty \(P\).

Run the feasibility procedure only up to the first pass. Every preceding response and hence every query through that pass agrees with the completed run. The same polynomial bound therefore applies to this prefix. On a pass keep the witnesses and stop, even if the point lies outside \(P\). If a feasible point is returned without a query, test it once more. If the run reports emptiness without a pass, it agrees throughout with the completed run, so \(P\) is empty. The inclusion proved above certifies infeasibility of the full LP. At no time does the implemented procedure enumerate the remaining lists.
\end{proof}

\txt{Matching.} At each vertex order positive lengths by nonincreasing weight, breaking ties by index. Lay them out consecutively from zero, cutting at the positive integers. A job may use any slot it meets over a positive length. Its overlaps give a fractional matching covering it, with each slot used at most once in total. Every set of jobs thus has at least as many neighboring slots as jobs. Hall's theorem and an augmenting path algorithm give a covering matching. Assign each job to the owner of its slot. It suffices to bound the sum $P$ of the peaks plus the loop load at every vertex.

\begin{lem}[Local peak bound]\label{localbound}
Suppose the fractions at one vertex satisfy the configuration and conditional constraints in this section and the ordered refinement for the positive-length small jobs. The sum of the fixed load and all peaks of the rule above is at most $5/3$.
\end{lem}
Section~\ref{calc} gives the full proof, including the case of only one very large opening. Postponing it lets us finish the algorithm and see why the constant is natural.

\begin{proof}[Proof of Theorem~\ref{polytheorem} using the local bound]
Every comparison passes every list test, by using its actual jobs with probabilities zero or one. More generally, if the full LP is feasible at the trial, remove any excess job coverage and group the configurations as in Lemma~\ref{oracle}. This gives one common marginal vector, even though different lists can have different witnesses. Thus a failed test implies $T<T_{\rm conf}\le\OPT$. Upon acceptance the lengths sum to one per job. Lemmas~\ref{match} and~\ref{localbound} give height at most $5/3$ at every vertex, independently of the choice of covering matching. The rational LPs, the separation procedure and the matching take polynomial time. Lemma~\ref{bisection} gives the first assertion.

At threshold $T_{\rm conf}$ a full local configuration distribution can be grouped by its jobs above $1/7$ and then by its first missing small job on any prescribed list. This supplies every needed conditional constraint. Applying the same matching argument proves the second assertion without having to optimize the full configuration LP.
\end{proof}

\txt{A star attaining the bound.} At the center take a unit job with probability $p=a+10^{-5}$. In its absence take twelve jobs of weight $1/12$ each. Jobs not taken go to their private leaves. The unit length is $e+(1-2e)10^{-5}/r$ and the smaller jobs have length $(1-p-d)/g$ each. The total is strictly between eight and nine. Thus the peak sum equals $1+8/12=5/3$. The mixture consists of orientations of load at most one.

\chapterstart{Proof of the local bound}{The local calculation for the polynomial algorithm}\label{calc}

We now prove Lemma~\ref{localbound}. Return to the lengths of Section~\ref{poly}. All statements in this section concern one machine. In particular $P$ denotes the sum of its peaks. The aim is to prove $f+P\le5/3$. The many constants are needed only here.

\txt{How to follow the proof.}
The area argument of Lemma~\ref{match} would charge the peak of a slot to the full slot before it. With transformed lengths this area can exceed the allowed fractional load. We replace area by the load carried on a carefully chosen part of the configuration distribution. Deleting mass $d$ reduces the marginal of each job by at most $d$. Dividing what is left by $g$ makes the new lower bound on that marginal exactly $X$. This is the reason for the affine change of variables.

\begin{center}
\begin{tabular}{@{}p{.30\linewidth}p{.61\linewidth}@{}}
\toprule
Step & Quantity to check\\ \midrule
All jobs & Which lengths have area above $wX$, and by how much?\\
All lists & Inequalities (2) and (3) charge the peaks to a few openings and to the remaining fractional load.\\
First size at most $2/3$ & At most three expensive openings remain. Bound their combined cost using (8) for three and (15) for two.\\
First size above $2/3$ & At most two hard peaks remain. We use residual capacity conditional on the first job and the simultaneous prefix estimate (J).\\
\bottomrule
\end{tabular}
\end{center}

\txt{Notation for this section only.}
We reproduce the constants to make the numerical estimates easy to check.
\[
\begin{gathered}
 t=1/3,\quad d=1/15,\quad g=13/15,\quad D=d/g=1/13,\quad
 a=16/45,\quad r=13/45,\\
 e=1/80,\quad m=1/234,\quad k=1/3+2m=40/117,\quad
 a_0=19/54,\quad r_0=8/27,\quad w_*=23/72.
\end{gathered}
\]
The three variables of a job are its original marginal $x$, the transformed marginal $X=(x-d)/g$ and the length $y$. They have different roles. Capacity controls $x$, the deletion argument controls $X$, and slot boundaries use $y$. A hard job has $w>t$, a soft job has $w\le t$. A hard job is medium if $w\le1/2$ and heavy otherwise. We write $\mathbf1_E$ for one when condition $E$ holds and zero otherwise. The constants above do not change between cases.

\subsection{Local accounting}
Analyze a fixed vertex and omit its subscript. Its fixed load $f$ can be split into jobs of weight at most $1/7$ with marginal one. They have length one. Inserting a length-one job increases the sum of peaks by its weight, since every prefix containing it increases its ceiling by exactly one. Thus in the analysis take $f=0$. Inserted jobs are fully present in the conditional refinement. Ignore zero lengths. At length one reduce the marginal, if necessary, to at most $1-d$ and, for heavy jobs of length one, to $1-a$. This keeps the length unchanged. Thinning occurrences in the basic distribution preserves feasibility. In the ordered-list argument below, only the refinement up to small jobs heavier than the residual $h$ of a specified heavy job will be needed. Those jobs have marginal at most $1-a$ and are never thinned. Splitting atoms when deleting an explicit job and retaining the recorded information about this prefix preserves the required refinement. Inserted loop jobs are each at most $h$ in this situation.

Write $w,x,X,y$ for the weight, marginal, transformed marginal and length of a remaining job. All have $0<X\le1$. A job opens a slot when it is the first job meeting it in positive length. It opens at most one. Call a positive length opening no slot skipped.

\txt{Why the deletions are harmless.}
Discard jobs of length zero by simply omitting them from the accounting. If a length is one, moving its marginal down to the indicated cap preserves that length by reflection. Delete a suitable fraction of its occurrences, splitting configurations if necessary. This only relaxes capacity. In the case $s>2/3$ below we trim the marginal of the first heavy job first. Its original marginal exceeds $a$. A small job heavier than $1-s$ was absent whenever that heavy job was present, so its original marginal is below $1-a<1-d$. Such small jobs require no thinning, and in decreasing order they form an initial segment of the refined list. A fixed load must satisfy $f\le1-s$ if this heavy job has positive marginal. One may keep the full loop pieces in every underlying configuration while using their reduced marginals only as lower bounds after the deletion. This gives the same inequalities. More explicitly, on each refined atom keep the original conditional fractions for unthinned small jobs. For a thinned small job multiply its conditional fraction by the ratio of the new marginal to the old one. An explicit job can instead be removed by splitting the atom. Residual capacity only increases. We use this modified distribution for accounting, without asking it to certify any newly computed list. In particular the first missing job on the required initial segment is still recorded, or the whole segment is present.

\txt{Central jobs.} Write $B=1/2-w$, and call a medium job central if
\[
 X\ge(1+y)/3+m(2y-1)-(3k/5)B\,\mathbf1_{\{y\le e+3B/5\}} .
 \tag{C}
\]
Every heavy job is called central. It satisfies equality in (C) without the final correction, except at $y=1$ where $X=2/3$. For medium jobs with $y>1-e-3B/5$, the lower bound in (C) improves by $(3k/5)B$.

The adjective central records a numerical inequality. It is not an extra choice made by the algorithm. The reason for the line in (C) is the identity
\[
 X=\frac{a_0-d}g+\frac{r_0}g F(x)=\frac13-m+k F(x).
\]
Thus $F(x)=y$ corresponds exactly to $X=(1+y)/3+m(2y-1)$. To check the assertions, note that $F(x)\le y$ on the low branch for medium jobs. When its central piece sets a positive length, $F(x)\ge y-3B/5$, and even $F(x)\ge y$ for $y>e+3B/5$. Reflection gives $F(x)\ge y$ for $y\ge1/2$. When the reflected low value is strictly below $e+3B/5$, the low central piece forces $F(1-x)+3B/5\le1-y$. Converting back to $X$ gives the improvement. Thus all hard jobs with $y\ge1/2$ are central and have $X\ge(1+y)/3$.

\txt{Other inequalities.} At $x\le1/2$ we have $y\le X\le x$. Indeed $Q\le X$, $F(x)\le X$, and if the correction lifts the medium central piece above $F(x)$ then either it vanishes or $X\ge1/4>e+3B/5$ while the corrected piece is at most $e+3B/5$. For a noncentral hard job the branch $S$ must set the length, giving $wX-ty=w-t+DB(1-3y)_+$. At $y>1/2$ reflection of the bound $y_w(1-x)\ge S(1-x)$ gives for medium jobs
\[
           wX\ge\max\{w(1+y)/3,\ ty-DB(3y-2)_+\}.             \tag{1}
\]
For a medium job, $b_0=t$ and $K=DB$. On the branch $S=Q$ the defining equality is $wX-ty=w-t$. On the branch $S=(tQ-K)/(t-3K)$ it is $wX-ty=w-t+K(1-3y)$. The second branch is smaller precisely when $Q\le1/3$ if $K>0$. Reflecting the two inequalities at $1/2$ gives the second term of (1). For a heavy job one can use (C) directly, allowing the full-length endpoint $X=2/3$.
Thus every hard job satisfies $wX-ty\ge-D(1/2-w)_+$. For soft jobs at $y\le1/2$ we have $wX=wy+K(1-3y)_+$ and at $y>1/2$ reflection gives $wX\ge wy-K(3y-2)_+$. Thus for a soft job $y\le X$ unless $w>w_*$ and $x>1-a$. Even in the latter case $w(y-X)\le K\le D/6=1/78$.

\begin{lem}\label{trim}
Let $J$ be the jobs giving the first $k$ peaks, of total length $Y$. Suppose all later peaks weigh at most $b$ and each weight in $J$ is at least $b$. Then
\[
 P\le b+\sum_{i\in J}\big(w_i-b+b y_i\big)+\sum_{i\notin J}\min(w_i,b)y_i.
 \tag{2}
\]
If each job of $J$ weighs more than $1/7$ and all jobs outside $J$ satisfy $\min(w_i,b)y_i\le w_i X_i$, write $L$ for the mean weight from $J$ in the lightest mass $d$ of configurations, ordered by the weight of their intersection with $J$. Then
\[
 P\le 1+b+\sum_{i\in J}H_i(b)+D(1-\sum_{i\in J} w_i+L),
 \quad H_i(b)=w_i(1-X_i)-b(1-y_i).
 \tag{3}
\]
\end{lem}
\begin{proof}
At height $c$ the number of peaks at least $c$ is the ceiling of the length of the weight prefix at or above $c$. Integrate over $c>0$. Above $b$ sum $w_i-b$ over $J$. Below $b$ bound the ceiling by its argument plus one. This proves (2). For (3), discard the indicated probability $d$ of configurations, splitting one atom if needed. Each job outside $J$ retains assignment at least $x_i-d=gX_i$. Their total weighted assignment is at most $1-d-\sum_{i\in J}w_i x_i+dL$. For clarity the resulting contribution of jobs outside $J$ is at most
\[
 \frac{1-d-\sum_{i\in J}w_i x_i+dL}{g}
 =1+D-\sum_{i\in J} w_i X_i-D\sum_{i\in J} w_i+DL.
\]
Substitute this into (2) to get (3). In fact any discarded mass $d$ works if $L$ denotes its own mean opening weight. The lightest choice minimizes the term $DL$. We will sometimes use another choice to retain more of the outside jobs. In particular, if some jobs outside $J$ violate the stated comparison, one can add $\sum_{i\notin J}(\min(w_i,b)y_i-w_iX_i)_+$ to the right of (3).
\end{proof}

\begin{lem}\label{four}
There are at most three hard openings, of which at most one is heavy. If the first job has weight $s>1/2$, the third hard opening, if present, weighs at most $1-s$.
\end{lem}
\begin{proof}
Three hard jobs would exceed capacity one. Taking expectations gives a total hard marginal of at most two. We will exclude total hard length strictly above three, because a fourth opening requires crossing the boundary at three. For a central job other than a full heavy job, (C) gives
\[
 x\ge a_0+r_0y-r_0/10=29/90+(8/27)y\ge .32+.29y ,
\]
since the possible loss is at most $(3r_0/5)(1/6)$. A full heavy
job has $x=1-a>.61$. Thus all central jobs satisfy the same coarse bound, and noncentral hard jobs satisfy $x\ge d+gy$. If the total length exceeds three, four or more central jobs require more than $4\cdot.32+3\cdot.29>2$. With $j\le2$ central jobs we need more than $.61j+g(3-j)>2$. With three central jobs at least one other job is needed. If one central length is at most $9/80$, noncentral jobs have length above $71/80$, which gives total marginal above $3\cdot.32+3\cdot.29+(g-.29)71/80>2$. Otherwise the total marginal is above $3a_0+3r_0-gm+d>2$, allowing for one full heavy length.

Heavy jobs have total marginal at most one. Since positive heavy lengths require $x>a$, there are at most two and their combined length is at most one by monotonicity and reflection. Suppose the first has length $u$ and marginal $p$. Consider all other hard jobs above $1-s$. They occur only outside this first job, so each has marginal at most $q=1-p$ and their total marginal is at most $2q$. For $q>1/2$ each has $y/x\le(1-u)/q$. In fact the right side is at least one, so only $x>1/2$ needs checking. Here $y\le F(x)$ since $q<1-a$, and $F(x)/x$ increases with $x$. Indeed $p\in(a,1/2)$,
so $F(q)=1-F(p)=1-u$. For a medium job with $x>1/2$ the
low branch at $1-x$ is at least $F(1-x)$, which gives the same
upper bound by reflection. Their length including the first job is at most $u+2(1-u)\le2$. For $q\le1/2$ each has $y\le x$, giving total length at most $u+2q\le2$. Thus the third hard opening weighs at most $1-s$.
\end{proof}

\subsection{Vertices whose first weight does not exceed two thirds}
We call a hard opening expensive if its job is central. Every other hard opening has $H_i(t)\le0$. For a central job of weight $w\le2/3$, writing $\rho=1-y$ and $\gamma=w(X-(1+y)/3)$ gives
\[
           H_i(b)=w/3-(b-w/3)\rho-\gamma\le w/3
           \qquad(b\ge1/4).
 \tag{4}
\]
Indeed $\gamma\ge0$ at $y\ge1/2$. Otherwise $\rho>1/2$, and the negative part of $\gamma$ is at most $2m/3$ for heavy jobs or $m/2+(3k/5)/18$ for medium jobs. Both are absorbed by the second term for their respective weight ranges.

We will also use $X\ge(1+y)/3$ for a soft job of length $y>1/2$. For $y\le2/3$ use $X\ge y$. For $y>2/3$ the only possible loss is $K(3y-2)/w$. Since $K/w\le D/2$ and $3y-2\le2y-1$, the loss is at most $(2y-1)/3=y-(1+y)/3$. This proves the claimed inverse bound in the soft case too.

For every job $\min(w,t)y\le wx/g$ by the bounds above. Indeed $wx/g=wX+Dw$. For hard jobs the loss $D(1/2-w)_+$ is at most $Dw$, and for soft jobs $K$ vanishes below $w_*$ and otherwise is at most $Dw$. Apply (2) to all hard openings with $b=t$, subtracting the fractional load divided by $g$. Using $1/g=1+2D$ gives
\[
 P\le1+t+2D+\sum_{\rm hard\ openings}(H_i(t)-D w_i).
 \tag{5}
\]
To obtain (5), bound the last sum of (2) by the total fractional weight divided by $g$ minus the terms $w_i x_i/g$ of the hard openings. Each of these subtractions converts $w_i-t+ty_i$ into $H_i(t)-Dw_i$. If at most one opening is expensive, then $P\le1+t+2D+(2/3)(1/3-D)<5/3$. The rest of the proof for these vertices treats two or three expensive openings.

\subsubsection{Three expensive openings}
In this case all hard openings are expensive by Lemma~\ref{four}. The risk comes from three peaks near one half each, followed by a tail of smaller peaks. A heavy first job can exceed one half only to the extent that the third is smaller. We express the loss of weight in the second and third jobs as $U,W$ and their unused lengths as $\rho_i$.
Let their weights be $s,u,w$ in order and their marginals and lengths be $x_i,y_i$, $1\le i\le3$. Put
\[
 Z=x_1+x_2+x_3,\quad Y=y_1+y_2+y_3,\quad
 \rho_i=1-y_i,\quad R=3-Y,
\]
\[
 U=1/2-u,\quad W=1/2-w,\quad A=U+W .
\]
Then $0\le U\le W\le1/6$ and $s\le1/2+W$ by Lemma~\ref{four}.
The $w_i$ denote the three weights. Define
\[
 \gamma_i=w_i(X_i-(1+y_i)/3),\qquad \nu=\gamma_1+\gamma_2+\gamma_3.
\]
We may assume $u>25/72$. Indeed for $u\le25/72$ the last two terms in (5) are nonpositive since $H_i(t)-Dw_i\le w_i-t+D(1/2-2w_i)$ for medium jobs.

\txt{Accounting for the remaining jobs.} No configuration containing two of the three opening jobs contains another job above $w_*=23/72$, since $u+w+w_*>1$. Thus each such other job has $x\le2-Z$. At height $t$ let $E$ be the sum over other jobs of $(\min(t,w_i)y_i-w_iX_i)_+$. Each positive term is at most $1/78$ and requires weight above $w_*$, length above $2/3$ and marginal above $.549$.
For a medium job this follows from $x\ge a_0+r_0y>
a_0+2r_0/3=89/162>.549$. A heavy job cannot contribute a
positive term, and an exceptional soft job has $x>1-a$. There can be at most three such terms, since at most three jobs above $w_*$ fit in a configuration, and $Z\ge3\cdot .32$. A sharper bound when $Y>1.3$ follows from
\[
 Z\ge3a_0+r_0Y-.034 .
 \tag{6}
\]
Indeed at most one of the lengths is at most $9/80$ in this range. Its reduction from the affine marginal bound is at most $(3r_0/5)/6<.030$, and a full heavy job loses at most $gm<.004$. Thus $Z>1.4$, so there are at most two positive terms. If $E>0$ then $Z<1.451$, so (6) implies $Y<1.46$ whenever $Y>1.3$.

\txt{A smaller fourth peak.} If $Y\ge2$ then $E=0$ and all subsequent peaks weigh at most
\[
 b=\max\{1-u-w,(1-w)/3\}=1/6+\lambda,\qquad
 \lambda=\max\{A-1/6,W/3\}.
\]
In fact no further job above $b$ fits with a pair of the three. With one of them at most two such other jobs fit and with none at most five fit. Each other job above $b$ has $x\le2-Z<1/2$ and their total marginal is at most $(5/2)(2-Z)$. For $n>0$ such jobs of positive length the length sum is at most
\[
                 \frac{\min(n,5/2)(2-Z)-nd}{g},
 \tag{7}
\]
as they all have $y\le X$. If all three lengths exceed $9/80$, centrality gives
$Z\ge3a+rY$, since $m(2Y-3)\ge m$ absorbs the single possible full heavy job. For $n>0$ we have $2-Z\ge x_i>d$ for any of the $n$ positive jobs under consideration. Thus for $n=1,2$ we can increase the factor $n$ in $n(2-Z-d)$ to three. For $n\ge3$ use $\min(n,5/2)\le3$ and $nd\ge3d$. In both cases (7) is at most $3(2-Z-d)/g\le3-Y$. Otherwise $Y\le2+9/80$ and (6) gives $2-Z<.386$. For $n\le2$ expression (7) is at most $2(.386-d)/g$, and for $n\ge3$ at most $(2.5\cdot.386-3d)/g$. Both are below $1-9/80$. This proves the claimed bound on later peaks.

Apply (3) at $b$ for $Y\ge2$ and at $t$ otherwise, adding the possible error $E$. Write $L$ for the mean weight of the three opening jobs in the lightest mass $d$, as in (3). Set $V=s-1/2$ and $\eta=\lambda$ when $Y\ge2$, $\eta=1/6$ otherwise. Substituting $X_i=(1+y_i)/3+\gamma_i/w_i$ gives
\[
 \begin{split}
 P-5/3\le{}& DA+\eta(1-R)-\nu+D(L-s)+E\\
 &-\big(A-V-V\rho_1+U\rho_2+W\rho_3\big)/3 .
 \end{split}                                                     \tag{8}
\]
For the algebra, (3) gives
\[
 P-\frac53\le b-\frac23+\frac{s+u+w}{3}
 -\sum_i(b-w_i/3)\rho_i-\nu+D(1-s-u-w+L)+E .
\]
Use $s+u+w=3/2+V-A$ and $b=1/6+\eta$. The constant part of the first two terms becomes $\eta+(V-A)/3$. This gives exactly (8). The term $\eta(1-R)$ can always be replaced by $\ell(1-R)$ for any $\lambda\le\ell\le1/6$. Indeed $1-R=Y-2$. For $Y\ge2$ an increase of $\eta$ increases the bound, whereas for $Y<2$ a decrease increases it. If $Z\le2-d$ then $L\le s$. To see this, write $p_i$ for the probability of exactly $i$ opening jobs. We have $2p_0+p_1=2-Z\ge d$. Take configurations with zero or one job first. If pairs are needed their mass is at most $p_0$, and each costs at most $2s$.

\txt{Two lower bounds used in (8)}
For a central medium job of weight $v=1/2-B$ use the notation $\rho=1-y$, $\gamma=v(X-(1+y)/3)$ and put $h_0=3k/5=8/39$. Its two inverse bounds give
\[
 \begin{split}
 \gamma &\ge mv(1-2\rho)-h_0vB\,\mathbf1_{\rho\ge1-e-3B/5},\\
 \gamma &\ge \big(2B-(1/2+B)\rho\big)/3-DB(1-3\rho)_+ .
 \end{split}                                                     \tag{9}
\]
The second bound at $y\le1/2$ follows already from $vX\ge ty$. For every $0\le \ell\le1/6$ these imply
\[
 \gamma+(B/3+\ell)\rho\ge -mv+(B/3+\ell)\, 5B/2.                 \tag{10}
\]
Indeed for $\rho\ge5B/2$ the first line suffices. When the correction is present use $\rho\ge71/80$ and $(71/80-5/12)/3>h_0/2$. For smaller $\rho$ the second line, even with its final term replaced by $-DB$, gives a decreasing affine lower bound after adding $(B/3+\ell)\rho$. At $5B/2$ that line for $\gamma$ is still nonnegative since $2-3D>(5/2)(2/3)$.

We will sometimes need the positive term $mv$ instead of $-mv$. For a sharper estimate keep $0\le\ell\le1/6$ and suppose $K_B=B/3+\ell-2mv\ge B/3$. With $c=5/2$, or with $c=31/10$ if $B\le.09$ and $\ell\le.04$, we have
\[
       \gamma+(B/3+\ell)\rho\ge mv+K_B(cB-.014)_+ .              \tag{11}
\]
To check the first line of (9) when $\rho\ge(cB-.014)_+$, use the same correction estimate as in (10), since $cB\le5/12$. Below that threshold use the second line. For $c=5/2$ use the decreasing affine bound from (10). For $c=31/10$ the threshold is below $1/3$, so keep the linear correction $-DB(1-3\rho)$. On the stated ranges both affine lower bounds decrease after adding $(B/3+\ell)\rho$. Thus it suffices to compare the line for $\gamma$ with $mv(1-2\rho)$ at the threshold. In both cases the intersection occurs no earlier than $cB-.014$, by
\[
 (2-3D)B-3mv\ \ge\
 (cB-.014)\begin{cases}
  1/2+B-6mv,&c=5/2,\\
  1/2+(1-9D)B-6mv,&c=31/10 .
 \end{cases}
\]
Only positive $cB-.014$ needs this comparison. The respective factors are at most $2/3,.528$ and $3mv\le1.5m$. 

\txt{When there is a positive error term}
Here $Z<1.451$, so $L\le s$. In (8) use $V\le W$. If $V<0$ the term $V(1+\rho_1)/3$ absorbs the possible negative correction $-h_0s(-V)$ in $\gamma_1$. Otherwise $\gamma_1\ge-ms$. By (10) at $\ell=0$ we obtain
\[
 P-5/3\le (D+1/3)W-5W^2/6+1.5m+E-(2-Y)/6 .
\]
In fact $s+u+w\le1.5$ and $DU-U/3\le0$. The first two terms increase up to $W=1/6$, giving less than $.046$. When $Y\le1.3$ use $E\le3/78$. Otherwise use $Y<1.46$ and $E\le2/78$. Both bounds are negative. In what follows $E=0$.

\txt{When the first two weights are incompatible}
Here $0\le U<V\le W$ and $Z\le1+x_3\le2-d$. Use (3) at $t$ with $H_3(t)\le w-t+DW$. For the first two terms put
\[
 B_i=(1-w_i)\rho_i/3+\gamma_i,\qquad
 H_i(t)=w_i/3-B_i .
\]
If $y_1<1$, then $y_1+y_2\le1+3U/5$. Indeed the first job has $y_1=F(x_1)$, the second is central, and $x_1+x_2\le1$. By (9),
\[
 \begin{split}
 B_1+B_2
 &\ge m(s+u)+((1-s)/3-2ms)(\rho_1+\rho_2)-h_0uU\\
 &\ge (1-s)/3-m(s-u)-(.1+h_0/2)U .
 \end{split}
\]
Substitution yields
\[
 P-5/3\le -(1/3-2D)W-(1/3-D)U
                 +m(W+U)+(.1+h_0/2)U\le0 ,
\]
where the $W$ term used $V\le W$.

If $y_1=1$, then $x_2\le a$ and $y_2\le e+3U/5$ by centrality. Now $B_1=0$ and
\[
  B_2\ge (1-s)/3-(2/9)(e+3U/5)-m/2-h_0U/2 .
\]
As above this proves the bound for $W\ge.04$, since
\[
 -(1/3-2D)W-(1/3-D)U+(2/9)(e+3U/5)+m/2+h_0U/2<0 .
\]
Suppose $W<.04$. Write $\Delta=\rho_3-y_2=R-1$. If $\rho_3\ge71/80$ then $\Delta\ge.851$, $\eta=1/6$ and $\nu\ge-m(u+w)-h_0(uU+wW)$. Equation (8) gives $P-5/3\le.08D+m+.04h_0-.851/6<0$. Otherwise the lower-length correction is absent for the third job. From (9), with the improved central bound when $\rho_3<e+3W/5$, we have
\[
 \nu\ge -m(W-U)-2mw\Delta-h_0uU+
                    h_0wW\,\mathbf1_{\rho_3<e+3W/5}.
\]
Here the coefficient of $y_2$ left after substitution is $2m(u-w)\ge0$. If $\rho_3\ge e+3W/5$ then $\Delta\ge3(W-U)/5$ and $\eta=1/6$ in (8). Since $A-V\ge U$ and $\rho_2\ge71/80$ we get
\[
 P-5/3\le D A+m(W-U)-(1+71/80)U/3+h_0U/2
                -(1/6-m)3(W-U)/5\le0 .
\]
Otherwise $-(\eta-2mw)\Delta\le (W/3)(e+3U/5)$, using $\eta=W/3$ for negative $\Delta$ and $1/6$ for positive $\Delta$. In place of the last negative term in the preceding bound use
\[
                 (W/3)(e+.024)-.46 h_0 W .
\]
The coefficient of $W$ is negative since $D+m+(e+.024)/3<.46h_0$. This settles the incompatible case.

\txt{When the first two weights fit and the marginal sum is moderate}
Assume $Z\le2-d$.
We have $V\le U$ and $L\le s$. First suppose $\lambda=A-1/6\ge W/3$. Take $\ell=\lambda$ in (8). The coefficient of $\rho_1$ is nonpositive. If $V<0$ absorb the correction in $\gamma_1$ as before. Use (10) on the other two jobs. Since $U^2+W^2\ge A^2/2$, the result is
\[
 P-5/3\le DA+\lambda-A/6+1.5m
                      -\tfrac56(A^2/2+3\lambda A)<0.
\]
Substitution of \(\lambda=A-1/6\) gives
\[
 -\frac{35}{12}A^2+\frac{69}{52}A-\frac{25}{156},
 \qquad \Delta=-\frac{2651}{24336}.
\]
It is negative everywhere since the leading coefficient and discriminant are negative.

It remains that $\lambda=W/3$. When the first job is heavy and has $y_1=1$, take $\ell=\max(m,W/3)$. Then $\gamma_1=0$. If $\ell=m$, use (11) without its positive last term to get
\[
 P-5/3\le DA+m-W/3-m(1-A)\le0 .
\]
If $\ell=W/3\ge m$, in (11) with $c=5/2$ we have $K_B\ge(W+B)/3-m\ge B/3$. Use
\[
                  U^2+W^2+WA=A^2+W(W-U)\ge A^2 .
\]
Adding the two savings and using $2W+A\le3A$ in the linear error gives
\[
 P-5/3\le (D+m+.014+5m/2)A-m-5A^2/6<0 .
\]
The linear coefficient is \(3097/29250\), and the discriminant is \(-2596091/855562500\).

In every other case take $\ell=W/3+2m(1/2+U)$. The contribution of the first job satisfies
\[
 (V/3)(1+\rho_1)-\ell\rho_1-\gamma_1
             \le U/3-m(1/2+U).
\]
Indeed replacing $V$ by $U$ can only increase the upper bound obtained from the central inequality, even after absorbing $h_0s(-V)$ if $V<0$. The coefficient of $\rho_1$ is then nonpositive. For $B=U,W$ use (11) with $K_B\ge(W+B)/3$. This yields
\[
 P-5/3\le DA+m(A+U-1/2)
          -\frac13\sum_{B\in\{U,W\}}(W+B)(cB-.014)_+ ,             \tag{12}
\]
where the two terms are counted with multiplicity. For $W<.006$ the first two terms already suffice. Otherwise $cW\ge .014$, and the sum without the positive parts is
\[
                  cA^2-.028 A+(W-U)(cW-.014) .
\]
Using $U\le A/2$ in (12) proves
\[
                  P-5/3\le (D+1.5m+.028/3)A-m/2-cA^2/3 .
\]
For $W\le.09$ take $c=31/10$ since $\ell<.04$. The polynomial is \(-31A^2/30+139A/1500-1/468\), with discriminant \(-21481/87750000\). For $W>.09$ take $c=5/2$ and use that the quadratic is negative and decreasing from $A=.09$ onwards. At that endpoint its value is \(-6397/11700000\) and its derivative is \(139/1500-3/20<0\).

\txt{When the first two weights fit and the marginal sum is large}
Assume $Z>2-d$.
Now every other job above $1-u-w=A$ has marginal below $d$, so it has length zero. Indeed such a job cannot occur with a pair, and
the mass with fewer than two opening jobs is at most $2-Z<d$.
Reapply (3) directly at $b=\max\{A,1/6\}\le w$.
Every remaining positive job weighs at most $A$, and has no
positive error since $E=0$. Thus the algebra of (8) applies with
$\eta=\ell=(A-1/6)_+$ even if this is smaller than the earlier
$\lambda$. Since $x_2\le1-d$, we can discard all configurations containing zero or one of the three opening jobs and complete the discarded mass to $d$ with pairs excluding the second.
Indeed the mass missing the second job is at least $d$,
of which at most $p_0+p_1$ consists of empty sets and singletons
on the three jobs. A singleton costs at most $s$, and each
added pair costs $s+w$. The lightest mass costs no more than
this selection. Using $2-Z=2p_0+p_1$ gives
\[
 d(L-s)\le w(d-p_0-p_1)-s p_0\le w(Z-2+d).
\]
Write $\delta_i=\gamma_i/w_i$. The central bounds give $\delta_i\ge-\rho_i/20$. In fact the only additional correction occurs at $\rho_i\ge71/80$ and is at most $h_0/6$. Also
\[
 \sum_i\delta_i=(Z-2+d)/g+R/3 .
\]
Using $0\le w_i-w\le1/3$ and $w'=w-1/18$ yields
\[
 \nu-D(L-s)\ge w'R/3 .
 \tag{13}
\]
If $A\le1/6$ insert (13) in (8), using $w'\ge U$. This gives at most $DA-W/3\le0$.

For $A>1/6$ another lower bound from (9), $\gamma_1\ge-\rho_1/30$ and $L\le s+u$ is
\[
 \nu-D(L-s)\ge(2-3D)A/3-\sum_{i=2,3}(1/2+B_i')\rho_i/3
                   -\rho_1/30-D/2 ,
\]
where $B_2'=U,B_3'=W$. Take weight $\theta=1/3+4\ell$ on this bound and $1-\theta$ on (13). The coefficients of all $\rho_i$ in (8) become nonpositive. Indeed
\[
 (1-\theta)w'+3\ell\ge U+\theta/10,\qquad
 \theta\le \frac{w'+B_i'+3\ell}{w'+B_i'+1/2}.
\]
Both follow by using $w'\ge5/18$, $U\le1/12+\ell/2$, and checking $\ell=0$ and $1/6$ in the resulting linear inequalities. We conclude
\[
 P-5/3\le DA+\ell-A/6-\theta\big((2-3D)A/3-D/2\big)<0.
\]
Substituting \(\ell=A-1/6\) gives \(-92A^2/39+295A/234-7/39\), with discriminant \(-5711/54756\). This completes the case of three expensive openings.

\subsubsection{Two expensive openings}
It is useful to restart the notation. A third hard opening may exist, but it does not have positive $H_i(t)$. The first estimate below gives a saving each time some other sizable job is present. We use the saving immediately when the two expensive lengths sum to at most one. For a larger sum we estimate the height at which the third peak can appear.
Let their weights be $s\ge u>t$ and put $Y=y_1+y_2$.
Indices 1 and 2 refer just to the expensive openings, so another opening
may precede them. We have $s\le2/3$ and $u\le1/2$.
Write $V=1/2-s$, $U=1/2-u$, $h_0=3k/5=8/39$ and
\[
 \rho_i=1-y_i,\qquad \delta_i=X_i-(1+y_i)/3,\qquad
 \gamma_i=w_i\delta_i,\qquad
 G_i(b)=(b-w_i/3)\rho_i+\gamma_i.
\]
Thus $H_i(b)=w_i/3-G_i(b)$. For $b\ge1/4$ both $G_i(b)$
are nonnegative. Indeed $\delta_i\ge0$ at $y_i\ge1/2$.
Otherwise $\rho_i\ge1/2$ and $\delta_i\ge-m-h_0(1/2-w_i)_+$.
For a heavy job this gives $G_i(b)\ge1/72-2m/3>0$, and for a medium
one it gives $G_i(b)\ge1/24-m/2-h_0/18>0$.

For any other positive job above $1/4$, we can subtract a further $1/78$
in (5) if we only retain the two expensive terms.
In fact a noncentral hard opening contributes at most $-Dw$. A skipped
hard job pays $wx/g-ty\ge Dw-D(1/2-w)_+\ge1/78$.
For a soft weight above $1/4$ we have $wx/g-wy\ge Dw-K\ge1/78$
by the formula for $K$.

If $Y\le1$ there must be another such job, since one of our two jobs
opens a second or later slot. Neither length equals one. Hence
\[
 \gamma_1+\gamma_2\ge-m(s-u)-2mu(\rho_1+\rho_2-1)-h_0(sV_++uU).
\]
Adding the two $\rho_i$ terms in $G_i(t)$ and using $\rho_1+\rho_2\ge1$ yields
\[
 \begin{split}
 P-5/3\le{}&2D-t+(s+u)(t-D)-1/78\\
            &-(1-s)/3+m(s-u)+h_0(sV_++uU)<0 .
 \end{split}
\]
The right side increases in both $s$ and $u$ on the stated ranges,
and is negative at $(s,u)=(2/3,1/2)$.

Suppose $Y>1$ and $s+u>1$. Then $s>1/2$ and $x_2\le1-x_1$.
This forces $y_2\le e+3U/5\le9/80$: otherwise $y_2\le F(x_2)$, whereas
either $y_1=F(x_1)$ or $y_1=1$ and $F(1-x_1)\le e$.
Thus $G_2(t)\ge(71/80)/6-m/2-h_0/18$.
This alone exceeds $2D-t+(7/6)(t-D)$, so (5) suffices.

We may now take $Y>1$ and $s+u\le1$. If there is no other
job above $1/4$, apply (2) with $b=1/4$ and use $\min(w,b)y\le wx/g$
on the other jobs. Then $P\le1+2D+1/4+t-D\le5/3$.
Otherwise, if $u\le3/8$, equation (5) and
$H_2(t)\le u-t+D(1/2-u)$ give
\[
 P\le 1+t+2D+(1-u)(t-D)+u-t+D(1/2-2u)-1/78\le5/3,
\]
where the upper bound increases up to $u=3/8$.
Thus assume $u>3/8$ and put $q=(1-u)/2\in[1/4,5/16)$.
We have $\min(w,q)y\le wX$ for every job. For $w\le w_*=23/72$
this follows from $y\le X$. For the other soft jobs use
$wX\ge wy-K(3y-2)_+\ge(w-K)y\ge w_*y$.
For medium jobs use (1) at $y>1/2$ to obtain $wX\ge(t-D/6)y\ge qy$,
and use $X\ge y$ otherwise. Heavy jobs satisfy the claim by centrality.
\txt{At most three peaks above $q$.}
Suppose some other job above $q$ has $x_3>1/2$. It has $y_3>1/2$
and $X_3\ge(1+y_3)/3$. This last inequality holds also for soft jobs
by the bound using $K$ when $y_3>2/3$, and by $X_3\ge y_3$ otherwise.
Write $T=Y+y_3>3/2$, $Z=x_1+x_2+x_3$ and $B=2m+h_0/4<1/15$.
Since $V_+,U\le1/8$ we have
\[
 Z\ge3a+rT-gB .
\]
When $T\ge5/2$ all three lengths are at least $1/2$ and we may use $B=0$.

Every pair of these jobs includes one of weight at least $u$.
Thus a configuration with two contains no further job above $q$,
since $u+2q=1$. With one or none there are at most two or three others,
because $q\ge1/4$. Consequently any remaining job above $q$ has
$x\le2-Z$ and their total marginal is at most $2(2-Z)$.
If there are such jobs, $2-Z>d$, and
\[
 X\le(2-Z-d)/g\le(3-T)/3+B,\qquad
 \sum_{\rm remaining}X\le2(2-Z-d)/g .
\]
For the last inequality use the bound for a single job if there is only one.
When $T\le2$ each such $X\le1/2+B\le4/7$, so $y\le5X/4$
by $y\le X$ at $y\le1/2$ and $y\le3X-1$ otherwise.
The sum of their lengths is at most
$(5/2)((3-T)/3+B)\le3-T$, since $3-T\ge1>15B$.
For $T>2$, each $X<1/2$ so $y\le X$, and $3-T\ge6B$
with the choice $B=0$ for $T\ge5/2$. Again their total length is at most $3-T$.

If all other jobs above $q$ have $x\le1/2$, at most two such jobs give
combined length at most one. For three or more, call their total marginal $M$.
A configuration containing either expensive job contains at most one other job
above $q$, and a configuration with neither contains at most three. Hence
\[
 M\le3-\tfrac32(x_1+x_2)\le3-3d-gY
\]
using $X_i\ge2y_i/3$ for both expensive jobs. Their total length is at most
$(M-3d)/g\le3-Y$.

\txt{A saving at the second expensive job.}
With $c=q-u/3=(1/2+5U)/6$ we claim
\[
 G_2(q)\ge7U/24 . \tag{14}
\]
To see where the factor comes from, for $y_2\ge1/2$ the two lower bounds give $G_2(q)\ge c\rho_2+\max\{0,((2-3D)U-(1/2+U)\rho_2)/3\}$. This is at least the value at the intersection of its decreasing and increasing lines, since $c\le(1/2+U)/3$ for $U\le1/8$. Thus for $y_2\ge1/2$ use (9), $2-3D\ge7/4$ and $\gamma_2\ge0$ to obtain
$G_2(q)\ge7cU/[4(1/2+U)]\ge7U/24$.
For $y_2<1/2$, use $G_2(q)\ge c/2-m/2-h_0U/2\ge7U/24$.
If only the two expensive peaks are above $q$, use (3) and (14).
Since $x_1\le1-d$, we have $L\le u$, so
\[
 P-5/3\le q-t+Du-7U/24\le0 .
\]
Here and below we replace $s$ by $1-u$ when its coefficient is positive.

\txt{A third peak above $q$.}
Denote its weight by $w$, length by $y$ and marginal by $x$.
This is the remaining peak among the first three in any position.
Either it is noncentral hard, so $x<1/2$, or it is soft.
Apply (3) to all three with $b=q$. We obtain
\[
 P-5/3\le H_w(t)-(t-q)y+D(L-w)-G_1(q)-G_2(q),
 \tag{15}
\]
where $H_w(t)=w(1-X)-t(1-y)$.
By discarding configurations that exclude the first expensive job we always
have $L\le u+w$.

When $x>1/2$, the third job is soft and $H_w(t)\le (D/6)(3y-2)_+$.
Thus (14) bounds the right side of (15) by
\[
 Du-7U/24-(t-q)y+(D/6)(3y-2)_+ .
\]
This convex function of $y$ is nonpositive at $y=1/2$ and at $y=1$,
as follows by checking $U=0,1/8$.

When $x\le1/2$ we have
$H_w(t)\le-D(1/2-w)(1-3y)_+$.
For a noncentral hard job this follows from the inverse formula.
For a soft job use $H_w(t)=-(t-w)(1-y)-K(1-3y)_+$
and the definition of $K$. If $x_1+x_2+x\le2-d$ then
$L\le\max(s,w)\le1-u$. Indeed a configuration cannot contain all three jobs
since $u+2q=1$. The argument using $p_0,p_1$ after (8) applies here as well.
Using (14) and $7U/24\ge2DU$ in (15) gives
\[
 P-5/3\le D(u-w)-(t-q)y-D(1/2-w)(1-3y)_+ . \tag{16}
\]
At $y=0$ this is at most $D(u-1/2)\le0$, at $y=1/3$ it is at most
$D(u-q)-(t-q)/3\le0$, and afterwards it decreases.

Finally, if $x\le1/2$ and $x_1+x_2+x>2-d$, then $x_1+x_2>3/2-d$.
Since $G_i(q)\ge0$ and $G_i(q)\ge w_i\delta_i$,
\[
 G_1(q)+G_2(q)\ge u(\delta_1+\delta_2)
 > u\big((3/2-3d)/g-4/3\big)=u/6 .
\]
Now apply (15) with $L\le u+w$ and $H_w(t)\le0$ to finish.

\subsection{Vertices whose first weight exceeds two thirds}
Write $H$ for the first job and $s>2/3$ for its weight. Use $h=1-s$ for the residual, $p$ for the marginal of $H$, $q=1-p$ and $u$ for its length. Put $C_i=w_iX_i-ty_i$ on hard jobs.

\subsubsection{Trimming many prefixes at once}
The previous estimates used one deletion tailored to the first few openings. Here a job of weight $s$ close to one leaves almost no free space. We must account for many prefixes of the following small jobs using a \emph{single} deletion. Different deletions for different prefixes would count the same residual capacity several times.
The following use of the ordered-list refinement is the reason for including it in the algorithm. Here we consider an ordered list of positive-length jobs, all heavier than $h$, so they can be present only on the mass $q$ of configurations without $H$. The list consists of explicit jobs followed by an initial segment of the ordered list of positive-length small jobs. The explicit jobs may be ordered as required. As observed in the local accounting above, the small jobs used here have not been thinned. If an explicit job is absent earlier than the recorded first missing small job, we simply use the earlier absence.

In the mass $q$ discard probability $d$ ordered by the earliest absent job of this list, breaking ties arbitrarily. For the first $n$ entries write $E_n=\sum_{i\le n}(q-x_i)$. Here is a precise way to use the same deletion for every prefix. On an atom outside $H$ let $f_i$ be the recorded fraction of entry $i$ and put $M_n=\sum_{i\le n}(1-f_i)$. Explicit jobs have indicators. For the small jobs, the ordered refinement guarantees that the first entry that is not full has fraction zero. Consequently $M_n$ is either zero or at least one, although its later summands can be fractional. Its integral on the mass $q$ is $E_n$. The atoms with $M_n>0$ form an initial segment in the deletion order for every $n$. If their mass is at most $d$, none remains. Otherwise the discarded integral is at least $d$. This proves that the sum of missing amounts on what remains is at most $(E_n-d)_+$. Write $x'_i$ for the unnormalized retained marginals, including
the unchanged mass $p$ containing $H$. This mass contributes zero
for jobs above $h$, but must be included for smaller jobs. Then
\[
  x'_i\ge x_i-d,\qquad
  \sum_{i\le n}x'_i\ge n(q-d)-(E_n-d)_+ .
\]
For example, if the missing masses in a prefix total $.09$ and $d=1/15$, the retained missing mass is at most $.09-1/15$. This remains valid if several jobs are absent together, since the argument counts at least one miss in each discarded outcome. When $E_n\ge d$, the new lower bound is
\[
 n(q-d)-(E_n-d)=\sum_{i\le n}(x_i-d)+d .
\]
Thus we gain $d$ over the sum of the individual lower bounds even if the probability of at least one miss is smaller than $d$. When $E_n<d$, every job of this prefix is fully present on all the remaining mass outside $H$.

\subsubsection{Parameters and two estimates}

Set $p=a+rU$, $0<U\le1$, using the reduced marginal if
necessary. Thus $u=e+(1-2e)U$ unless $U=1$, in which case $u=1$.
Write $A=(q-d)/g=(2-U)/3$ and $c=A-D$. The total length of all hard jobs is at most two by Lemma~\ref{four}, since $1-s<t$.
For $U<1/2$ all other hard jobs have $y\le1-u$ by the high central bound
and $x\le q$. Also $y/x\le(1-u)/q$ as in Lemma~\ref{four}. For
$U\ge1/2$ they have $y\le x$ and total length at most $2q$. For an individual hard job after $H$ abbreviate $Z=1/2-w$ and $C=wX-ty$. A job with $C<0$ has $y>2/3$, $w\le1/2$, and
\[
 3y-2\le6(w-t)/(1-9DZ)\le7(w-t),\qquad C\ge-7D/144.
\]
The bound on $3y-2$ holds whenever $y>2/3$ for a medium job after $H$. It uses $wX\ge ty-DZ(3y-2)_+$ and $X\le A\le2/3$.
For exceptional soft jobs $y>X$, $E=\sum w(y-X)_+\le4/78$ and $E=0$
unless $h>w_*$. Indeed every such job has weight above $w_*$ and marginal above $1-a>q$, so it must fit beside $H$. At most three fit without $H$ and thus at most four have such a large marginal. In all cases $E\le hc$ since $(4/78)/w_*<1/3-D\le c$.

\txt{Accounting for a prefix.} Suppose a prefix of total length $Y$ opens $j$ slots with peaks totalling $P_j$. Put $z=Y-j+1$. If there is no further peak above $b$ and each prefix weight is at least $b$, the peak integral in (2) gives
\[
           P\le P_j+b z+\sum_{\rm tail}\min(w_i,b)y_i .              \tag{A}
\]
Indeed above $b$ count just the $j$ peaks and below $b$ use total length plus one. For a tail satisfying $y_i\le X_i$, discard mass $d$ outside $H$. Its weighted lengths are at most the integrated residual capacity after discarding, divided by $g$. If some tail jobs are exceptional soft jobs, add their error $E$.

For a prefix consisting of $H$ and a list $I$ of other hard jobs let $L$ be the mean weight from $I$ in the discarded mass. Apply (A) at $b=t$, assuming all hard peaks are included and every hard job outside the prefix satisfies $y_i\le X_i$. Using $x_i=d+gX_i$, $1-p/g=c$ and $A=(2-U)/3$ gives
\[
 P-5/3\le -hc+E+\sigma+t(u-U)-\sum_{i\in I}C_i
                         -D\bigg(\sum_{i\in I}w_i-L\bigg),          \tag{B}
\]
where $\sigma=0$ if $H$ is the only hard peak, and $\sigma=w-t$ if the second peak is $w$. In detail, after the deletion the retained capacity before subtracting the jobs in $I$ is $q-d+ph$. The prefix contributes $s$ and perhaps the second peak $w$, followed by $tz$. Subtracting $(\sum_{i\in I}w_i x_i-dL)/g$ from the retained capacity divided by $g$ and using $s=1-h$ gives (B). When $b<t$ bounds the next peak the right side is further decreased by $(t-b)z$.

\subsubsection{Only one hard opening}
If $U\ge1/2$ all other hard jobs have $y\le X$ and the ordinary bound
$P\le s+tu+A+ph/g+E\le5/3-hc+E$ suffices. Suppose $U<1/2$.
Put $b_i=\min(t,w_i)$ for all jobs other than $H$. There is at most one hard
job with $y_i>X_i$, since it has length above one half. Its cost obeys
$t y_i\le w_i X_i+7D/144$, all other hard jobs have $t y_i\le w_i X_i$.
The sum of peaks after $H$ is
\[
 \int_0^t j(\ell)\,d\ell,\qquad
 j(\ell)=\left\lceil u+\sum_{b_i\ge\ell}y_i\right\rceil-1 .
\]
For $\ell>h$ apply the simultaneous trimming just described on the mass $q$
outside $H$. Use the actual decreasing job order, with the
same tie order as in the refinement. Every threshold prefix with
$j>0$ contains the first individual prefix for which the cumulative
length including $H$ strictly exceeds one. If the first prefix with $j\ge1$ has $E_n\ge d$, put $\kappa=0$.
In all other cases put $\kappa=\min(2e,U/2)$.
For every $\ell>h$ with $j=j(\ell)>0$ we claim
\[
 (1-\kappa)j\le U-2\kappa+\sum_{b_i\ge\ell}(w_i/b_i)x'_i/g. \tag{J}
\]
If $E_n\ge d$, trimming saves $D$ over $\sum X_i$ and $w_i/b_i\ge1$.
Indeed $\sum x'_i/g\ge\sum X_i+D$ on that prefix,
and each $x'_i/g-X_i$ is nonnegative. Every soft job here has
$x_i\le q<1-a$, hence $y_i\le X_i$. The saving covers
$u-U\le e$, the hard-job error $7D/48$ and $\kappa(2-j)\le2e$,
since $3e+7D/48<D$.
If $E_n<d$, every job in this prefix is retained on the full mass $q-d$.
Then $\kappa=\min(2e,U/2)$ and $j\le2n/3$.
Indeed $n=1$ cannot open because a hard job has $y_i\le1-u$
and a soft job has $y_i\le A\le1-u$ for $U<1/2$. For $n\ge2$ all jobs except possibly
one hard job have $y_i\le A$. Without that exception
$u+\sum y_i\le2n/3+u-nU/3<2n/3+1/3$.
In the exceptional case the length of $H$ plus that job is at most one,
giving $u+\sum y_i<1+2(n-1)/3$.
As $j$ is integral, $j<(2n+1)/3$ gives $3j\le2n$.
Here $x'_i/g=A$ for every prefix entry. If $\kappa=U/2$,
then $(1-\kappa)j\le nA$, proving (J). Otherwise $\kappa=2e$.
For $j=1$ use $n\ge2$ and $U-4e+2A-(1-2e)=(1+U)/3-2e>0$.
For $j=2$ use $n\ge3$ and $U-4e+3A=2(1-2e)$. For $j\ge3$ use
\[
 j<u+\sum_{b_i\ge\ell}(w_i/b_i) A+7D/48
   \le U+\sum_{b_i\ge\ell}(w_i/b_i)A+2e .
\]
For $\ell\le h$ we allow the right side of (J) to increase by
$5e+7D/48+\sum_{b_i\ge\ell,\ \text{soft}}(y_i-X_i)_+$.
Indeed $j<u+\sum y_i$ and $u-U+2\kappa\le5e$.
The right side is nonnegative also when $j=0$ because $U\ge2\kappa$. Integrate from zero to $t$. A term $(w_i/b_i)x'_i/g$ is counted over an interval of length $b_i$, so it integrates to $w_ix'_i/g$. The total retained load outside the first job is at most $q-d+ph$. The soft errors integrate to at most $E$. Hence
\[
 (1-\kappa)(P-s)
 \le t(U-2\kappa)+A+ph/g+h(5e+7D/48)+E
 \le (1-\kappa)\cdot 2/3+h(1-\kappa).
\]
Indeed $t(U-2\kappa)+A=2(1-\kappa)/3$. For $h>0$ the remaining coefficient of $h$ is bounded by
\[
 \frac{p}{g}+5e+\frac{7D}{48}+\frac{E}{h}
 \le\frac{1}{2g}+5e+\frac{7D}{48}+\frac{4}{78w_*}
 <1-2e\le1-\kappa .
\]
When $h=0$ we have $E=0$ and no division by $h$ is needed.
This completes the case with only one hard opening.
\subsubsection{Second hard opening}
Let its weight be $w$. If the second slot opens on a hard job, we distinguish how many central jobs occur before or at that opening, excluding $H$. We use (A) and (B), retaining the term $t(u-U)$. In particular use all the hard jobs except $H$ as the list $I$.
If there is a noncentral job through the second opening, it has $C\ge w-t$.
When $U\ge1/2$ this suffices, since all other jobs have $C\ge0$. If $U<1/2$
there must be at least two jobs in $I$. If there are at least three, every
configuration misses one of them, saving $D/3$, whereas at most two can have
negative $C$. The saving covers $2\cdot7D/144+te$. If there are exactly two,
discard configurations outside $H$ where the noncentral job is missing.
This saves at least
\[
  \min(d,q-1/2)/(3g)=\min(D,(1/2-U)/3)/3 .
\]
This covers $t(u-U)$, and if the other job has negative $C$, also covers
$t(u-U)+7D/144$ since $q\ge a_0+2r_0/3$.

Henceforth all hard jobs through the second opening are central.
First suppose that it occurs immediately after $H$, at length $y$ and marginal $x$.
This requires $U>1/2$, and the job must be medium since heavy lengths always sum
to at most one. Put $Z=1/2-w$, $z=u+y-1>0$, $v=q-x$.
If $U<1$, then $F(q)=1-u$ and
\[
  y\le e+3Z/5,\quad q-a\le3r_0Z/5,\quad z\le3Z/5 .
\]
For $U=1$ the first inequality still holds and $z=y$. In both cases
$v\le mg+6r_0 Z/5<d$. Discard the missing mass $v$ and complete to $d$
outside $H$. This leaves residual capacity at most $1-w$ per retained
configuration outside $H$. Any later hard job has $y_i\le X_i$.
Equation (A) gives
\[
 P-5/3\le -hc+E+w-2/3+A(1-w)+tz .
\]
When $U<1$ the last four terms are at most
$-2Z/3+(3k/5)Z(1-w)+Z/5\le0$. When $U=1$ they are at most
$-2Z/3+Z/5+te\le0$ for $Z\ge1/100$.

If $U=1$ and $Z<1/100$, then $v\le mg+3r_0 Z/5$ and $v+gz\le d$.
Use the same trimming as before, now removing all configurations outside
$H$ missing the second job and then trimming by earliest missed item in the
remaining list of positive jobs of weight above $h$. For $\ell>h$ let $n$
be the number of these tail jobs with $b_i\ge\ell$, where $b_i=\min(t,w_i)$.
Their transformed marginals $X_i$ and hence their lengths are at most $1/3$. Thus
$j=\lceil z+\sum y_i\rceil-1\le n/3$ because $z<1/3$.
Use this order once for all levels $\ell>h$. For a tail job let $x'_i$ again count its retained marginal. On the discarded atoms missing the second job we take no credit for tail absences. If some retained configuration of positive mass has a miss among the first $n$, at least
$d-v\ge gz$ discarded probability misses one of them. Consequently
\[
 \sum_{i\le n}x'_i/g\ge\sum_{i\le n}X_i+(d-v)/g
 \ge\sum_{i\le n}y_i+z>j .
\]
Otherwise $\sum x'_i/g=n/3\ge j$. For $\ell\le h$ use the same upper bound
with $z$ and the exceptional soft errors added.
Thus
\[
 P-5/3\le-hc+E+hz-2Z/3\le0 ,
\]
using $c=1/3-D$ and $E/h\le (4/78)/w_*$ when $h>0$.
\subsubsection{The list with two additional central jobs}
At most two central jobs after $H$ can occur through the second opening.
Each such job has $x\ge a_0-r_0/10=29/90$, so four require more than $2q$.
With three, at least one must have $y>e+1/10$.
Otherwise $u>1-3(e+1/10)$, whence $2q<3(29/90)$.
The three jobs thus have combined marginal above
$3a_0+r_0(1-u)-r_0/5\ge2q$, a contradiction.
Here the last inequality uses $q=1-a_0-r_0u$ for $U<1$ and $u\ge e$,
while for $U=1$ it follows by direct substitution.

Write $w_2\ge w_3=w$, $y_2,y_3$, $x_2,x_3$ for the two central jobs,
$W=y_2+y_3$, $z=u+W-1>0$, $R=1-w_2-w$ and $v=2q-x_2-x_3$.
If $w_2>1/2$ we may replace $w_2$ by $1/2$ retaining its central inverse
bound and all three lengths. This is a numerical relaxation with the original order fixed.
The job is skipped, so no peak changes. At its positive length
$x_2\le q<1-a$ excludes the full heavy endpoint. Thus
$X_2=(1+y_2)/3+m(2y_2-1)$, and even with weight $1/2$ we have
\[
 X_2/2-ty_2=(1-y_2)/6+m(2y_2-1)/2\ge0
\]
by checking $y_2=0,1$. Reducing the weight only frees capacity
in the given distribution. We have
\[
 v\le r_0(1-u-z)+r_0/5+2mg\,\mathbf1_{U=1}\le d+r(1-z).
\]
Thus all further hard jobs have marginal at most $v\le a$ and $y_i\le X_i$.
The number of exceptional soft jobs is at most two, and at most one if $v<d$.
Indeed each configuration with $H$ permits at most one, other configurations
at most three minus the number of the two central jobs present, so the count
in expectation is at most $3-2p-x_2-x_3=1+v$ whereas each has $x>1-a$.

\txt{When $v\ge d$.}
As in (B), discard mass $d$ outside $H$ missing at least one central job on average.
In detail, let $M$ be the mass outside $H$ missing at least one of jobs 2 and 3. If $M\ge d$, take any mass $d$ from it. If $M<d$, take all of it and fill to $d$ from pairs. The discarded integral of the number missing is then $v\ge d$, even if two misses occur on the same atom. Each miss costs at least $w$, so $\sum_{i\in I}w_i-L\ge w$ in (B). This justifies the term $-Dw$ below.
With $b=\max(R,1/6,h)$ no further peak exceeds $b$.
A later job above $b$ requires a configuration outside $H$ missing at least
one of the two jobs. Its marginal is at most $v$, and the total of these
marginals is at most $3v$ by counting zero, three or six such jobs.
Their lengths are bounded by their $X_i$. For one or two such jobs use $X_i\le(v-d)/g$. For $n\ge3$ subtract $nd$ from their total marginal before dividing by $g$. Either way the total length is at most $3(v-d)/g\le1-z$.
Using (B) gives
\[
 P-5/3\le-hc+E+G-(t-b)z,\quad
 G=w-t-Dw-C_2-C_3+t(u-U).
\]
If $h\ge w_*$, then $G+2/78\le hc$ as follows.
When $U\le1/5$, $G\le(1-D)/2-t+14D/144+te<7/50$.
For $i=2,3$ the central bounds give
\[
  C_i\ge w/3-(1-w)y_i/3-mw_i
       -(3k/5)w_i(1/2-w_i)\,\mathbf1_{\{y_i\le e+1/10\}} .
\]
Thus $G\le(1-w)(W-1)/3-Dw+m+te$ plus the sum of the two indicated corrections. When $W\le9/8$, it follows that
\[
 G\le 1/36-D/3+m+k/15+te<1/25
\]
using $\sum_{i=2,3}w_i(1/2-w_i)\le1/9$.
In the remaining case $W>9/8$ we have $U<1/2$ and $y_i>1/8>e+1/10$.
Hence $W\le2(1-u)\le2(1-U)$, and
$G\le2(1-2U)/9-D/3+m+te$. The desired linear inequality follows at
both $U=1/5$ and $U=1/2$.

For $h\le w_*$, $E=0$ and the right side is convex in $h$.
It remains to check $h=0$. Set $Z=1/2-w$,
$\lambda=\min(2(w-t),1/6)\le t-\max(R,1/6)$ and
\[
  B_*=\tfrac12\big(w-t-Dw+\lambda+(t-\lambda)e\big).
\]
Since $t(u-U)-\lambda u\le(t-\lambda)e$, it is sufficient that
$\lambda y_i+C_i\ge B_*$ for $i=2,3$.
For $y_i\le1/2$ use the smaller of the ordinary and corrected central lower bounds
on their respective intervals. The following three endpoint expressions suffice.
\[
 w(t-m-3kZ/5),\quad w(t-m-3kZ/5)+(\lambda-t+kw)(e+3Z/5),
 \quad w(t-m)+(\lambda-t+kw)/2 .
\]
They arise by substituting $w$ for $w_i$ and $Z$ for $1/2-w_i$, which
only decreases the lower bound. After subtracting $B_*$ the expressions are,
in the same order, positive multiples of the polynomials in the table.
\[
\begin{array}{c|cc}
     &t\le w\le5/12&5/12\le w\le1/2\\ \hline
 1 &3840w^2-22886w+9243 &7680w^2-8800w+3081\\
 2 &-7488w^2+682w+1131&377-352w\\
 3 &106w-13&480w-13
\end{array}
\]
All are positive by monotonicity on the stated intervals.

For $y_i>1/2$ use
\[
  \lambda y_i+\max\{(w-(1-w)y_i)/3,-DZ(3y_i-2)_+\}.
\]
It is nonincreasing until the lines meet. For $w\le2/5$ they meet at
$w/(1-w)$, and for $w>2/5$ at $(w-6DZ)/(1-w-9DZ)$.
Checking the meeting point suffices when $\lambda\ge3DZ$. For $\lambda<3DZ$
we have $w<9/25$ and can check $y_i>2/3$ directly via
$2\lambda/3-7D/144\ge B_*$ (a linear inequality on $[t,9/25]$).
At the meeting point, subtracting $B_*$ and clearing positive denominators
gives respectively, on $[t,2/5],[2/5,5/12],[5/12,1/2]$,
\[
 21522w^2-16283w+3081,\quad
 608976w^2-467482w+89817,\quad
 170880w^2-139416w+29939 .
\]
For the comparison at a crossing, the denominator $1-w-9DZ$ is positive since $w\le1/2$ and $Z\le1/6$. On either side of the crossing the slopes before adding $\lambda$ are $-(1-w)/3$ and either zero or $-3DZ$. Thus $\lambda\le(1-w)/3$ and the test for $\lambda<3DZ$ covers the only possible later descent. The leading coefficients are positive and the respective discriminants are \(-101039\), \(-246169244\) and \(-1027084224\).
\txt{When $v<d$.}
Discarding all configurations outside $H$ missing a listed job leaves residual
capacity at most $R$ in each of the remaining configurations outside $H$.
No later positive job weighs more than $\max(R,h)$ because its marginal would
be below $d$. Thus with $b=\max(R,h)$,
\[
 P-5/3\le-hc+E+w-2/3+A R+bz.  \tag{K}
\]
The bound $w_iX_i\ge ty_i-D(1/2-w_i)(3y_i-2)_+$ gives
\[
 z\le1+e-(\gamma-U)R-3wv/g,\quad
 \gamma=\begin{cases}2-3D,&R<1/4,\\ 2-7D/4,&R\ge1/4.\end{cases}
\]
For the derivation add $y_i\le3w_iX_i+3D(1/2-w_i)(3y_i-2)_+$ for $i=2,3$. Use $X_i=A-(q-x_i)/g$ and $\sum_{i=2,3} w_i(q-x_i)\ge wv$. Since $3A=2-U$, the constant before the correction becomes $1+u-U-(2-U)R-3wv/g$. The corrections cost at most $3DR$ or, on the second range, $7DR/4$. Indeed the basic bound corresponds to $(3y_i-2)_+\le1$ and the sharper one
uses $w_i\le5/12$ and $3y_i-2\le7(w_i-t)\le7/12$.
Hence
\[
 w-2/3+AR+Rz\le Q(R)-3wR v/g,\quad
 Q(R)=-1/6+(7/6+e)R-\gamma R^2\le DR .
\]
On $[0,1/4]$ the quadratic with the smaller $\gamma$ minus $DR$ increases
to \(-7/4160\), with positive derivative at \(1/4\). With the larger \(\gamma\) it equals
\(-97R^2/52+3439R/3120-1/6\), of discriminant \(-278879/9734400\).

For $h\ge w_*$ use $b\le t$. We check that
$B=w-2/3+AR+tz$ satisfies $B+1/78\le w_*c$.
For $U\le1/2$ use respectively the last bound on $z$ and $z\le1-u$ to get
\[
 B\le 1/6+te-(1/2-D)R,\qquad
 B\le 1/6-U/3+R/6.
\]
Combining with weights $3/10$ and $7/10$ yields
$B\le1/6+e/10-7U/30$, which suffices by checking the endpoints.
For $U\ge1/2$ use $z\le u+2A-1\le(1+U)/3\le2/3$
and $A\le1/2$, giving $B\le1/18$.
For $1/9\le h\le w_*$ use convexity of the right side of (K) with $E=0$.
The endpoint $h=w_*$ was covered. At $h=1/9$, if $b=h$, use
$w-2/3+AR\le-w/3$ and $z\le1$. If $b=R$, use $Q(R)\le D/3<c/9$.
Likewise when $h<1/9$ and $R\le1/6$ either $b=h$ or $Q(R)<0$.

It remains to consider $h<1/9$, $R>1/6$. If the first positive soft job
has weight at most $1/7$, use $b=1/7$ in (K) to obtain
\[
 w-2/3+AR+z/7\le-1/6+(1+e)/7+R(1/6-(2-3D)/7)<0 .
\]
If there is no soft job the result is immediate. Otherwise the first such
job has weight $T>1/7$ with $T\le R$ and occurs outside $H$ only.
We may assume $z\ge D$, since $w-2/3+AR\le-w/3$.

Write $m_T=q-x_T$. When $m_T+v\ge d$, make the discarded mass first include
all configurations missing a listed job, then as many as possible missing $T$.
To check overlap, let $M\le v$ be the mass already chosen for missing a listed job. If every atom missing $T$ is removed, its removed mass is $m_T\ge d-v$. Otherwise all $d-M$ additional mass misses $T$. In either case the retained marginal of $T$ is at least $x_T-d+(d-v)$. Since $T>h$ implies $x_T\le q<1-a$, this soft job satisfies $y_T\le X_T$. Thus charging $T y_T\le T X_T$
explicitly saves $T(d-v)/g$ in (K). Also $b$ can be reduced from $R$ to $T$.
Together with the saving in the preceding quadratic estimate this yields
\[
 P-5/3\le DR-3wR v/g-T(d-v)/g-(R-T)z\le0 .
\]
If $m_T+v<d$, include every configuration outside $H$ missing a listed job
or $T$. After adding $T$ to the retained list, use $b'=\min(T,\max(R-T,h))$
since any later positive job above $\max(R-T,h)$ would have marginal below $d$.
If $T$ is skipped then $z+y_T\le1$, and
$P\le1+w+A(R-T)+b'(z+y_T)\le1+w+R\le5/3$.
If $T$ opens then
\[
 P\le1+w-hc+T+A(R-T)+b'(z+y_T-1).
\]
Here $z\le1+e-(1-3D)/6\le1-D$, so $z+y_T-1\le c$.
Consequently
\[
  P\le1+w+T+(R-T)(z+2A-1)
   \le1+w+\max\{R,R(4/3+e-(2-3D)R)\}.
\]
Here $z+2A-1$ is bounded above by
$4/3+e-(2-3D)R+U(R-2/3)$, and the last term is nonpositive.
Maximizing the affine expression in $T$ on $[0,R]$ gives the
displayed maximum. Using $w\le(1-R)/2$, this is at most $5/3$ since $-1/6+(5/6+e)R-(2-3D)R^2$ has negative
discriminant \(-347483/748800\) and leading coefficient \(-23/13\).

\txt{Closing the argument.}
If the list is empty its peak sum is zero. Otherwise the first size is at most $2/3$ or larger. In the first range we handled zero or one, three, and two expensive openings. In the second range the first hard opening is present, and the only remaining possibility is a second hard opening. That case was split according to whether a noncentral job occurs through that opening and, if none does, whether one or two additional central jobs are needed. The bound just proved covers the last possibility. Restoring the fixed load as in the first paragraph proves Lemma~\ref{localbound}. \hfill$\square$

\clearpage\markboth{Weight compression}{}
\section{Exactly five thirds in strongly polynomial time}
\label{sec:comp-round}

The distinction between finding an orientation and evaluating the
configuration threshold is useful. We can preserve the
first task by compressing the weights before calling the polynomial
algorithm of Sections~\ref{poly} and~\ref{calc}.

\begin{lemma}
For integral job sizes the trial algorithm of Section~\ref{poly}, with the
integer search of Section~\ref{basics}, constructs an orientation of height at most
$(5/3)T_{\rm conf}$.
\end{lemma}
\begin{proof}
At any trial value at least $T_{\rm conf}$, a full distribution over
configurations gives a solution to each ordered-list refinement. Group
the configurations by the jobs larger than $1/7$ in trial units and by
the first absent member of the prescribed list. Each small job has its
actual conditional inclusion probability on each group. This works
for every list at the same point in marginal space. Therefore every
failure certifies $T<T_{\rm conf}$. Acceptance supplies the required
refinements for the lists at the accepted point and hence a schedule
of height at most $(5/3)T$ by Section~\ref{calc}.

The configuration threshold is a subset sum, since the finite families
of permitted configurations change only at subset sums, with fixed
jobs included. For positive integral sizes the threshold is thus a
positive integer. The integer search starts with lower endpoint zero
and upper endpoint the sum of all weights with any orientation. At
termination the lower endpoint is strictly below $T_{\rm conf}$ and the
upper endpoint is one more, so the upper endpoint is at most
$T_{\rm conf}$. The all-zero instance is immediate.
\end{proof}

\begin{theorem}\label{seriesstrong}
For arbitrary nonnegative rational job sizes, Graph Balancing admits a
deterministic strongly polynomial algorithm that constructs an
orientation of height at most $(5/3)T_{\rm conf}$.
\end{theorem}
\begin{proof}
Omit zero jobs and let $m>0$ count the remaining jobs, including loops.
Use the weight reduction of Frank and Tardos\footnote{A.~Frank and
\'E.~Tardos, An application of simultaneous Diophantine approximation in
combinatorial optimization, \emph{Combinatorica} 7 (1987), 49--65.
DOI 10.1007/BF02579200.}
on their weight vector $w$ with $N=8m+1$. It produces an integral
vector $\widehat w$ with
\[
  \|\widehat w\|_\infty\le 2^{4m^3}N^{m(m+2)},\qquad
  \operatorname{sign}(b^\top w)=\operatorname{sign}(b^\top\widehat w)
  \quad(b\in\mathbb Z^m,\ \|b\|_1<N)
\]
using a number of arithmetic operations polynomial in $m$ and
$\log N$, with polynomial intermediate bit lengths. Unit coordinate
vectors show that $\widehat w$ is positive.

Write $w(A)$ for the sum on a subset of jobs $A$. Take $C$ such that
$T_{\rm conf}=w(C)$. No computation of $C$ is needed. The signs for
$b=\mathbf 1_A-\mathbf 1_B$ preserve all comparisons and ties between
subset sums. Thus, in the ordered sequence of subset sums, the same
configurations become available at each step for both instances.
Once a configuration family is specified, the full configuration LP
uses only incidences. Its first feasible threshold on the compressed
instance is therefore $\widehat w(C)$.

Apply the preceding lemma to $\widehat w$. At every vertex the set
$A$ of jobs received satisfies
$3\widehat w(A)-5\widehat w(C)\le 0$. The vector
$3\mathbf 1_A-5\mathbf 1_C$ has norm at most $8m$, so the same
inequality holds for $w$. Restore any zero jobs arbitrarily. The
entire compressed instance has bit length polynomial in the graph
size. Consequently the bit-polynomial algorithm applied to this
instance uses a strongly polynomial number of operations.
\end{proof}

The proof requires no assertion that the compressed and original
relaxations with conditional fractions have identical projections.
Only the full configuration families and the final load comparisons
need to be preserved. In particular, the algorithm does not compute
$T_{\rm conf}$ exactly. The same argument applies to any fixed positive
rational factor $a/b$ by using $N=(a+b)m+1$.

\section{A lower bound for all scalar length rules}\label{sec:universal}

The star in Section~\ref{poly} saturates a peak estimate for a particular choice of lengths. A peak sum can overestimate the load actually attained by a matching. To prove a lower bound for every matching we will count the unused slots in many copies of a tree.

Fix the input marginals. We allow the algorithm to examine the entire graph and the entire vector before deciding how to transform them. Equal pairs of weight and marginal must receive equal lengths. The point of the construction is to provide a single input on which no subsequent tie breaking can help.

Before matching, suppose that an edge of weight \(w\) and local marginal
\(x\) receives length \(F_w(x)\in[0,1]\), where
\(F_w(x)+F_w(1-x)=1\). Each vertex packs its lengths consecutively into
unit slots, in any order. A job may use any slot that it overlaps in
positive length. We allow arbitrary functions, including discontinuous
and nonmonotone ones.

\begin{thm}\label{thm:universal}
For every \(\varepsilon>0\), there
is a simple bipartite graph with at most three distinct positive rational
weights and \(\OPT=T_{\rm conf}=1\), together with rational marginals
from a distribution on optimal orientations, such that for every
family of scalar length functions, every covering slot matching has
makespan at least \(5/3-\varepsilon\). The functions may be chosen
after the graph and its marginals are known.
\end{thm}

\begin{proof}
\txt{Parameters and the counting idea.}
Choose an integer \(K\ge3\) and put
\[
  \delta=\frac1{6K},\qquad G=6\delta,\qquad W=1-G,\qquad H=W/2,\qquad
  C_*=12(2K+1).
\]
Take \(n\) a multiple of \(2K\), set \(t=1/n\) and \(m=nH\).
Choose \(K\) first and then \(n\) sufficiently large that \(m\ge2\),
\(n\ge36\) and \(10\delta+(2C_*+3)t\le\varepsilon\).
The three weights are \(W,H,t\). We call the jobs of weight \(t\) tiny.

At a vertex of total length \(L\) there are \(\lceil L\rceil\) slots.
A covering matching exists. Indeed the lengths of the intersections with the slots give a fractional matching covering the job side, so Hall's inequalities hold. Since the lengths of each job sum to one, every covering matching leaves
fewer slots unused in the whole graph than there are vertices. We will
construct many copies of a tree of jobs of weights \(W,H\). In each
copy some vertex receives all its tree jobs, since a finite oriented
tree has a sink. The count of unused slots will force at least one such
sink to receive many tiny jobs too.

\txt{Choosing two adjacent probabilities.}
First fix any scalar rule. At the end we combine all possible
constructions into a single graph independent of this choice.
If \(F_t(1/6)\ge1/3\), take the complete bipartite graph \(K_{n,6n}\)
with all jobs tiny. Give each vertex on the side of size \(n\) marginal
\(1/6\) on each edge. At each such vertex choose a uniform \(n\)-subset
of the \(6n\) jobs, independently across these vertices. The other
side can receive every remaining job. Each of its vertices has at most
\(\lceil 2n/3\rceil\) slots. Hence the average matched load on the side
of size \(n\) is at least \(6t(n-\lceil 2n/3\rceil)\ge2-6t\ge5/3\).

Otherwise \(F_t(1/6)<1/3\), whereas \(F_t(1/2)=1/2\). Along the grid
from \(1/6\) to \(1/2\) in steps of \(\delta\), stop at the first
point whose value is at least \(1/3\). Write \(p\) for its predecessor
and \(b=p+\delta\). Thus
\[
                F_t(1-p)>2/3,\qquad F_t(b)\ge1/3.
\]
Only these two values of the tiny-job rule will matter.

\txt{A tree with prescribed marginals.}
Build a rooted branch with one outgoing edge whose far endpoint is
still unspecified. The terms incoming and outgoing here describe the
construction order only. All tree edges may be oriented either way.

\begin{enumerate}
\item Begin with a vertex incident to an outgoing \(W\)-edge at marginal
\(p\). Give it \(2m\) tiny jobs at marginal \(1-p\) each. Choose the
\(W\)-edge with probability \(p\) and all tiny jobs otherwise.
\item Add a vertex at the other end of the \(W\)-edge. Its marginal
there is \(1-p\). Give this vertex an outgoing \(H\)-edge at marginal
\(p\) and \(m\) tiny jobs at marginal \(b\). Choose exactly one of
the two tree edges with the indicated probabilities.
\item When a branch ends with an outgoing \(H\)-edge at marginal
\(r<1/2\), take two copies and attach their outgoing edges to a new
vertex. At this vertex the two edges have marginal \(1-r\) each.
Add an outgoing \(H\)-edge at marginal
\[
                      s=\min\{1/2,2r-p+\delta\},
\]
and \(m\)
tiny jobs at marginal \(b\). Number the two incoming edges \(1,2\)
and the outgoing one \(3\). Choose the tree edges by the following law.
\[
\begin{array}{c|cccc}
 \text{chosen set}&\{1,2\}&\{1,3\}&\{2,3\}&\{3\}\\ \hline
 \text{probability}&1-s&s-r&s-r&2r-s
\end{array}
\]
These probabilities are nonnegative since \(2r-s\ge p-\delta\),
and they sum to one. Each incoming
edge has marginal \(1-s+s-r=1-r\), and the last edge has marginal
\(2(s-r)+2r-s=s\).
\end{enumerate}
When \(r=1/2\), join two copies by identifying their outgoing edges
as one edge with both marginals \(1/2\). Until the cap is reached,
\(r-p+\delta\) doubles at each repetition, starting at \(\delta\).
The cap corresponds to \(1/2-p+\delta\le(2K+1)\delta\).
Thus there are \(h\le\lceil\log_2(2K+1)\rceil\) repetitions of
step 3. Starting with two vertices and replacing the branch size \(B\)
by \(2B+1\) gives a tree of \(C=6\cdot2^h-2\le C_*\) vertices.
We call these the primary vertices.

\txt{Fitting the tiny jobs in steps 2 and 3.}
In both steps an outcome with just one \(H\)-edge has probability
\(\beta\ge p-\delta\), namely \(p\) or \(2r-s\). On a subevent of
mass \(\min(\beta,b)\) take all \(m\) tiny jobs. Their weight is \(H\).
The missing marginal per tiny job is \(a=(b-\beta)_+\le2\delta\).
An outcome of tree weight \(W\) has probability at least \(1/2\), namely
\(1-p\) in step 2 or \(1-s\) in step 3. On a subevent of that
outcome of mass \(\mu=Ha/G\) take a uniform subset of \(G/t\) tiny
jobs. This is possible because \(G/t\) is an integer at most \(m\)
for \(K\ge3\) and \(\mu\le2H\delta/G\le1/6\).
The resulting weight is \(W+G=1\) on this subevent. Each tiny job
gains precisely the missing marginal, since
\[
                   \mu\frac{G/t}{m}=\frac{Ha}{G}\frac{G}{H}=a.
\]

\txt{Realizing a simple graph and a joint distribution.}
Make \(2m\) copies of the tree. For each vertex position \(i\) let
\(d_i\in\{m,2m\}\) be its prescribed number of tiny jobs. Introduce
\(d_i\) new neighbors for this position and join each to all \(2m\)
copies of \(i\) by tiny edges. Each new neighbor can receive all its
edges since \(2mt=W\). The graph is simple and bipartite, using the
same two-coloring in every tree and the opposite color at each new
neighbor.

The local laws give an actual joint distribution. Choose a root of
each tree and sample its local set. Proceed away from that root,
sampling each child's law conditional on the orientation already
decided for its parent edge. Complementary marginals ensure that the
conditioning event has the required probability, so induction gives
every prescribed local law. Send all unchosen tiny jobs to the new
neighbors. Every resulting load is at most one.

\txt{Every matching incurs a large load.}
There are at most \(4mC\) vertices. Select one sink in each tree after
matching. Among the \(2m\) selected vertices some sink has at most
\(2C\) unused slots. If its tiny jobs have marginal \(x\), then it
has at least \(d_iF_t(x)\) slots, and at most three are used by tree
jobs. Its load is therefore at least
\[
 \begin{cases}
 W+2mt\cdot(2/3)-(2C+3)t,&\text{in step 1},\\
 3H+mt\cdot(1/3)-(2C+3)t,&\text{in steps 2 and 3}.
 \end{cases}
\]
Both expressions equal \(5W/3-(2C+3)t\ge5/3-\varepsilon\).
Indeed the first expression starts at $W+2W/3$ and the second at $3W/2+W/6$. Both start at $5W/3$, and $5(1-W)/3=10\delta$. Subtracting the unused-slot allowance therefore gives the promised bound. The argument uses no choice of slot order or tie breaking.

\txt{One instance for every rule.}
Take the disjoint union of the first graph \(K_{n,6n}\) and all the
tree constructions, one for each of the \(2K\) possible grid values
of \(p\). Their distributions depend only on the grid, so we can
take their product before the functions are chosen. For every choice
of functions at least one component forces the asserted load, because
a slot matching restricts to a covering matching in each component.

Finally append a disjoint \(K_{2n,2n}\) of tiny jobs. Orient it with
indegree \(n\) everywhere, for instance by cyclically assigning half
the edges to each side. Its average load is one, so even the
configuration threshold is at least one. This normalizes both optima
without affecting the other components.

\txt{Size.}
For example \(n=200K^2\) gives
\(10\delta+(2C_*+3)t\le2/K\). Hence accuracy \(2/K\) requires only
\(n=O(K^2)\). Each of the \(2K\) tree constructions uses
\(O(nK)\) vertices and \(O(n^2K)\) edges. The entire graph has
\(O(K^4)\) vertices and \(O(K^6)\) edges.
\end{proof}

The theorem concerns a guarantee required for every supplied feasible
marginal vector. Section~\ref{sec:forced} will remove this restriction for choices among optimal configuration LP solutions. Changing lengths using information about neighboring jobs or rounding by a different method remains possible.

\paragraph{Checking the arithmetic.}
In each quadratic test above the sign follows from the displayed coefficients and the discriminant $b^2-4ac$. To check the six endpoint expressions one can subtract $B_*$, use the two branches of $\lambda$ and multiply by a common positive denominator. For each resulting polynomial on $[l,h]$ evaluate both endpoints and, for a convex quadratic, the point $-b/(2a)$ if it lies in the interval. This suffices because the derivative is affine. The scalar obstruction uses a geometric progression only until the first capped value and was proved for arbitrary $K$ above.
\clearpage\section{A saving in terms of the largest job}\label{sec:saving}
The bound in Section~\ref{calc} has two different sources of tightness.
Three openings near weight $1/2$ can leave a tail of height close to
$1/6$. A job near weight one can instead leave a tail near $2/3$.
We change the lengths of some small jobs to reduce the first loss.
We pay for the change in the second case out of the distance of the
largest weight from one. The constants below are conservative.

\begin{thm}\label{saving:th}
For arbitrary positive rational weights, let $w_{\max}$ be the
largest weight of a job with two choices, or zero if none remains.
There is a strongly polynomial algorithm returning an
orientation of height at most
\[
 \frac53 T_{\rm conf}
       -10^{-9}(T_{\rm conf}-w_{\max})
 \ \le\ \frac53\OPT-10^{-9}(\OPT-w_{\max}).
\]
\end{thm}
The improvement is positive when the largest two-choice job is below the
benchmark in question. There is no uniform constant improvement in
this statement. We first prove the estimate without compression
and then preserve it by a larger sign test.

\subsection{The modified rule}
At a feasible trial $T$ scale all sizes by $T$ as before. Write
$\sigma=1-w_{\max}/T$ and $\xi=10^{-7}\sigma$. If $\sigma=0$
use the original rule. Otherwise change only jobs of normalized
weight $w\le1/5$. Replace $y$ by the length
\[
 \widehat y=\begin{cases}
 y-\xi,&1/4\le x\le9/20,\\
 y+\xi,&11/20\le x\le3/4,\\
 y,&\text{otherwise}.
 \end{cases}
\]
Here $y=X$ on the two changed intervals. The lengths remain positive
and below one on those intervals, with complementary lengths at
opposite ends. The set of jobs of positive length, and hence the
ordered-list refinement, is unchanged. The thinning at length one
does not move any job into a changed interval. The opening status
of every job above $1/5$ is also unchanged. Fixed loads are split
only for the analysis into pieces of weight at most $1/7$ as in
Section~\ref{calc}. None of these pieces can be the first job
of weight above $2/3$, and none has its length changed.

Let $\widehat P$ be the new sum of peaks and
$r_i=(\widehat y_i-y_i)_+$. At each vertex
\begin{equation}\label{saving:cost}
                  \sum_i w_i r_i\le4\xi,
\end{equation}
since every changed job has $x_i\ge1/4$ and $\sum_iw_ix_i\le1$.
This bounds an error in a sum of lengths. It does not bound the
change in the sum of peaks. A tiny increase can open a whole slot.
We therefore apply the peak estimates afresh to the modified lengths,
including the ceiling in each prefix. We prove
\begin{equation}\label{saving:goal}
                       \widehat P\le5/3-.01\xi.
\end{equation}

\subsection{First weight at most two thirds}
All hard lengths are unchanged. In (2), (3) and (5) add the error
$\mathcal R=\sum_{i\notin J}w_i r_i$ for the tail, using only
jobs outside the distinguished openings $J$. Every threshold in
the two-expensive-opening argument is at least $1/4$, so none of
its prefix or opening tests changes. For three expensive openings
and $Y\ge2$ the proof of (7) remains valid. Every outside job above
its threshold $b$ satisfies $x_i\le2-Z<1/2$ and its length can only
decrease. For $Y<2$ the threshold used was $t$. Thus all the earlier
upper estimates in this range apply to $\widehat P$ with this added
error. The old $E$ always denotes the error for the original lengths.

\txt{Locating a possible violation.}
We record the numerical margins explicitly. With at most one expensive
opening the gap in (5) exceeds $.008$. With two, the first four
bounds, for $Y\le1$, incompatibility, no other job above $1/4$,
and $u\le3/8$, have gaps exceeding respectively
$.003,.014,.006,.009$ by substitution at the endpoints used there.
The no-third-peak bound following (14) has gap above $.028$.
For (15) the saving in (14) can be increased by $10^{-5}$.
Indeed if $y_2<1/2$ the gap in $c/2-m/2-h_0U/2$ over $7U/24$
is at least $.039$. For $y_2\ge1/2$ keep $2-3D$ in the
intersection calculation. This improves the bound by at least
$(2-3D-7/4)U/6$, which exceeds $10^{-5}$ for $U\ge1/100$.
For $U<1/100$ and $\rho_2\ge1/20$ compare $c\rho_2\ge1/240$
with $7U/24$. For smaller $\rho_2$, the second job is medium, so
$\gamma_2\ge .49m(1-2\rho_2)$.
On $0\le\rho_2\le1/20$, if $U<1/200$ this alone suffices.
If $1/200\le U<1/100$ use instead the intersection improvement
$(2-3D-7/4)U/6>10^{-5}$. The final large-marginal subcase after
(16) has gap at least $u(1/6-D)$.

In the three-opening case use the notation of (8). All its
case estimates together give
\begin{equation}\label{saving:loc}
 \widehat P-5/3\le \mathcal R-
          \min\{10^{-6},\,9\cdot10^{-4}W\}.
\end{equation}
Here are details on the small margins in this assertion. The
positive-error case has a gap above $.01$. In the incompatible
case with $y_1<1$ the coefficient of $W$ is below $-.17$.
For $y_1=1$ the bound at $W=.04$ has gap above $.002$ and
the large-$\rho_3$ estimate has gap above $.11$. In the two
remaining estimates the $U$ coefficients are negative and the
$W$ coefficients are at most
\[
 D+m-(1/6-m)3/5,\qquad
 D+m+(e+.024)/3-.46h_0<- .0009,
\]
respectively, both below $-.0009$.
In the compatible moderate-$Z$ case the first quadratic, the
quadratic with coefficient $3097/29250$, and both bounds from (12)
have gaps above $10^{-5}$. This follows by evaluating each at its
vertex or the nearer endpoint, as appropriate. For $W<.006$ in
(12) one may use $A\le.012$ in its first two terms. The remaining
linear bound is $(D+m)A-W/3\le-.17W$. For large $Z$ the linear
bound is $DA-W/3\le-.17W$ and the final quadratic has gap above
$10^{-5}$. These comparisons prove~\eqref{saving:loc}.

Suppose now that~\eqref{saving:goal} fails. We necessarily have
three expensive openings, $E=0$ and, by~\eqref{saving:cost}
and~\eqref{saving:loc}, $W<5000\xi\le.0005$.
All three weights are between $1/2-W$ and $1/2+W$. If $Z>2-d$,
all other positive jobs have weight at most $A\le2W$. Apply (2)
at $A$ and bound the outside lengths by their fractional weight
divided by $g$ plus $\mathcal R$. This gives
\[
 \widehat P\le 3/2+3W+A+
       \frac{1-(1/2-W)(2-d)}{g}+4\xi<1.55 .
\]
So $Z\le2-d$ and $L\le s$.

\txt{The outside jobs of large marginal.}
The central lower bounds give
\begin{equation}\label{saving:nu}
                     \nu\ge m(Y-2)-W.
\end{equation}
Indeed, summing $m w_i(2y_i-1)$ gives at least
$m(Y-3/2)-3mW$. One possible full heavy job loses at most
$m(1/2+W)$, and the medium corrections cost at most $3h_0W/2$.
For $Y<2$, insert this estimate in (8) at $t$, obtaining
\[
   \widehat P-5/3\le4W+4\xi-(1/6-m)(2-Y).
\]
Thus $Y>1.98$ in all cases. By (6), $2-Z<.4$.

A configuration containing two of the opening jobs has room for
at most $2W$ of further load. The mass of configurations with fewer
than two is at most $2-Z<.4$. Every outside job with $x_i>.45$
therefore contributes more than $.05w_i$ on the configurations with
a pair. This holds for fractional small jobs as well, since each
conditional fraction is at most one. Hence
\[
             \sum_{i\notin J:\, x_i>.45} w_i\le40W,
             \qquad \mathcal R\le40W\xi .
\]
Using this sharper bound in~\eqref{saving:loc} yields
$(.0009-40\xi)W<.01\xi$, so $W<12\xi\le1.2\cdot10^{-6}$.

\txt{A saving from the small jobs.}
Apply (2) and the proof of (3) at $b=1/6+W/3$ if $Y\ge2$.
For $Y<2$ take $b=.18$. This latter choice still bounds every
later peak. In fact no further job above $.18$ can occur with a
pair of the three opening jobs. With one or none at most two or
five such jobs fit. As in (7), with $2-Z<.4$ the length of these
further jobs is at most
\[
 \max\{2(.4-d)/g,\ (2.5\cdot.4-3d)/g\}<1 .
\]
Thus together with $Y<2$ they occupy no more than three slots.
For $Y\ge2$ use (8) at the indicated $b$. For $Y<2$ combine
one tenth of the bound at $.18$ with nine tenths of the bound at $t$.
Use the same discarded mass for both. In (8) we therefore have
\[
 \eta=W/3\quad(Y\ge2),\qquad
 \eta=.1\cdot.18+.9t-1/6>.151\quad(Y<2).
\]
In particular $(\eta-m)(Y-2)\le0$. We now show that the part
of (8) preceding $D(L-s)$ and $\mathcal R$, including the terms
on the second line of (8), is nonpositive.

If the first job is not a full heavy job, the derivation of
\eqref{saving:nu} gives $\nu\ge m(Y-3/2)-W$, since no full-heavy
correction is needed. The bound is then at most $4W-m/2<0$.
Otherwise $\rho_1=0$ and $\gamma_1=0$. For $i=2,3$ set
$B_i=1/2-w_i$. By (C),
\[
 \gamma_i+B_i\rho_i/3\ge m(2y_i-1)/2-mB_i.
\]
Indeed, the possible correction $h_0 B_i/2$ occurs only at
$\rho_i\ge71/80$ and is covered by $B_i\rho_i/3$.
If $V\le U$, summing yields at most
$(D+m)(U+W)-W/3<0$ for $W>0$, and at most zero for $W=0$.

For $V>U$ we have $y_2\le e+3U/5$ as in the incompatible case.
If $\rho_3<e+3W/5$, the stronger inverse bound for job 3 saves
an additional $h_0 w W$. Consequently the expression is at most
\[
       (D+m)(U+W)-U/3-.49h_0W\le0 .
\]
Otherwise $2-Y=\rho_3-y_2\ge3(W-U)/5>0$, where strictness
uses $W\ge V>U$. The expression is at most
\[
       (D+m)(U+W)-U/3-(.151-m)3(W-U)/5\le0.
\]
Both coefficients are negative. This proves the claimed sign.
It is important here to keep most of the estimate at $t$ for
$Y<2$ while using the estimate at $.18$ to obtain a tail saving.

Let $p_j$ denote the probability of exactly $j$ opening jobs and put
$M_0=p_0+p_1$. We have
$2p_0+p_1=2-Z$. Also
\[
 (Z-3d)/g=\sum_{i=1}^3 X_i=(3+Y)/3+\sum_{i=1}^3\gamma_i/w_i.
\]
To bound $M_0$ from below, we first justify that $2-Z>.34$.
If $Y\ge2$, (8) with $\eta=W/3$ and $L\le s$ gives
$\nu\le 4W+\mathcal R+.01\xi$. Together with
\eqref{saving:nu} this implies $Y<2.002$. If $Y<2$ the same
upper bound on $\nu$ follows since $\eta(Y-2)\le0$.
As $|X_i-(1+y_i)/3|\le1$, we have
$\sum_i\gamma_i/w_i\le2\nu+6W$. The display now gives
$Z<1.66$.

In particular $M_0>.17>d$. Discard the same fraction $d/M_0$ of
each atom with zero or one opening job. From here on $L$ is the mean for this choice in both estimates. The sign calculation above was independent of $L$, and this choice still gives $L\le s$. In estimating the outside
jobs this leaves at least $x_i-d$ of each marginal, as usual,
and the mean opening weight removed is at most $s$.
If $M_0\le.30$, then $p_0>.04$ and the mean removed is at most
$s(1-.04/.30)$. This saves more than $.004$ in (8), a contradiction.
Assume $M_0>.30$. In the estimate with the smaller cutoff $b$, for any outside job with $x_i<1/4$, the removed
amount is at most $dx_i/M_0<5d/6$. As throughout the peak calculation we count only jobs of positive length. For these jobs $x_i-d=gX_i>0$. The additional retained weight divided by $g$ is at least
\[
 \frac{w_i}{g}\bigl(x_i(1-d/M_0)-(x_i-d)\bigr)
 =D w_i(1-x_i/M_0)>D w_i/6 .
\]

For $1/4\le x_i\le.45$ and $w_i\le1/5$ the modified length is
$X_i-\xi$. Thus $w_iX_i-\min(w_i,b)\widehat y_i\ge\xi w_i$.
If $w_i>1/5$, then $y_i\le X_i$ and $b\le.18$,
so the same difference is at least $.1w_iX_i\ge\xi w_i$.
All the preceding savings apply simultaneously. Every later peak
is an outside job, so the outside jobs have total weight at least
$\widehat P-(s+u+w)>.16$. Of this, at most $40W$ has marginal
above $.45$. The savings at the smaller cutoff therefore total at least $.15\xi$.
That estimate receives weight at least one tenth, while the other
one, if used, has no additional loss beyond $\mathcal R$. Hence
\[
                  \widehat P-5/3\le40W\xi-.015\xi
                               <-.01\xi.
\]
This proves~\eqref{saving:goal} when the first weight is at most $2/3$.

\subsection{First weight above two thirds}
We retain the notation $H,s,h,p,q,u,U,A,c$ of Section~\ref{calc}.
Here $h=1-s\ge\sigma$. Thus $\xi\le10^{-7}h$.
The bound $E\le4/78$ for original exceptional soft jobs, with $E=0$
unless $h>w_*$, remains available. In (A), (B) and (K) one can add
the positive length error of the tail, at most $4\xi$. In using
these estimates we still need to check each opening threshold.

\txt{Only one hard opening.}
For $U\ge1/2$ the ordinary bound gives $-hc+E+4\xi$ for the excess
over $5/3$. It suffices since
$c\ge1/3-D$ and $E/h\le(4/78)/w_*<.161$.
For $U<1/2$ use the proof of (J), defining $j$ and the first opening
prefix with the modified lengths. Write
\[
 R_n=\sum_{i\le n}r_i
\]
for the prefix at level $\ell$ after $H$. We verify that (J)
holds after integration with an extra $2R_n$ in its integrand and
the same allowance as before for $\ell\le h$.

When $\ell>h$ and $E_n\ge d$, add $R_n$ to the right of (J).
The original saving $D$ covers $3e+7D/48$ exactly as before.
At $\ell\le h$ a further $R_n$ over the original allowance also
suffices by the direct ceiling estimate. Consider $\ell>h$ with
$E_n<d$ and $j>0$. All $n$ prefix jobs fit together on the
retained mass, with $x'_i/g=A$ for each. As before,
$\kappa=\min(2e,U/2)$. One job cannot open the next slot.
Indeed the hard case is unchanged. For a soft job whose length
increases we must have $q\ge.55$, which gives $U<.33$ and
$u+A+\xi<1$. Also two jobs cannot open two more slots.
Without a hard exception this follows from $u+2A+2\xi<2$.
With one, its length plus $u$ is at most one, and the remaining
length is at most $A+\xi<1$.

If $\kappa=2e$, the arguments for $j=1,2$ in (J) now apply without
change. For $j\ge3$ use
\[
       j<U+\sum_{i\le n}(w_i/b_i)A+e+7D/48+R_n
\]
and $e+7D/48<2e$. The same inequality is valid for smaller
$\kappa$. In that case $U<4e$ and (J) is automatic if $j\le2n/3$,
since $(1-U/2)2n/3=nA$.
Suppose $j>2n/3$. Then $n\ge4$ by the bounds just proved and
$u+3A+3\xi<3$ in the absence of a hard exception, or
$1+2A+2\xi<3$ with one. Also $j\ge(2n+1)/3$.
If every hard exception has length at most $.93$, then $R_n>.05$.
To see this, without an exception compare $j$ with
$u+nA+R_n$ and use $u\le e+4e$. With one compare it with
$u+.93+(n-1)A+R_n$ and use $u\le e+U$ and $n\ge4$.
Since $.05>e+7D/48$, the allowance $2R_n$ proves (J).

There remains the possibility of a hard exception of length above
$.93$ in such a prefix. A heavy exception has weight above $1/2$.
For a medium one, $3y_i-2\le7(w_i-t)$ gives $w_i>.44$.
Any deficit in (J) after allowing $2R_n$ is at most $e+7D/48$
by the displayed estimate and $j\ge3$. We account for this deficit
by integrating. The exceptional prefix fits together, so $n\ge4$
implies $\ell\le1/4$ and $h<1/4$. For every level in $[.29,t]$
the prefix is a subprefix, still contains the hard job, and contains
at most two jobs since $.44+2\cdot.29>1$. With one job $j=0$.
With two jobs $j\le1$. In each case (J) has slack at least $.45$,
since $U-2\kappa=0$, $A\ge.65$ and the hard job contributes more
than $1.32A$. Thus $.45(t-.29)>t(e+7D/48)$ pays for all possible
deficits. This proves the claimed integrated estimate without
assuming that individual ceilings vary continuously.

The integral of $2R_n$ is at most $8\xi$ by~\eqref{saving:cost}.
The final inequality following (J) consequently gives
\[
 (1-\kappa)(\widehat P-5/3)
 \le -h(1-\kappa-p/g-5e-7D/48)+E+8\xi
 \le -.15h+8\xi,
\]
where $p\le1/2$, $\kappa\le2e$ and $E/h<.161$.

\txt{A second hard opening.}
The set and order of all hard jobs are unchanged. If a noncentral
job occurs through this opening, (B) and the original savings
give $-hc+E+4\xi$. If the opening occurs immediately after $H$,
the same bound applies except for $U=1$, $Z<1/100$. In that case
every job above $h$ has $x_i\le q=a$, so its length can only
decrease. The proof with $j\le n/3$ still holds. At levels at most
$h$ add the prefix error, which integrates to at most $4\xi$.
The result is at most $-hc+E+hz+4\xi$, with $z\le e+.006$.
Both bounds suffice.

Suppose two further central jobs are needed. For $v\ge d$ every
later job above $b=\max(R,1/6,h)$ has marginal at most $v\le a$,
so the threshold proof is unchanged. At $h\ge w_*$ the estimates
for $G+2/78$ save at least $.001$ below $hc$.
Indeed $w_*(.6-D)-7/50-2/78>.001$ on the first range,
$w_*(1/3-D)-1/25-2/78>.015$ on the second, and on the
third the linear comparison has margins above $.025$ and $.12$
at $U=1/5,1/2$. For $h\le w_*$ interpolate by convexity from the
original nonpositive bound at zero to the strict bound at $w_*$,
using $E=0$ on this interval. In all cases this saves at least
$.001h$ before the error $4\xi$.

For $v<d$ the threshold $\max(R,h)$ in (K) depends only on support.
At $h\ge w_*$ the bound on $B+1/78$ has slack at least $.007$
by the two endpoint tests for $U\le1/2$ and the bound $1/18$ for
$U\ge1/2$. At $h=1/9$ the branch $b=h$ keeps the term $-hc$ and
the other has slack at least $(1/3-D)/9-D/3>.002$.
Convexity covers the intervening range. Below $1/9$, if $b=h$
or $R\le1/6$ in the respective applications of (K), keep the term
$-hc$. The same term is available in the test at $1/7$.

In the last test let $T$ denote the weight of the first positive soft
job as in Section~\ref{calc}, with $h<1/9$, $R>1/6$ and $T>1/7$.
If $z<D$ the estimate from $w-2/3+AR\le-w/3$ leaves $-hc$.
When $m_T+v\ge d$ the explicit charge is now
$T\widehat y_T\le TX_T+Tr_T$, and the saving $T(d-v)/g$ is
unchanged. Retaining $-hc$ in that estimate gives $-hc+4\xi$.
For $m_T+v<d$ the new cutoff $b'$ is again based only on support.
If $T$ is skipped use $z+\widehat y_T\le1$, $b'\le T$ and keep
$-hc$ in the skipped-job estimate. If it opens then
\[
  z+\widehat y_T-1\le c-.03,\qquad
  z+\widehat y_T-1\le z+A-1+\xi .
\]
These follow from $z\le1+e-(1-3D)/6$ and $\widehat y_T\le A+\xi$.
Using $b'\le R-T+h$ gives
\[
 \widehat P\le1+w+T+(R-T)(z+2A-1)-.03h+5\xi
              \le5/3-.03h+5\xi
\]
by the last quadratic test in Section~\ref{calc}.
If there is no soft job, $s+w\le3/2$. This finishes the proof
of~\eqref{saving:goal}.

\subsection{Returning to the original sizes}
Run the trial search on the original integer-scaled weights.
The new rule uses exactly the same ordered lists, so early acceptance
and the certificate for a rejected trial are unchanged. If no trial is accepted, the initial upper endpoint $u$ survives. At termination $u-1<T_{\rm conf}\le u$, so integrality gives $T_{\rm conf}=u$. The initial orientation has height at most $u$, which already meets the improved bound. Otherwise the accepted
trial satisfies $w_{\max}\le T\le T_{\rm conf}$ as in
Section~\ref{sec:comp-round}. Matching and~\eqref{saving:goal}
give height at most $5T/3-10^{-9}(T-w_{\max})$.
This expression increases with $T$. Scaling back gives
Theorem~\ref{saving:th}. The additional operations use rational
numbers of polynomial encoding length. For the strongly polynomial version, write $B=10^9$ and
use the compression in Section~\ref{sec:comp-round} with
$N=8Bm+4$, where $m$ now counts positive jobs, including loops.
Besides the subset order, the identity of a largest two-choice job
$j$ is preserved, breaking ties by index. For a received set $A$
and a threshold set $C$ the sign to preserve is that of
\[
 3B w(A)-(5B-3)w(C)-3w_j .
\]
Omit the last term if there is no such job. Its coefficient vector
has norm at most $3Bm+(5B-3)m+3<N$. Thus the compressed estimate
transfers back, and the operation bound follows as before.
This proves Theorem~\ref{saving:th}.

\subsection{Fixing the largest jobs}
Write $w_{(1)}\ge\dots\ge w_{(m')}$ for the positive two-choice
weights in decreasing order, padding with zeros. The next comparison
uses the integral optimum.

\begin{cor}\label{saving:branch}
For any $k\in\{0,\ldots,m'\}$ one can construct an orientation of
height at most
\[
             \tfrac53\OPT-10^{-9}(\OPT-w_{(k+1)})
\]
in $2^k$ times a strongly polynomial number of operations.
In particular $k=O(\log m)$ preserves strong polynomiality.
\end{cor}
\begin{proof}
Enumerate the directions of the first $k$ jobs, replacing them by
fixed jobs at the chosen heads. Use Theorem~\ref{saving:th} in
each branch and take the best orientation. At least one branch
agrees with an optimal orientation. Its integral optimum remains
$\OPT$, and its largest unfixed weight is $w_{(k+1)}$.
\end{proof}
This gives a strict improvement even when some weights equal the
optimum, provided the first unfixed weight is smaller. One cannot
replace $\OPT$ by the original configuration threshold in this
branch argument without proving that one branch preserves that
threshold.
\subsection{Which vertices can attain equality?}\label{saving:equality}

We return to the original length rule, without the change on small
jobs. Even if jobs of the full trial size are present, equality in
the peak bound requires many exact ties. The following test concerns
jobs incident to a single vertex. It does not impose a common size
set on the graph.

Call a collection of distinct jobs \emph{grouped in triples} if it
partitions into sets of three equal-weight jobs. Different triples may
have different weights. At a positive trial height $T$, call a vertex
a candidate if it has no positive fixed load, is incident to a job
of weight $T$ and satisfies at least one of the following conditions.
\begin{enumerate}
\item Some incident two-choice jobs of weights at most $T/3$ are
grouped in triples and have total weight $T$.
\item There is an incident job of weight $T/2$, and some incident
two-choice jobs of weights at most $T/6$ are grouped in triples
and have total weight $T/2$.
\end{enumerate}
We use only positive jobs here and below. A polynomial test can
keep a superset of the candidates. For example, for each allowed
size $b$ with $n_b$ incidences, add $3b\lfloor n_b/3\rfloor$ to a
running total. Keep the vertex only if the total reaches the target
in at least one applicable condition. This test needs no subset sum
algorithm.

\begin{thm}\label{saving:ties}
At every accepted trial, a vertex of peak sum $5T/3$, including its
fixed load, must be a candidate. If there are no candidates for
$T=w_{\max}>0$, a strongly polynomial algorithm gives height
strictly below $5T_{\rm conf}/3$. In particular this holds if
each weight occurs at most twice at each vertex incident to a
largest two-choice job.
\end{thm}
\begin{proof}
Normalize the trial to one. An important strict inequality in the
proof of Section~\ref{calc} is
$\lceil z\rceil<z+1$ for every real $z$. Consequently (2), and
also (A), are strict whenever their cutoff is positive. Indeed the
length prefix is a step function with finitely many steps and the
strict inequality holds on an interval of positive length. All the
bounds for first weight at most $2/3$ use (2), either directly or
through (3) or (5), at a positive cutoff. They therefore exclude
equality, even after inserting the pieces representing a fixed load.

For first weight $s>2/3$, the estimates preceding this subsection
for this range remain valid with $\xi=0$. They give strictness when
$h=1-s>0$. Thus $s=1$, and the positive marginal of the first job
$H$ excludes a positive fixed load. In the case of one hard opening
with $U\ge1/2$, the ordinary bound uses (A) at $t>0$. In the
case of two hard openings the estimates use (A), directly or
through (B) or (K), except for the special immediate opening with
$U=1$ and $Z<1/100$. If a cutoff in (K) is zero, there is no
positive tail and the first two peaks weigh at most $3/2$ together.
If the last cutoff $b'$ after adding the soft job of weight $T'$
is zero, at most three peaks occur. Even when $T'$ opens,
\[
       P\le1+w+T'\le1+w+R=2-w_2<5/3 ,
\]
where $w_2>1/3$ is the other central weight (possibly reduced
to $1/2$). We are left with exactly two prefix arguments to examine.

\txt{Only one hard opening and $U<1/2$.}
Use the original proof of (J). Equality after integration requires
equality for each prefix that persists on a positive interval of
levels. Look first at the entire list after $H$, by choosing a
positive level below its smallest size. There must be a later peak.
If $E_n\ge d$, the inequality is strict since
$3e+7D/48<D$. Hence $E_n<d$ for this entire list and all its
prefixes. Every job on the list is present in full on the retained
mass $q-d$ outside $H$. This mass is positive.
No hard job can remain on the list, as the factor $w_i/b_i>1$
would make (J) strict for the entire list. To see the last step
explicitly, when $\kappa=U/2$ use $j\le2n/3$ and
$(1-\kappa)2n/3=nA$. For $\kappa=2e<U/2$, the tests for $j=1$
and $j\ge3$ are already strict. For $j=2$ equality requires $n=3$
and all three factors to be one. In either case equality in the
integrated capacity bound requires that the jobs after $H$ have
total weight one, since they are all present throughout the retained
mass $q-d$ and none can be present with $H$.

When $\kappa=U/2$, equality at each level gives $3j=2n$.
This also holds for a level with $j=0$, since equality there
requires $n=0$. Thus each prefix ending at a size boundary has
cardinality divisible by three. Taking differences shows the same
for the multiplicities of all sizes. When $\kappa=2e<U/2$, the
three jobs have total one and each weighs at most one third, so
all three have weight one third. This proves the first condition.

\txt{Immediate second hard opening with $U=1$ and $Z<1/100$.}
Here $h=E=0$ and the final bound is $-2Z/3$, so the second weight
is exactly $1/2$. Write $z$ for the excess length after the second
opening. In the simultaneous trimming estimate $d-v>gz$ because
$v\le mg$, $z\le e$ and $g(m+e)<d$. If any retained configuration
of positive mass outside $H$ misses a tail job, the estimate on
the entire tail is strict. Indeed the gain of $(d-v)/g$ over the
sum of the $X_i$ exceeds $z$, while $j<z+\sum_i y_i$ and
$y_i\le X_i$. Thus all positive tail jobs are fully present
throughout the retained mass outside $H$. Equality in the load
estimate forces their total weight to be $1/2$ and all their
weights to satisfy $w_i=b_i$, as otherwise integration only pays
for $b_i<w_i$. Equality at every size boundary now gives $3j=n$.
The tail is grouped in triples, each of size at most $1/6$ per job.
This proves the second condition.

Finally use the integer trial search and sign preservation of
Section~\ref{sec:comp-round}. If the initial upper endpoint (the
sum of the weights) is retained without an accepted trial, the
orientation already has height at most $T_{\rm conf}$ by the
integer search argument. Otherwise equality against $T_{\rm conf}$
forces equality against the accepted trial and thus a job weighing
the entire trial. The trial must be the largest two-choice size.
The candidate conditions transfer under compression. The equalities
on sums have the form $w(S)=w_i$ or $2w(S)=w_i$, and individual
comparisons use factors at most six. All their sign vectors have
norm at most $8m$ with $m$ the number of positive jobs. Equality
of the final comparison also transfers in both directions. This
proves the theorem.
\end{proof}

Both types of equality occur for the peak estimate. For the first
use the star in Section~\ref{poly}. For the second, use a star
with a unit job, one half and three sixths. At the center take the
unit job with probability $1-a$ and all four other jobs otherwise.
The lengths are $1,e,1/3,1/3,1/3$ in this order. The three peaks
sum to $1+1/2+1/6$. The leaves can receive all jobs absent from
the center. These examples concern peak sums only.

\begin{cor}\label{saving:candidates}
Suppose $\OPT>0$ and a set of $k$ vertices contains all candidates
at $T=w_{\max}$. One can obtain a height strictly below
$5\OPT/3$ using $2^k$ times a strongly polynomial number of
operations. If the weights are integers the resulting height is
at most $\lfloor(5\OPT-1)/3\rfloor$.
\end{cor}
\begin{proof}
First retain the original algorithm's orientation. It suffices when
$T_{\rm conf}<\OPT$, or when $\OPT>w_{\max}$ by the equality
analysis. If there are no two-choice jobs use the exact fixed loads.
For the remaining case consider $\OPT=w_{\max}>0$.

Guess one bit for each listed vertex, indicating whether it receives
a job of size $w_{\max}$ in an optimal solution. For a yes bit
direct every smaller two-choice job away from this vertex. For a
no bit direct every largest job away from it. Reject conflicting
directions. Replace each directed job by its fixed load and run the
original algorithm in the remaining instance of each branch.
Take the best orientation found. The branch agreeing with an
optimum preserves that optimum. In this branch a listed vertex
has either no smaller two-choice jobs or no largest two-choice
jobs. At an unlisted vertex no new triple can appear at the old
threshold, and a new positive fixed load only excludes equality.
Consequently equality at $5\OPT/3$ is impossible in this branch.
The last estimate follows from integrality.
\end{proof}

The corollary permits logarithmically many candidate vertices even
with arbitrarily many largest jobs. Its comparison uses the integral
optimum. Strict improvement for each such finite instance does not
give a smaller uniform approximation constant.

\clearpage
\section{A lower bound even with free choice of the optimal LP solution}
\label{sec:forced}
We give a second construction. Its purpose is to settle the quantifier over
the vector of marginals. With a fixed input vector one could blame a poor
choice of that vector for a bad matching. Here the configuration LP itself
forces all the probabilities needed in the proof. The integral optimum
exceeds the LP optimum by just one unit of the smallest size.

An edge is one job of the indicated weight with its two distinct endpoints
as eligible machines. A configuration at a vertex is a set of incident jobs
of total weight at most the trial height. In the full configuration LP each
vertex has a distribution on its configurations and the two inclusion
probabilities of every job sum to at least one. Call the minimum feasible
height $T_{\rm conf}$. Write $\OPT$ for the least possible maximum load
when each job is assigned to one endpoint.

\paragraph{The class of algorithms.}
Choose any feasible solution at $T_{\rm conf}$. At an endpoint with
marginal $x$ give a job of weight $w$ a length $F_w(x)\in[0,1]$.
Equal pairs $(w,x)$ use equal lengths throughout the instance.
We require $F_w(x)+F_w(1-x)=1$, without monotonicity or continuity.
Lay out the lengths at each vertex consecutively starting at zero
in any order, splitting at positive integers to obtain slots. Use any
matching that assigns every job to a slot it overlaps in positive length.
Each slot has room for one job. All choices, including the functions,
may depend on the entire instance and the chosen LP solution.

\begin{thm}\label{forced:th}
For every integer $K\ge3$ let $M=6K$, $N=M^2$ and $t=1/N$.
There is a connected simple bipartite graph with just three distinct weights
\[
 t,\qquad W=1-1/K,\qquad H=W/2
\]
such that $T_{\rm conf}=1$ and $\OPT=1+t$.
For every choice allowed above, every covering matching has height at
least $(5/3-20/K)\OPT$. The graph has $O(K^6)$ vertices and $O(K^7)$
edges and can be constructed in polynomial time.
\end{thm}

In particular the lower bound is asymptotic both relative to the LP and
relative to the best orientation. It concerns a rounding method. The
graphs come with explicit optimal orientations and give no hardness
conclusion. The LP solution in the statement must be optimal. In fact
any feasible trial strictly below $1+t$ gives exactly the same configuration
sets as trial one, since all weights are multiples of $t$.

\subsection{Forcing a prescribed marginal}
Set $q=NW=M(M-6)$, $m=q/2$, and $g=N-q=6M$. We count weights in
units of $t$ whenever convenient. First we describe a way of giving
additional unit jobs to a vertex, all of which must enter it in the LP
at height one.

\txt{A saturated complete bipartite graph.}
Take a copy of $K_{2N,2N}$ with $4N^2$ jobs of weight $t$ and total weight $4N$.
At height one there is an orientation giving each vertex $N$ jobs.
Number the sides modulo $2N$ and send a job to the left precisely when
the right index minus the left index modulo $2N$ is less than $N$.
Conversely summing the LP load constraints shows that no further job
can enter these vertices with positive marginal. To give any other vertex
$k\le N$ compulsory jobs of weight $t$, join it to $k$ distinct vertices
of the opposite color of this complete bipartite graph. The same complete
bipartite graph can serve any number of vertices.

\txt{A prescribed lower bound.}
Suppose a vertex $v$ is to take a particular job of size $W$ with
probability at least $z\in[0,1]$, where $qz$ is integral. Create a
new endpoint $A$ for this job and a vertex $B$ of the same color as $A$.
Join $A$ to $B$ by $q$ paths of length two, with distinct private internal
vertices, all jobs of weight $t$. By the preceding construction leave
residual capacities $q$, $q(1-z)$ and $1$ in units of $t$ at $A,B$
and each internal vertex, respectively. Call the job $vA$ the port.

\begin{lem}\label{forced:port}
Every LP solution at one gives port marginal at least $z$ at $v$.
Equality is attainable at the private vertices. In an orientation of
height $1+t$ the port can be sent to $A$, independently of all other
ports.
\end{lem}
\begin{proof}
Each path contributes at least one unit in expectation to $A,B$
together. Thus $A$ gets at least $qz$ such units. If $x$ is the
marginal of the port at $A$, then $qx+qz\le q$. Hence the marginal
at $v$ is at least $1-x\ge z$.
For equality, at $A$ take the port alone among the noncompulsory
jobs with probability $1-z$ and all $q$ path jobs otherwise.
At $B$ take a uniform subset of $q(1-z)$ path jobs.
Each internal vertex takes its edge to $A$ with probability $1-z$
and the other edge with probability $z$. Always include the compulsory
jobs. The path marginals are complementary. For the integral assertion
give the port to $A$ and both edges of every path to its internal vertex.
Its load becomes $(N-1+2)t=1+t$.
\end{proof}

All ports used below have their own private vertices. Use a separate
saturated complete bipartite graph for their compulsory jobs, distinct
from the ones inside the graphs counted in the matching argument.

\txt{Making many equal marginals.}
Make $q$ copies of a vertex position. One column consists of a new
neighbor joined to all copies by edges of size $t$. Give it $g$ compulsory
unit jobs and one port with the lower bound $z$. Whenever the port
is present the neighbor has no space for a column edge. Thus each
copy takes its column edge with marginal at least $z$. These bounds
are attained by taking the port with probability $z$ and all column
edges otherwise, always including the compulsory jobs.
In the orientation at height $1+t$ send every column edge to the
neighbor and every port away from it.

\subsection{The initial test for the tiny jobs}
We call jobs of weight $t$ tiny. Take $q$ copies of a single position
with $g$ compulsory jobs at each copy. Give it $6q$ columns with
$z=1/6$. Each copy needs at least $6q/6=q$ unit jobs in expectation,
and has exactly this residual capacity. Therefore all its column
marginals are $1/6$. Choosing a uniform $q$-subset attains them.
All column edges consequently have complementary marginals.
No orientation at one exists, since an integral solution would yield
integral marginals. In contrast, the construction above gives height
$1+t$.

If $F_t(1/6)\ge1/3$, a column neighbor has at most
$2q/3+g+2$ slots. This includes the compulsory jobs and port, and
allows one for rounding up. At most that many column jobs can be
assigned to it. The average matched load of the $q$ copies is at least
\[
 6t(q-2q/3-g-2)=2-8/K-12t .
\]
This suffices for Theorem~\ref{forced:th}.

Otherwise $F_t(1/6)<1/3$ and $F_t(1/2)=1/2$. On the grid of step
$\delta=1/M$ from $1/6$ to $1/2$, let $b$ be the first point with
$F_t(b)\ge1/3$ and set $p=b-\delta$. Then
\[
                F_t(1-p)>2/3,\qquad F_t(b)\ge1/3.
\]
We include a separate graph for every possible $p$ in advance.
The main vertices of these graphs are disjoint. They will be
connected through the common saturated graph for the private vertices.
One scalar rule for tiny jobs must be used throughout.

\subsection{Trees with full local configurations}
For each of the $2K$ choices of $p$ build the following tree, first
specifying its intended local laws. A branch has one edge with the
far endpoint still unspecified.
\begin{enumerate}
\item Begin with a vertex incident to a $W$ edge with marginal $p$.
\item At its other endpoint choose the $W$ edge with probability $1-p$
and a new outgoing $H$ edge otherwise.
\item While the outgoing $H$ edge has marginal $r<1/2$ at its
constructed endpoint, take two copies of the branch. Attach the
outgoing edges to one new vertex, and add an outgoing $H$ edge
there of marginal $s=\min(1/2,2r-p+\delta)$. With incoming edges
numbered 1 and 2 and the outgoing edge numbered 3 use the law
\[
\begin{array}{c|cccc}
\text{set}&\{1,2\}&\{1,3\}&\{2,3\}&\{3\}\\ \hline
\text{probability}&1-s&s-r&s-r&2r-s
\end{array}
\]
Here $s\ge r$ and $2r-s\ge p-\delta$. The entries sum to one,
each incoming marginal is $1-r$ and the outgoing one is $s$.
\end{enumerate}
Join two copies of the final branch by identifying their outgoing
edges as a single edge with marginals $1/2,1/2$. Until the last
step $r-p+\delta$ doubles, beginning at $\delta$. Reaching the cap
requires at most $h=\lceil\log_2(2K+1)\rceil$ repetitions, since
$1/2-p+\delta\le(2K+1)\delta$. From the size recurrence $B\mapsto2B+1$
starting at two, the number $C$ of positions in the tree satisfies
\[
                C\le6\cdot 2^h-2\le12(2K+1)\le28K.
\]

\txt{Columns at each position.}
Make $q$ copies of the tree with identical bipartitions. At a position
let $L$ be the random number of units left by its prescribed tree jobs.
Its minimum is at least $g$. Write $D=\mathbb E L$. We use the
following main column marginal $x$ at this position:
\[
\begin{array}{c|cc}
\text{step}&x&D\\ \hline
1&1-p&g+(1-p)q\\
2&b&g+pm\\
3&b&g+(2r-s)m
\end{array}
\]
Use $d=\lfloor D/x\rfloor$ main columns of marginal $x$ and, if
$z=D-dx>0$, one further column of marginal $z$. Since $0\le z<x$
and $D,x$ are multiples of $1/M$, all these marginals multiplied
by $q$ are integral. The number of main columns is at least $q$
in step 1 and at least $m$ in steps 2 and 3. For the latter use
$g\ge2\delta m$. Moreover $d\ge\max L$. Indeed
$D/(1-p)\ge g+q$ in step 1. In steps 2 and 3 it suffices to check
$g(1-b)\ge2\delta m$, which follows from $b\le1/2$ and $g=6M$.

Conditionally on the tree jobs, include the further column with
probability $z$, interpreting $z=0$ as no further column. If its
indicator is $I$, take a uniform $(L-I)$-subset of the main columns.
This fits exactly since $1\le L\le d$. Every main column then has
marginal $(D-z)/d=x$. These choices and the column distributions
give a feasible configuration LP at height one.

\begin{lem}\label{forced:unique}
In every feasible LP at one all column marginals and all tree edge
marginals are the prescribed ones.
\end{lem}
\begin{proof}
Sum the expected loads on the vertices of a single tree copy.
Every tree edge contributes at least its full weight. At each position
the column jobs contribute at least $t(dx+z)=tD$. These lower bounds
already sum to $C$, since the displayed solution fills every position
and covers each tree edge exactly once. There is no slack in any lower
bound or any vertex capacity. Thus every column marginal equals its
lower bound and every tree edge has complementary marginals.
The prescribed remaining expected load for tree jobs fixes the marginal
of the unique tree edge at a leaf. Subtract the complementary contribution
at its neighbor and delete the leaf. Repeating proves uniqueness.
\end{proof}

In the whole graph the exhibited solution fills every vertex exactly
and gives each job total marginal one. Thus total job weight equals
the number of vertices. Every feasible solution at one has equality
in all job and vertex constraints. Indeed, each slack in job coverage contributes its positive weight times that slack to the total excess. Thus even when the LP uses weak coverage inequalities, the two marginals of each edge sum to one on this graph. In particular $T_{\rm conf}=1$.
For an integral upper bound orient each tree away from an arbitrary
root and use the orientation already given for the columns, compulsory
jobs and ports. No tree vertex receives more than one job. The initial
test and integrality in units of $t$ now give $\OPT=1+t$.

\subsection{Counting slots without counting private vertices}
For one grid choice take a set $S$ consisting of all the tree copies,
their column neighbors and the one saturated complete bipartite
graph supplying the compulsory jobs at these neighbors.
Only the ports cross its boundary. There are at most $6N$ columns
per position, since $x\ge1/6$ and $D\le N$. Consequently
\[
 |S|\le qC+6NC+4N\le9NC,\qquad |\partial S|\le6NC,
\]
where $C\ge2$. Every internal job has total length one and every
boundary job contributes at most one unit of length inside $S$.
Rounding up at each vertex shows that the total number of slots in
$S$ is at most the number of internal jobs plus $|S|+|\partial S|$.
Every internal job uses a slot there. Hence at most $15NC$ slots
there can be unused. A covering matching exists because the overlap
lengths give a fractional matching covering all jobs, so Hall's
inequalities hold.

In each tree copy choose a sink in the orientation given by the
matching. Such a vertex exists because an oriented tree cannot
contain a directed cycle. Among these $q$ distinct sinks some sink
has at most $15NC/q\le23C$ unused slots. Its main columns alone
give it at least $dF_t(x)$ slots. At most three occupied slots take
tree jobs and all other occupied slots take tiny jobs. Its load is at
least
\[
 \begin{cases}
 W+(2/3)qt-(23C+3)t,&\text{in step 1},\\
 3H+mt/3-(23C+3)t,&\text{in steps 2 and 3}.
 \end{cases}
\]
Both expressions are $5W/3-(23C+3)t$. Dividing by $1+t$ gives at least
\[
 \frac53-\frac{5}{3K}-(23\cdot28K+3+5/3)t
 \ \ge\ \frac53-\frac{20}{K}.
\]
The initial test gives the same weaker conclusion when its case applies,
since $(2-8/K-12t)/(1+t)\ge 2-8/K-14t$.

\txt{Size and structure.}
For each of $O(K)$ grid choices there are $O(NK)$ columns in total
and $O(NK)$ primary vertices. One additional saturated complete bipartite graph
serves all private vertices, including those in the initial test.
At each private internal path vertex replace $q$ of its $N-1$
compulsory tiny jobs by one compulsory $W$ job from this same
saturated graph. The argument forcing the job away from the
saturated graph uses only its positive weight. Choose its endpoint
distinct from the endpoints of the remaining $g-1$ tiny jobs.
The residual capacity is unchanged. This replacement is outside
every set $S$ used above. Each column now needs $O(N)$ private
vertices and $O(Ng)$ edges, counting the $O(N)$ jobs used at
the path endpoints. Thus the graph has $O(K^6)$ vertices
and $O(K^7)$ edges. Every column reaches the common saturated
graph through its port, and every tree vertex has a column.
This proves connectivity. Every edge joins opposite colors. In particular
the $q$ copies of a position have the same color, and the two ends of
each group of length-two paths have the same color. No unordered pair
of vertices is used twice. This proves Theorem~\ref{forced:th}.

\subsection{How far must equal marginals be separated?}\label{forced:variation}
The preceding lower bound extends to rules that use information
about the endpoints and assign different lengths to equal pairs
of weight and marginal. Only the smallest weight will matter.
For a tiny job $e$ and endpoint $v$ let $y_{ve}$ be its assigned
length and $x_{ve}$ its marginal in the selected optimal LP solution.
For each value $x$ that occurs on tiny jobs, let $l(x)$ and $u(x)$
be the minimum and maximum lengths at that marginal. Put
\[
           \omega=\max_{x\in[1/16,1/2]}\big(u(x)-l(x)\big),
\]
where the maximum uses only the values that occur. This is measured
after all choices of lengths have been made.

\begin{thm}\label{forced:robust}
For every integer $K\ge3$ there is a connected simple bipartite
graph with three weights, $O(K^6)$ vertices, $O(K^7)$ jobs and
maximum degree at most $258(48K)^2$ with the following property.
Choose any optimal configuration LP solution. Give each job
arbitrary nonnegative lengths adding to one at its two endpoints.
Use consecutive slots in any orders. If $\omega\le1/3$, every
covering matching has height at least
\[
                    \left(\frac53-\frac{\omega}{3}-\frac5K\right)\OPT.
\]
There is no restriction on the variation of lengths for either
of the larger weights.
\end{thm}

In particular a uniform guarantee of $8/5$ by this method requires
$\omega\ge1/5-15/K$ on these graphs. This follows by comparing
the bounds if $\omega\le1/3$, and is automatic otherwise. Thus even
tiny jobs with equal marginal must sometimes receive lengths that
differ by nearly one fifth. This is a necessary condition, with no
claim of sufficiency.

\begin{proof}
We detail the changes to the construction to make the dependence
on $K$ and on the maximum degree explicit. Use the old parameters
with $8K$ in place of $K$. Thus
\[
 \begin{gathered}
 M=48K,\quad N=M^2,\quad t=1/N,\quad W=1-1/(8K),\\
 q=NW,\quad g=6M,\quad m=q/2,\quad H=W/2 .
 \end{gathered}
\]
Start the grid at $1/16$ and keep the step $\delta=1/M$.
The initial test has $16q$ columns of marginal $1/16$ at each
of its $q$ copies. All $21K$ possible intervals of the grid are
represented by trees. Every port remains valid since the grid
points are multiples of $1/M$ and $q$ is a multiple of $M$.
The initial test still fills the copies exactly and forces their
marginals. For the other columns the table of $x,D$ and the
conditional filling proof use $b\le1/2$ and $g(1-b)\ge2\delta m$,
which still hold. The proof of Lemma~\ref{forced:unique} therefore
applies without change. We have $T_{\rm conf}=1$, $\OPT=1+t$,
and all grid points occur on tiny jobs, including $1/2$.
The step count is at most $\lceil\log_2(21K+1)\rceil$, so that
\[
                   C\le12(21K+1)\le256K.
\]
There are at most $16N$ columns per position.

\txt{Selecting the interval.}
Take $\omega\le1/3$ and put $\beta=(1-2\omega)/3$.
If $l(1/16)\ge\beta$, the initial test bounds the number of slots
at a column neighbor by $q(1-\beta)+g+2$. Hence some copy has
load at least $16t(q\beta-g-2)$. Dividing by $1+t$, the ratio
is at least
\[
  16\beta-\frac{16(\beta+1)}{8K}-(32+16\beta)t
  \ \ge\ \frac53-\frac{\omega}{3}-\frac5K.
\]
For the last inequality use $16\beta-(5/3-\omega/3)
=(11-31\omega)/3\ge0$, $\beta\le1/3$ and $N=2304K^2$.

Otherwise let $b$ be the first grid point with $l(b)\ge\beta$.
There is such a point since both endpoints of any tiny job of
marginal $1/2$ occur at that value, and complementary lengths
give $l(1/2)\ge(1-\omega)/2\ge\beta$. At $p=b-\delta$ we have
$u(p)<\beta+\omega$. Every tiny endpoint of marginal $1-p$
therefore gets length at least $1-\beta-\omega$, since its opposite
endpoint has marginal $p$. This uses the complementary marginals
forced by saturation. At marginal $b$ all lengths are at least
$\beta$.

\txt{Counting and balancing the two losses.}
Use the same set $S$ as before for this interval. We have
$|S|\le19NC$ and $|\partial S|\le16NC$, whence at most $35NC$
unused slots in $S$. Since $q/N\ge23/24$, there is a sink with
at most $37C$ unused slots. Its load is bounded below, according
to its type, by one of
\[
 \begin{split}
 W+qt(1-\beta-\omega)-(37C+3)t
       &= W(2-\beta-\omega)-(37C+3)t,\\
 3H+mt\beta-(37C+3)t
       &= W(3/2+\beta/2)-(37C+3)t .
 \end{split}
\]
The two coefficients of $W$ are both $5/3-\omega/3$ by the choice
of $\beta$. Dividing by $1+t$ proves the assertion, since
\[
       \frac{5}{24K}+\frac{37\cdot256K+3+5/3}{2304K^2}<\frac5K .
\]

\txt{Keeping the maximum degree small.}
We specify the distribution of compulsory jobs. Whenever a saturated
complete bipartite graph supplies a list of compulsory jobs, assign
their endpoints cyclically through the $2N$ choices on the appropriate
side, using a separate counter for each side. Process the jobs at
any one outside vertex consecutively. At most $N$ are needed there
from any one graph, so all pairs of endpoints remain distinct.
A graph serving $D$ such requests in total has maximum degree
at most $2N+\lceil D/(2N)\rceil$.

Keep one saturated graph inside each $S$. It supplies at most
$16NCg$ compulsory jobs, so its maximum degree is at most
$2N+8Cg\le258N$. A separate saturated graph serving the initial
columns and copies supplies at most $17qg$ jobs. Use the replacement
of $q$ compulsory tiny jobs by one job of size $W$ at each internal
path vertex, as in Theorem~\ref{forced:th}. A port now uses at most
$qg+2N$ compulsory jobs outside the counted sets. Put ports in
groups of at most $K$ and give each group a separate saturated graph.
It serves at most $K(qg+2N)\le N^2$ jobs. To join all parts, choose
one port in each grid interval and in the initial test. Supply one
of the $g$ compulsory jobs at its vertex $A$ from a common additional
saturated graph instead of the group's graph. This needs just $21K+1$
connections. Each part is connected internally through its columns
and the graph supplying those columns. Every private group attaches
to at least one such part. The entire graph is therefore connected.

The other vertices have degree at most $16N+4$ by their lists
of jobs. Every additional saturated graph is outside the sets $S$,
so none affects the preceding counts. There are $O(K^4)$ ports
and, by filling each group before starting another, $O(K^3)$
additional saturated graphs. Their vertices and jobs number
$O(K^5)$ and $O(K^7)$, respectively. All other sizes are as in
Theorem~\ref{forced:th}. This proves the claimed bounds.
\end{proof}
\clearpage\section{Saving one unit at integral height nine}\label{nine:section}
When weights are integers and the trial height is nine, the
general bound would give height fifteen. We save one unit by
using a different rule. We treat weight three separately. Three such jobs
fit in one configuration. Even two cannot fit with a job of
weight at least four.

\begin{thm}\label{nine:th}
Suppose every job has a positive integer weight and at most two
eligible machines. If the full configuration LP is feasible at
height nine, one can construct in polynomial time an assignment
of height at most fourteen.
\end{thm}

\subsection{The three length rules}
A configuration at a vertex is a subset of its incident jobs of
weight at most nine. Use any local distributions on configurations
whose inclusion probabilities cover every job to extent at least
one. Delete surplus occurrences, splitting probability mass if
needed, so the marginals of each job add to one. The LP can itself
be solved in polynomial time, since each configuration has at most
nine jobs. Zero weights, if present, may just be omitted and
restored at the end.

For a marginal $x$ and a positive integer weight $w$ define the length by
\[
 \begin{aligned}
 y_w(x)&=\begin{cases}
 x,& w=1,2,\\
 \phi(x),& w=3,\\
 \min\{1,\max\{0,3x-1\}\},&4\le w\le9,
 \end{cases}
 \\[2pt]
 \phi(x)&=\begin{cases}
 \max\{0,3x/2-1/6\},&0\le x\le1/3,\\
 x,&1/3\le x\le2/3,\\
 1-\phi(1-x),&2/3\le x\le1 .
 \end{cases}
 \end{aligned}
\]
The formulas at the breakpoints agree. All three rules are
nondecreasing and give complementary lengths. A fixed job gets
length one. At each vertex lay the positive lengths consecutively
from zero in nonincreasing weight order. Cut at the positive
integers to obtain slots. Match each job to a slot it overlaps
in positive length. The overlaps sum to one per job and at most
one per slot. Thus any set of jobs has at least as many neighboring
slots, and a covering matching exists by Hall's theorem and can
be found by augmenting paths. Send each job to the owner of its slot.

The peak of a slot is the largest weight meeting it in positive
length. We bound the sum $P$ of the peaks at one vertex. For each
integer $i\ge1$, the number of peaks at least $i$ is exactly the
ceiling of the sum of the lengths of jobs of weight at least $i$.
The reason is that those jobs occupy a prefix. Summing these counts
gives $P$.

\subsection{Local estimates}
Omit zero lengths throughout. Call jobs of weight at least four
large. For this local analysis only, reduce any large marginal above
$2/3$ to $2/3$ by deleting occurrences. This preserves all lengths and
only frees space. If there are $n$ remaining large jobs, let $x_i,y_i$
denote their marginals and lengths, $w_i$ their weights, and put
\[
 Z=\sum_{i=1}^n x_i,\qquad Y=\sum_{i=1}^n y_i,\qquad j=\lceil Y\rceil .
\]
Then $1/3<x_i\le2/3$, $y_i=3x_i-1$ and $Z=(n+Y)/3$.
At most two large jobs fit, so $Z\le2$ and
$Y\le\min(n,6-n)\le3$. Hence $j$ counts at most three large peaks.
At most one peak is at least five. Indeed jobs of weight at least
five have total marginal at most one. At most two of them have
positive length and their lengths sum to at most one.
Write $s$ for the largest weight if $n>0$.

For weights one, two and three let $A,B,C$ be the respective
sums of marginals and $C'$ the sum of lengths for weight three.
Write $k$ for the number of weight-three jobs with marginal
strictly above $2/3$ and put $E=\sum_{w=3}(\phi(x)-x)_+$,
where $r_+=\max(r,0)$. We will use the two bounds
\begin{equation}\label{nine:phi}
 E\le k/9,\qquad
 3x-2\phi(x)\ge1/3\quad
       \text{if }x\le2/3\text{ and }\phi(x)>0 .
\end{equation}
The first follows since the excess on the upper part of the rule
peaks at $x=8/9$, with value $1/9$. The second is an equality on
the positive lower part through $1/3$ and follows from $\phi(x)=x$
on the middle part. In particular $C'\le C$ if $k=0$.

Let $L_1=Y+C'+B+A$, $L_2=Y+C'+B$ and $L_3=Y+C'$.
Let $D$ be the sum of the large peaks minus $3j$, with $D=0$
when $j=0$. Thus $D=s-3+(j-1)$ if $j\ge1$.
Our exact expression and a useful strict estimate are
\begin{align}
 P&=D+\lceil L_1\rceil+\lceil L_2\rceil+\lceil L_3\rceil ,
                                                    \label{nine:peak}\\
 P&<12+D+3Y-\sum_i w_i x_i+3E .                     \label{nine:coarse}
\end{align}
Indeed $\lceil L\rceil<L+1$ and
$A+2B+3C+\sum_iw_ix_i\le9$. It suffices to prove $P<15$,
as $P$ is integral. With no large job, $k\le4$ since $C\le3$,
so~\eqref{nine:coarse} already suffices.

\subsection{One large peak}
Let $j=1$. If $s\ge7$, all threes are incompatible with this
first job, so $k=0$. Otherwise $k\le3$. In fact each configuration
containing the first job has at most one three instead of three,
so $C\le3-2x_1<7/3$, using index 1 for the first job.
For $n=1$ the term $s-3+3Y-s(1+Y)/3$ is at most $s/3$ by setting
$Y=1$. Thus~\eqref{nine:coarse} gives $P<12+(s+k)/3\le15$.

For $n\ge2$ use
\begin{equation}\label{nine:basic}
 3Y-\sum_iw_ix_i
 \le (5Y-4n-s+4)/3 .
\end{equation}
This follows by subtracting $4Z+(s-4)/3$.
For $Y\le1$ it gives
$P<12+(2s-4n+k)/3$. This suffices for $s\le8$ or $n\ge3$.
If $s=9,n=2$ and the other large job weighs at least five,
subtract a further $1/3$ in~\eqref{nine:basic}, which suffices too.

\txt{The exceptional pair of weights nine and four.}
Let $p$ be the marginal of the nine and $q=1-p<2/3$. The four has
marginal $q-v$ for some $v\ge0$. We have
\[
  Y=1-3v,\qquad A+2B+3C\le5q+4v,\qquad
  C\le q+2v,\qquad B+C\le2q+2v.
\]
Indeed in the $q-v$ mass with a four there is room for at most one
three and at most two jobs of weights two or three. In the $v$ mass
with neither large job the corresponding bounds are three and four.
As $C'\le C$, it follows that $L_3<2$, $L_2<3$ and
\begin{equation}\label{nine:one}
 L_1\le 1+5q+v-(B+C')-(3C-2C').
\end{equation}
We need the sum of the three ceilings to be at most eight.
If $L_3>1$, then $C'>3v$ and~\eqref{nine:phi} gives
$3C-2C'\ge1/3$. Thus $L_1<4$, and even $L_1<3$ when
$L_2>2$ because then $B+C'>1+3v$. The ceiling sums are at most
$4+2+2$ and $3+3+2$, respectively.
If $L_3\le1$, we have $L_1<5$ by~\eqref{nine:one} and
$v\le q<2/3$. When $L_2>2$ the same equation gives $L_1<4$.
Here the ceiling sums are at most $5+2+1$ and $4+3+1$.
This explains the use of the lower part of $\phi$.

\subsection{Two large peaks}
First suppose $n=2$. The two weights $s,w$ sum to at most nine,
since an incompatible pair has marginal sum at most one, thus
length sum at most one. In particular $s,w\le5$. We have
\[
 D+3Y-\sum_iw_i x_i
   =\frac{s+w}3-\sum_{i=1}^2(9-w_i)(1-y_i)/3
   \le3-\frac43(2-Y).
\]
No three fits with both jobs. The probability of a pair is at
least $Z-1$, so each three has marginal at most $2-Z$.
Also $C\le3-Z<2$ by counting jobs in each configuration.
Thus $k\le2$. At any marginal above $2/3$,
$\phi(x)-x\le(x-2/3)/2\le(2-Y)/6$ since $Z=(2+Y)/3$.
Consequently $3E\le2-Y$ and~\eqref{nine:coarse} suffices.

Now let $n\ge3$. Then $Z>4/3$, so the same pair argument gives
$k=0$. For $s\le6$ use~\eqref{nine:basic} with $Y\le2$ and
$D=s-2$. It gives $P<12+(2s-4)/3\le15$.

For $s\ge7$ put $p=x_1$, $q=1-p<2/3$ and $h=9-s$.
Every other large job must occur outside the first. Their total
marginal $Z'$ is at most $2q$. Thus
$Y=2-3q+3Z'-(n-1)\le3+3q-n$. Since $Y>1$, this forces $n=3$
and $Z'>q+1/3$. Counting the capacity and the available numbers
of twos and threes gives
\[
 A+2B+3C\le hp+9q-4Z',\quad
 B+C\le\lfloor h/2\rfloor p+2(2q-Z'),\quad
 C\le2(2q-Z').
\]
Outside the first job, a configuration with zero, one or two of the
other large jobs admits at most four, two or zero jobs of weights
two and three. The first job never fits with a three. Hence
\[
 L_1\le hp+6q-Z'<3+h/3,\quad
 L_2\le\lfloor h/2\rfloor p+q+Z'\le\lfloor h/2\rfloor p+3q,
 \quad L_3\le3q<2 .
\]
In the first inequality use
$hp+5q-1/3=h+(5-h)q-1/3<3+h/3$.
For $h=0,1,2$ the respective upper bounds for the three ceilings
are $(3,2,2),(4,2,2),(4,3,2)$. Their sums plus $D=s-2$
are all fourteen.

\subsection{Three large peaks}
Here $n=3$ since $n+Y\le6$ and $Y>2$. Also $s\le5$,
since a job of weight at least six is incompatible with both
other large jobs, giving $Y\le3q<2$ as above. A pair of large
jobs excludes a three, so $k=0$ since $Z>5/3$. Counting as above,
$B+C\le2(2-Z)$ and therefore
\[
 L_3\le L_2\le Y+4-2Z=2+Y/3\le3 .
\]
Thus no further peak exceeds one. Finally
\[
 L_1\le Y+9-4Z-(s-4)x_1=6-Z-(s-4)x_1 .
\]
This is below five for $s=4$ and below four for $s=5$.
The first three peaks total $s+8$. At most two further unit
peaks occur when $s=4$ and at most one when $s=5$. This proves
Theorem~\ref{nine:th}. \hfill$\square$

\subsection{An independent finite check}
The proof above uses no enumeration. A second check is included
in \texttt{Graph-Nine-0201.py} and \texttt{Graph-Nine-0201.json}.
We explain its interpretation so the integer tests can be replicated.

There are at most five positive large jobs. List their weights,
the number $k$ of high-marginal threes, the number $j$ of large
peaks and, for $k=0$, whether any three has positive length.
If $P\ge15$, there are integers $a_1\ge a_2\ge a_3\ge j$
summing to $15-D$ with $\lceil L_i\rceil\ge a_i$.
Indeed $D+3j\le13$, and one can decrease the three ceilings
one unit at a time, keeping them ordered and at least $j$.
A positive $a_i$ requires $L_i>a_i-1$.

List all rows given by a subset of the large jobs and the counts
of the other sizes fitting at nine. The count of high threes in a
row cannot exceed $k$. Unused capacity may be filled with extra
ones as this only increases $L_1$. Let $H$ now denote the expected
number of high threes. For $k>0$ the three simultaneous upper
bounds on $C'$ used by the checker are
\[
           C+k/9,\qquad C+H/2-k/3,\qquad C-H+k .
\]
They follow from the three bounds $1/9,x/2-1/3,1-x$ on the
excess at each high marginal. Otherwise use $C'\le C$ and,
if a positive three exists, $2C'\le3C-1/3$.
For each ceiling requirement use all these upper bounds, always
weakening the requirement. Together with the marginal and
large-length constraints this gives necessary linear inequalities
on expectations. Clearing denominators, write each as the
expectation of a function on rows being nonnegative or positive.

For each of the 3765 cases, the certificate gives nonnegative
integer multipliers with a positive multiplier on at least one
strict inequality. Their weighted sum is nonpositive on every row,
contradicting strict positivity in expectation. The checker verifies
all 95\,716 row tests directly. The optional generator uses a linear
program to suggest multipliers. Only integer inequalities are used
to accept them.
\subsection{A test for rational weights}
At a trial $T$ one may assign codes $1,\ldots,9$ to the jobs.
Require every local set fitting at $T$ to have code sum at most
nine. Let $B$ be the largest original weight of a local set of
code sum at most fourteen. The theorem gives a test returning
height at most $B$ or proving infeasibility of the full configuration
LP at $T$. To check the first requirement it suffices to inspect
sets of at most ten jobs, by taking a minimal violation. The second
test needs sets of at most fourteen jobs. The configuration LP on
the codes uses only subsets of size at most nine.

The codes of a job may even differ at its two endpoints if they
are in the same one of the classes $\{1,2\}$, $\{3\}$, $\{4,\ldots,9\}$.
The proof of Theorem~\ref{nine:th} is local except for complementarity
of the lengths, which still holds. One can try two global size
breakpoints for the three classes and optimize the codes within
each class independently at each vertex by enumerating the
constantly many additional breakpoints in its ordered weight list.
If no code assignment passes the first test, this yields no
infeasibility conclusion.

For example, if each job can be given a common code $c$ at both ends
with $cT/10<w\le 4cT/35$, the code sum of a set fitting at $T$
is strictly below ten. The output height is at most
$14\cdot4T/35=8T/5$. This sufficient condition allows arbitrarily
many distinct rational weights. It does not cover all inputs.
\clearpage\section{Saving one unit at integral height twelve}\label{twelve:section}
For integer weights, the general bound at height twelve is twenty. We give a rule
that saves a unit subject to a local restriction. It allows a
weight-five job to be treated differently from another job of
the same weight and marginal. The proof uses a finite computation.
We assume positive weights and at most two choices per job.

Call a vertex marked if it is incident to a job of weight twelve.
Let $b$ count two-choice jobs of weight five joining two marked
vertices such that at least one endpoint is incident to at least
two distinct jobs of weight five.

\begin{thm}\label{twelve:th}
If $b=0$, feasibility of the full configuration LP at height twelve
implies an assignment of height at most nineteen, constructible
in polynomial time. For arbitrary $b$ one can either find an
assignment of height at most nineteen or prove $\OPT>12$ in
$2^b$ times polynomial time.
\end{thm}
\begin{proof}
Use the matching construction of Section~\ref{nine:section}, now
listing configurations of weight at most twelve. Let $\phi$ be the
function of that section. Write $[z]_0^1=\min(1,\max(0,z))$.
For weights one through three use the unchanged marginal $x$.
For weight four use $\phi(x)$, and for weights six through twelve
use $[3x-1]_0^1$. For five we have two rules, both extended to the
upper half by reflection $F(x)=1-F(1-x)$. For $0\le x\le1/2$ put
\[
 F_A(x)=\max\{0,3x-1,(5x-1)/4\},\qquad
 F_B(x)=\max\{0,(10x-3)/4,(5x-1)/4\}.
\]
Both are positive exactly for $x>1/5$, at most $3x/2$,
and equal to one for $x\ge4/5$. The two positive lines meet
at $3/7$ and $2/5$, respectively. From the respective meeting point up
to $4/5$, the formulas become
\[
 F_A(x)=\min(3x-1,5x/4),\qquad
 F_B(x)=\min((10x-3)/4,5x/4),
\]
each on its own interval.

For this choice of rule, count only lengths that are positive
on the endpoint in question. This is well-defined before choosing
between $A$ and $B$, since they vanish on exactly the same interval. Call the vertex special
if it has a twelve and exactly one five. Use rule $A$ at both ends
of each five having a special endpoint. Use $B$ on all other fives.
This gives complementary lengths for each job. Under $b=0$ a
vertex with a positive twelve and at least two positive fives
receives only rule $B$ on these fives, since none can go to a
different special vertex. Here a fixed five cannot occur together with a
positive twelve at the same vertex. Where there is no positive
twelve, we allow an arbitrary mixture of the rules.

\txt{Parameters for a possible violation.}
At one vertex remove zero lengths. Thin marginals at length one
to $2/3$ for weights at least six and to $4/5$ for fives. Let $w$
be the nondecreasing list of the $n$ remaining weights of at least
six, with individual marginals $x_i$. The expected number of these
jobs is at most two and $x_i>1/3$, so $n\le5$. At most two of
the entries are at least seven, and their total length is at most
one, by pairwise incompatibility and the common rule.

Let $f$ be the number of positive fives. At a special vertex
put them in two groups, low for $x\le3/7$ and high otherwise.
At other vertices use three groups, low for $x\le2/5$, middle
for $2/5<x\le1/2$ and high for $x>1/2$. Let $\ell,m,g$
be the respective counts, with $m=0$ at special vertices.
Let $k$ count the fours with marginal above $2/3$.
Use $r$ for the number of peaks at least six and $j$ for the number
at least five. A configuration fits at most two jobs of size at
least five and at most three of size at least four. Thus $f\le9$,
$k\le4$. When $n>0$ we have $1\le r\le\min(3,n,6-n)$, and
$r=0$ otherwise. Indeed the total length at weights at least six
is at most both $n$ and $6-n$. Each length for a weight at least five
is at most $3x/2$ by the formulas. Thus $r\le j\le\min(3,r+f)$,
with $j>0$ exactly when $n+f>0$.

We can now discard many impossible combinations.
Write $W=\sum_iw_i$. We apply the first line everywhere and the second only at nonspecial vertices. The tests are
\[
\begin{gathered}
 5n+3f<30,\qquad W+3f+8k<36,\qquad10n+6f+20k<90,\\
 10n+6\ell+12m+15g<60,\qquad
 2W+6\ell+12m+15g+16k<72.
\end{gathered}
\]
The first three follow by counting the expected number of jobs
at least five, their weight together with the high-marginal fours,
and the expected number at least four, respectively. They use
the strict marginal lower bounds $1/3,1/5,2/3$ for the three groups.
The last two repeat the first two counts with the stronger lower
bounds $2/5$ and $1/2$ for middle and high fives.
The inequalities are strict since all lower bounds are strict.
An empty sum also passes the corresponding test.

Put $s=\max(w)$ for $n>0$ and $s=0$ otherwise. Let $L_i$ be the
total length of jobs of weight at least $i$. The peak sum is
\[
               P=D+\sum_{i=1}^{4}\lceil L_i\rceil,
          \qquad D=(s-6)_++r+j .
\]
We have $D+4j\le20$. For $s\le7$ it is at most $1+3+15=19$.
For $s\ge8$, the first job, of marginal $p$, excludes every other
job of size at least five. Their total marginal is at most $2(1-p)$.
Thus $L_5\le3p-1+3(1-p)=2$, giving $D+4j\le6+2+10$.
Consequently a violation requires integers
$a_1\ge a_2\ge a_3\ge a_4\ge j$ with sum $20-D$ such that
$L_i>a_i-1$ whenever $a_i>0$. This follows by reducing ordered
ceiling counts one unit at a time as in Section~\ref{nine:section}.

\txt{Rows of the finite test.}
A row consists of a subset of the $n$ listed jobs with indicator
vector $X$, counts $I,M,Z$ of low, middle and high fives, counts $P_4,Q_4$
of high-marginal and other fours, and counts $A_3,A_2,A_1$ of the
other jobs. Use nonnegative integer counts with
$I\le\ell$, $M\le m$, $Z\le g$, $P_4\le k$ and total weight twelve.
Any unused space can be filled with additional unit jobs on this
row, which only helps the proposed violation. We need no upper
bounds on the number of identities of the remaining jobs.

For a real function $G$ on the rows, use the short notation $G>0$
or $G\ge0$ in the following list to mean the corresponding inequality
on its expectation. The row need not satisfy the inequality
individually. Write
\[
 V=3\sum_iX_i-n,\quad Y=4V+5I-\ell+10M-3m,\qquad
 \mathcal Y=\{Y+5Z,Y+12Z-4g\}.
\]
If a twelve is present and $f\ge2$, add $Y+10Z-3g$ to
$\mathcal Y$. The mean of $V$ is $L_6$, and the mean of each
member of $\mathcal Y$ is at least $4L_5$. Indeed the low rule
is linear, the middle lengths are at most $(10x-3)/4$, and each
high length is bounded by both $5x/4$ and $3x-1$. In the additional
case every high five follows rule $B$, giving the extra bound.
Put
\[
 \mathcal U=\{18(P_4+Q_4)+2k,\quad
      18(P_4+Q_4)+9P_4-6k,\quad 18(Q_4+k)\}.
\]
Each mean is at least eighteen times the total length on fours by
the bounds on $\phi$ in Section~\ref{nine:section}. Repeated bounds
may be omitted. The following list is therefore necessary.
\begin{enumerate}
\item For each $i$ require $3X_i-1>0$, $2-3X_i\ge0$.
Require $r-V\ge0$ and, for $r>0$, $V-r+1>0$.
\item For $\ell>0$ require $5I-\ell>0$ and for $g>0$ require
$4g-5Z\ge0$. At special vertices require $3\ell-7I\ge0$
and $7Z-3g\ge0$. Elsewhere require $2\ell-5I\ge0$,
$5M-2m\ge0$, $m-2M\ge0$ and $2Z-g\ge0$. Comparisons concerning
empty groups can be omitted. For $k>0$ require $3P_4-2k>0$.
\item If $j>0$, require $y-4j+4>0$ for every $y\in\mathcal Y$.
\item For each $a_i>0$ require, for all $y\in\mathcal Y$ and
$u\in\mathcal U$,
\[
           9y+36\bigg(\sum_{h=i}^3 A_h-a_i+1\bigg)+2u>0 .
\]
Here the empty sum is zero. This last test multiplies the prefix
comparison by 36 and uses the stated upper bounds.
\end{enumerate}

\txt{Certificate and conclusion.}
For each of the 86\,468 cases the check gives nonnegative integer
multipliers on the inequalities above with positive weight on a
strict inequality. The weighted sum is nonpositive on every row,
in total 6\,224\,808 row tests. Taking expectations gives a contradiction
in each case. This proves $P\le19$. Since all the lengths in the
algorithm are complementary, the matching argument finishes the
case $b=0$.

For general $b$ fix the directions of the counted jobs in all
$2^b$ ways. Each resulting instance has parameter zero, since
fixing a job removes it from the two-choice jobs and cannot
increase any incidence count. If a direction choice admits the
LP at twelve, apply the first result. If none does, no integral
orientation of height twelve exists, since it would supply a
feasible LP for its direction choice.
\end{proof}

The proof also works whenever the given LP solution has no
five joining a special vertex to a vertex with a positive twelve
and at least two positive fives. This additional test uses the positive lengths before any directions are fixed. It can be made
before branching. The improvement to $19/12<8/5$ at this scale
does not give a uniform approximation guarantee.

\subsection{Reproducing the finite proof}
Here is complete Python code (version 3.10 or later, assertions
enabled). A column of the matrix is one inequality and a row is
one possible configuration type. Strict columns come first.
The routine \texttt{exact} searches for a nonnegative vector of
multipliers with nonpositive row sums and positive sum on the strict
columns. It uses integer pivots on the homogeneous system, starting
at the origin with slack variables basic. Its correctness as a
search procedure is immaterial to the proof. The final routine
checks the claimed integer combinations directly. In particular
a failed search or a pivot limit stops the check without accepting.
The same combinations are stored in \texttt{Graph-Twelve-0201.json}
for faster verification.
\begingroup\fontsize{8}{9.25}\selectfont
\begin{verbatim}
from itertools import product,combinations_with_replacement
assert __debug__
def special(w,f):return 12 in w and f==1
def cases():
 for n in range(6):
  for w in combinations_with_replacement(range(6,13),n):
   if sum(v>=7 for v in w)>2:continue
   if sum(w)>=36 and n:continue
   for f in range(10):
    if 5*n+3*f>=30:continue
    for k in range(5):
     if sum(w)+3*f+8*k>=36:continue
     if 10*n+6*f+20*k>=90:continue
     for r in (range(1,min(3,n,6-n)+1) if n else [0]):
      for j in (range(max(1,r),min(3,r+f)+1) if n+f else [0]):
       D=(max(w)-6 if w else 0)+r+j
       if D+4*j>20:continue
       for t in range(j,(20-D)//4+1):
        for h in range(t,(20-D-t)//3+1):
         for b in range(h,(20-D-t-h)//2+1):
          a=20-D-t-h-b
          for low in range(f+1):
           for mid in range(f-low+1):
            hi=f-low-mid
            if special(w,f):
             if mid:continue
            else:
             if 10*n+6*low+12*mid+15*hi>=60:continue
             if 2*sum(w)+6*low+12*mid+15*hi+16*k>=72:continue
            yield w,f,k,r,j,a,b,h,t,low,mid
def atoms(w,f,k,low,mid):
 for x in product((0,1),repeat=len(w)):
  v=12-sum(a*b for a,b in zip(w,x))
  for i in range(min(low,v//5)+1):
   for m in range(min(mid,v//5-i)+1):
    for z in range(min(f-low-mid,v//5-i-m)+1):
     for p in range(min(k,(v-5*(i+m+z))//4)+1):
      for q in range((v-5*(i+m+z))//4-p+1):
       g=v-5*(i+m+z)-4*p-4*q
       for d in range(g//3+1):
        for b in range((g-3*d)//2+1):
         yield x,i,m,z,p,q,d,b,g-3*d-2*b
def inequalities(w,f,k,r,j,a,b,h,t,low,mid):
 for x,i,m,z,p,q,L,B,A in atoms(w,f,k,low,mid):
    V=3*sum(x)-len(w)
    hi=f-low-mid
    Y=4*V+5*i-low+10*m-3*mid
    highlines=[5*z,12*z-4*hi] if hi else [0]
    if 12 in w and f>=2 and hi:highlines.append(10*z-3*hi)
    Yb=[Y+b for b in highlines]
    weak=[2-3*l for l in x]+[r-V]
    if low:weak.append(3*low-7*i if special(w,f) else 2*low-5*i)
    if mid:weak.extend([5*m-2*mid,mid-2*m])
    if hi:weak.extend([7*z-3*hi if special(w,f) else 2*z-hi,4*hi-5*z])
    strict=[3*l-1 for l in x]+([V-r+1] if r else [])
    if j:strict.extend(v-4*j+4 for v in Yb)
    if low:strict.append(5*i-low)
    if k:
       strict.append(3*p-2*k)
       ub=[18*(p+q)+2*k,18*(p+q)+9*p-6*k,18*(q+k)]
    else:ub=[18*q]
    for extra,a0 in [(A+B+L,a),(B+L,b),(L,h),(0,t)]:
       if a0:strict.extend(9*y+36*(extra-a0+1)+2*v for v in ub for y in Yb)
    yield strict+weak,len(strict)
def exact(rows,d):
    # Maximize the sum of strict multipliers over A x <= 0, x >= 0.
    # An unbounded ray certifies the claim. Zero itself is feasible.
    w=len(rows[0]); n=len(rows)
    A=[list(v) for v in rows]+[[-1]*d+[0]*(w-d)]
    basic=list(range(w,w+n)); other=list(range(w))
    # Integer dictionary. Each row, objective included, is recorded
    # up to a positive scale. Use Bland's rule for the zero ties.
    import math
    for _ in range(5000):
        pos=[j for j in range(w) if A[n][j]<0]
        if not pos:raise RuntimeError("no contradiction")
        j=min(pos,key=other.__getitem__)
        hit=[i for i in range(n) if A[i][j]>0]
        if not hit:
            den=math.lcm(*(u[-1] for u in A[:n] if len(u)>w and u[j]))
            m=[[other[j],den]] if other[j]<w else []
            for ix,u in zip(basic,A):
                if ix<w and u[j]:
                    m.append([ix,-u[j]*den//(u[-1] if len(u)>w else 1)])
            return m
        i=min(hit,key=basic.__getitem__)
        v=A[i][:];L=v[j]
        # The dictionary is D_r x_{B_r} = -sum A_{r,s} x_{N_s}.
        # The diagonal scale is kept in an additional coordinate.
        D=A[i][-1] if len(v)>w else 1
        v[j]=D
        for r in range(n+1):
            if r==i or not A[r][j]:continue
            u=A[r];c=u[j];u[j]=0
            h=[L*u[s]-c*v[s] for s in range(w)]+[L*(u[-1] if len(u)>w else 1)]
            a=math.gcd(*h)
            A[r]=h if a==1 else [b//a for b in h]
        A[i]=v[:w]+[L]
        basic[i],other[j]=other[j],basic[i]
    raise RuntimeError("too many pivots")
def verify(rows,d,mults):
    assert all(type(i)==type(c)==int and 0<=i<len(rows[0]) and c>0
               for i,c in mults)
    assert any(i<d for i,c in mults)
    assert all(sum(c*r[i] for i,c in mults)<=0 for r in rows)
N=C=0
for case in cases():
    rows=[]
    for row,d in inequalities(*case):rows.append(row)
    verify(rows,d,exact(rows,d))
    N+=1
    C+=len(rows)
print(N,C)
\end{verbatim}
\endgroup

\appendix
\clearpage\section{Several sizes at trial height six}\label{ch:Six}
\subsection{Result}\label{Six-1}
In Graph Balancing a job may be assigned to either of two distinct
vertices. We minimize the maximum assigned load. Parallel jobs are
allowed. This appendix uses a separate integer size for each eligible
incidence, called its code. Codes will also allow a test on instances
with arbitrary rational weights.

\begin{thm}\label{Six:main}
Suppose every job is of one of the following kinds.
\begin{itemize}
\item It has any number of eligible vertices, and at each such
vertex its code is one or two.
\item It has exactly two eligible vertices, and at each of them
its code is in $\{3,4,5,6\}$.
\end{itemize}
If the configuration LP with capacity six in codes is feasible, one
can construct in polynomial time an assignment of code load at most
nine at every vertex.
\end{thm}

In particular this gives the factor $3/2$ at target six for arbitrary
positive integer weights. Equivalently, a hardness gap strictly above
$3/2$ cannot have all weights integer multiples of $T/6$ at its
specified YES threshold $T$, unless $\mathrm P=\mathrm{NP}$.
The number of weights is larger than two and the light weights need
not lie in a single interval $(T/(2k+2),T/(2k)]$.

\txt{What is sharp.}
We give a matching hardness conclusion in Section~\ref{Six-4} by scaling an integral
gap of two versus three. The six-unit test does not yield a
$3/2$ approximation for all rational inputs.

\txt{Background.}
Ebenlendr, Kr\v{c}\'al and Sgall~\cite{eks} established the classical
hardness threshold. The slot matching method comes from Shmoys
and Tardos~\cite{st}. Page and Solis-Oba~\cite{page} obtained a
$3/2$ approximation for two weights. Here a simple transformation
places the boundary at code three, including jobs of exactly half
the capacity on the transformed side.

\subsection{Fractional lengths and integer slots}\label{Six-2}
A configuration at a vertex is a set of eligible jobs with total
code at most six. For each vertex choose a probability distribution
over configurations so that the inclusion probabilities $x$ for
each job sum to one over its eligible vertices. This is the full
configuration LP. It has polynomial size since each set has at
most six jobs. Surplus inclusion can always be removed.

For code $c$ transform a marginal $x$ to length
\[
 y=\begin{cases}
 x,& c\le2,\\
 \min(1,\max(0,3x-1)),& c\ge3 .
 \end{cases}
\]
The lengths of every job still sum to one by reflection on the
two endpoints in the second case. At each vertex put positive
lengths consecutively in nonincreasing code order. Cut at every
positive integer to form slots of length at most one. A job may
use a slot if its length has positive overlap with it.

Every job can be matched to a distinct slot. Indeed the lengths of
the overlaps give a fractional matching covering all jobs.
The neighboring slots of any set of jobs must therefore be at
least as numerous as the jobs. Hall's theorem and bipartite
matching give the assertion constructively.

\txt{Counting the maximum load.}
At a given vertex the sum of maximum codes in the slots bounds
the assigned code load. This sum is obtained by adding, for each
threshold $i=1,\ldots,6$, the ceiling of the length of the prefix
with codes at least $i$. To see this, count each slot once for
each threshold up to its maximum.

Call positive-length jobs with code at least three large. Let
$Y$ be their total length, $j=\lceil Y\rceil$, and $s$ their
largest code. Write $A,B$ for the sums of marginals at codes one
and two, respectively. If there are no large jobs the bound is
$\lceil A+B\rceil+\lceil B\rceil\le7$ since $A+2B\le6$.

Any two jobs of which one has code at least four and the other
at least three are incompatible. Their marginals sum to at most
one, and so do their lengths by monotonicity and reflection.
In particular the total length at codes at least four is at most
one. Indeed at most two of them can have marginal above $1/3$.
Thus for $s\ge3$ the slot bound is exactly
\begin{equation}\label{Six:P}
 P=\lceil Y+A+B\rceil+\lceil Y+B\rceil+j+(s-3).
\end{equation}

\subsection{The local bound}\label{Six-3}
Let $a$ count the large jobs of code at least four and let $b$
count those of code three. Each large job satisfies $3x\ge1+y$.
At most two code-three jobs fit, and none fits with a higher one.
Taking expectations gives
\[
  2a+b+Y+\sum_{c\ge4} y\le6.
\]
Here and below sums involving $y$ over large jobs count only positive
lengths. Hence $j\le3$, since $Y\le a+b$ as well.
If $s\ge4$ and $j\ge2$, then $b\ge2$. For $b=1$ the code-three
job is incompatible with all the higher jobs, so their combined
marginals sum to at most one. At most two are positive in length
and these lengths sum to at most one. The case $b=0$ is immediate.
It follows that $s\ge4$ implies $j\le2$.

Let $U=Y+A+B$ and $V=Y+B$. The expected capacity bound gives
\[
 U+V\le 6+\sum_{\rm large}\left[(2-c/3)y-c/3\right].
\]
Every summand is nonpositive and the one at code $s$ is at most
$2-2s/3$. Consequently $\lceil U\rceil+\lceil V\rceil\le
\lceil8-2s/3\rceil+1$. This suffices in~\eqref{Six:P} for
$s=3,j\le2$ and for all $s$ when $j=1$.

\txt{Remaining possibilities.}
Since each large job costs at least $1+y$ in expectation and
a largest job costs at least $s/3+y$, we have
\[
 V\le U\le6-(a+b-1)-s/3.
\]
If $s=3,j=3$ then $b\ge3$ and $U\le3$, giving $P\le9$.
If $s\ge4,j=2$, then $a+b\ge3$ and $U\le4-s/3$.
For $s=4$ this gives two ceilings at most three. For $s=6$
it gives two ceilings at most two. Both yield $P\le9$.

Finally let $s=5,j=2$. We have $U\le7/3$. Let $x_*,y_*$
belong to one code-five job. In its presence neither a two nor
another large job fits. In its absence the capacity is six, so
\[
 B+\tfrac32\sum_{\rm other\ large}x\le3(1-x_*).
\]
Since $y\le3x/2$ for every large job,
$V\le3(1-x_*)+y_*\le2$. Thus $P\le3+2+2+2=9$.
This proves Theorem~\ref{Six:main}.

\subsection{Using the test on rational weights}\label{Six-4}
\txt{An explicit family.}
Fix $\rho\ge3/2$ and a trial $T$. Suppose every size $w$ belongs
to at least one of the six bands
\[
       cT/7<w\le c\rho T/9,\qquad c=1,\ldots,6.
\]
Choose one such $c$ per job at both endpoints. A set of total
weight at most $T$ has code sum strictly below seven, hence at most
six. A set of code sum at most nine has weight at most $\rho T$.
Thus the algorithm either rules out the original configuration LP
at $T$ or returns an assignment of height at most $\rho T$.
This covers arbitrarily many distinct rational weights. At
$\rho=8/5$ one can use, for example, any mixture of weights from
$(T/7,8T/45]$, $(2T/7,16T/45]$ and $(3T/7,8T/15]$, together with sizes in the three higher bands.

\txt{A more flexible test.}
Try a common size threshold separating codes one and two from
codes three through six. Within each group at each vertex try
all nondecreasing code assignments in size order. This takes
polynomial time by enumerating the four internal breakpoints.
The choices at the two ends of an edge may differ within the group.
Check at each vertex that every set fitting at $T$ has code sum
at most six, and compute the maximum original weight of a set
of code sum at most nine. It suffices to check sets of size at
most seven for the first property, by taking a minimal violation,
and size at most nine for the second. Minimize this maximum
independently at each vertex under the first property.
The largest resulting value is a certified output bound if the
coded LP is feasible. A threshold without admissible codes gives
no rejection of the original instance.

\txt{Sharpness.}
We prove the sharpness statement directly by reduction from 3-SAT with three literals per clause. Assume the formula is nonempty and discard unused variables. For each variable with $h$ occurrences introduce vertices $P_i,Q_i$ for $1\le i\le h$. Indices are cyclic. Add a job of size six between $P_i,Q_i$ and a job of size three between $Q_i,P_{i+1}$. A single occurrence gives two parallel jobs, which are permitted. For each clause introduce one vertex and connect it by a job of size three to the $P_i$ of each positive occurrence and the $Q_i$ of each negative occurrence. Each occurrence has its own index. All jobs have two distinct endpoints.

At height six a vertex on a variable cycle cannot receive both cycle jobs. There are as many cycle jobs as vertices, so every vertex receives exactly one. This forces a consistent cyclic orientation. Set the variable true when the size-six jobs enter the $Q_i$ vertices. Then a clause job can enter its variable endpoint only if the corresponding literal is true. Every clause must send at least one of its three jobs away, proving satisfiability.

Conversely, use the cyclic directions specified by any assignment. Send every true occurrence to its variable endpoint and the others to their clauses. A variable vertex receives at most six. A satisfied clause receives at most six and a false clause receives nine. Hence a satisfying assignment gives optimum six, forced by a size-six job. If the formula is unsatisfiable, every load is a multiple of three, so the optimum is exactly nine. This construction is linear in the number of occurrences. Thus no polynomial test with a factor strictly below $3/2$ exists on this grid unless $\mathrm P=\mathrm{NP}$.

At each variable vertex mix the size-six singleton and the set of all incident size-three jobs equally. At each clause mix a uniform singleton and a uniform pair equally. These are configurations at six and each job has marginal $1/2$ at both ends. The LP optimum is therefore six in both cases. This last assertion is independent of the integral reduction.
\subsection{Scope and verification}\label{Six-5}
The algorithm uses only code counts and a polynomial LP. The
condition on the two ends of a job ensures complementary lengths.
If one incidence has code two and the other code three, a marginal
of $2/5$ at the latter would be changed to $1/5$ while the other
would stay $3/5$, losing coverage. This explains the common cutoff
in the rational test.

The derivation in Section~\ref{Six-3} proves the local claim for every feasible vector, without any numerical tolerance.
\clearpage\section{Rounding a common interval of light sizes}\label{ch:Intervals}
\subsection{The result}\label{Intervals-1}
In Graph Balancing every job is an edge of positive weight with two
distinct eligible endpoints. Assign each job to one endpoint to
minimize the maximum assigned load. Parallel jobs are allowed.
Fix a positive rational threshold $T$. A job of weight more than
$T/2$ is heavy. The remaining jobs are light.

\begin{thm}\label{Intervals:main}
Suppose for an integer $k\ge1$ every light job has weight in
\[
                  \left(\frac{T}{2k+2},\frac{T}{2k}\right].
\]
There is a polynomial algorithm that either certifies infeasibility
of the full configuration LP at $T$ or returns an assignment of
height at most $3T/2$. Heavy weights may vary arbitrarily.
The statement still holds if light jobs have arbitrary nonempty
eligibility lists. Heavy jobs retain two distinct endpoints.
\end{thm}
In particular the test applies when all jobs exceed $T/4$, when
all light jobs have one common size, and when they have many sizes
inside one of the displayed intervals. For example, at $T=60$
the light weights $11,12,13,14,15$ are all allowed together with
arbitrary heavy weights in $(30,60]$.

\txt{Consequences.}
A hardness reduction with a specified YES threshold $T$ and a NO
lower bound strictly above $3T/2$ cannot stay within this hypothesis
unless $\mathrm P=\mathrm{NP}$. At an LP optimum a gap above
three halves also requires light jobs in at least two intervals.
This distinction matters because a hardness reduction compares
two integral cases, whereas an LP gap compares two values on one input.

\txt{Earlier results.}
Ebenlendr, Kr\v{c}\'al and Sgall~\cite{eks} established hardness below
$3/2$. Page and Solis-Oba~\cite{page} gave a $3/2$-approximation for
two weights. Jansen and Rohwedder~\cite{jr} bounded the configuration
LP gap for general Graph Balancing by $1.749$. Here the number of
distinct heavy and light weights is unbounded, subject to the given
restriction on the light sizes.

\subsection{A polynomial list of inequalities}\label{Intervals-2}
Normalize $T=1$ by rescaling weights. Set
\[
        u=1/(2k+2),\qquad b=1/(2k),\qquad kb=1/2.
\]
Reject if some job exceeds one. A configuration at a vertex is a
set of eligible jobs fitting within one. The full configuration LP
asks for a distribution on these sets at each vertex so that each
job has total inclusion probability one across all its eligible
vertices. We use only necessary inequalities on the marginals.
Consequently a rejection by our smaller system is valid.

For each eligible pair let $x_{vj}\ge0$ denote the marginal and
require $\sum_v x_{vj}=1$ for every job. At a given vertex write
\[
 r=1-\sum_{e\text{ heavy}}x_{ve}\ge0,
 \qquad M=\sum_{j\text{ light}}x_{vj}.
\]
In a configuration solution $r$ is the probability of no heavy job.
Let $N(s)$ denote the mass of light jobs of size at least $s$,
and $N^+(s)$ the mass of those strictly above $s$.
Since light sizes exceed $u$, at most $2k+1$ fit alone and
at most $k$ fit with a heavy job. Require
\begin{equation}\label{Intervals:total}
 M\le k+(k+1)r.
\end{equation}

For each incident heavy edge $e$ of weight $w$ define
\[
     z=x_{ve},\qquad p=1-w,\qquad d=\lfloor p/b\rfloor.
\]
Here $0\le d\le k-1$. With $e$ at most $d+1$ light jobs fit.
Indeed $p<(d+1)b\le(d+2)u$, where the last inequality uses
$d+1\le k$. Thus require
\begin{align}
 M&\le k+(k+1)r-kz+(d+1)z,\label{Intervals:count}\\
 N^+(p)&\le k+(k+1)r-kz.\label{Intervals:large}
\end{align}
For the second bound, jobs heavier than $p$ cannot occur with $e$.
Both inequalities use $2k+1$ in the mass $r$ and $k$ in the
remaining mass $1-r-z$ outside $e$.

\txt{One further case.}
When $d=1$, two light jobs might fit with $e$, even though two
arbitrary light jobs need not fit in the residual space $p$.
The next two inequalities preserve the relevant size information.

\subsection{The case of two possible companions}\label{Intervals-3}
Assume $d=1$, so $k\ge2$. For every incident light size $c>p/2$
require
\begin{equation}\label{Intervals:one}
 N(c)\le k+(k+1)r-kz+z .
\end{equation}
Only one light job of size at least $c$ can occur with $e$.
For each triple of incident light sizes $a\ge y\ge c$, allowing
repetitions, with
\[
                  y+c>p,\qquad a+y>b+u,
\]
require
\begin{equation}\label{Intervals:four}
 N(a)+N(y)+2N(c)
 \le 8kr+4z+4k(1-r-z).
\end{equation}

\begin{lem}
Inequality~\eqref{Intervals:four} holds in the full configuration LP.
\end{lem}
\begin{proof}
For a single configuration write $n(s)$ for the number of light jobs
of size at least $s$. We bound its score $n(a)+n(y)+2n(c)$.

With $e$ present, if a light job reaches $y$, no other one can reach
$c$ because $y+c>p$. The score is at most four. If no job reaches
$y$, at most two reach $c$, again giving at most four. With any other
heavy job, at most $k$ light jobs contribute at most four each.

With no heavy job, at most $2k$ light jobs give score at most $8k$.
Consider a set of $2k+1$. If its score exceeds $8k$, then
$n(a)+n(y)\ge4k-1$ since $2n(c)\le4k+2$. As
$n(a)\le n(y)\le2k+1$, this implies
\[
           n(a)\ge2k-2\ge k,\qquad n(y)\ge2k.
\]
Take $k$ jobs reaching $a$ and $k$ others reaching $y$. One
additional job exceeds $u$. Their total weight exceeds
\[
           k(a+y)+u > k b+(k+1)u=1,
\]
a contradiction. Taking expectations gives~\eqref{Intervals:four}.
\end{proof}
The system has polynomial size, with at most cubically many
triples per heavy incidence. Solve it by rational linear programming.
If feasible, keep any feasible vector. No distribution on actual
configurations is needed in the rounding steps.

\subsection{Rounding the heavy edges}\label{Intervals-4}
Form the graph of heavy edges, including isolated vertices.
In each connected component the number of edges is at most its
number of vertices, by summing the heavy marginal constraints.
Each component is therefore a tree or has one cycle, possibly a
cycle of two parallel edges. In a component with one cycle every
$r_v=0$. Direct the cycle cyclically and all branches away from it.
Each vertex gets one heavy job. Give each vertex $k$ ordinary slots
for light jobs. They cover its fractional mass by~\eqref{Intervals:total} and
their total weight never exceeds $1/2$.

\txt{A tree component.}
The numbers $r_v$ sum to one on a tree. For an edge $vw$, its
marginal at $v$ equals the sum of $r_i$ on the $w$ side of the
cut obtained by removing the edge. Indeed the $v$ side on $s$
vertices has $s-1$ internal edges, so summing the equations defining
$r_i$ over that side gives $1-x_{v,vw}$. Once we choose a root,
orient the tree away from it. Only the root gets no heavy job.

Temporarily allow every vertex as a root. While at least two
vertices remain, remove any leaf $v$ of the remaining tree for
which the sole remaining neighbor edge has marginal $z_v$ at $v$
satisfying
\[
                  (k+1)r_v-kz_v\le0.
\]
Use the original marginals throughout. A removed vertex will receive
that neighbor edge for every final choice of root. Stop when no
such leaf exists or only one vertex remains.

If the remaining tree is a singleton, make it the root. Give that
vertex $2k+1$ ordinary slots, sufficient by~\eqref{Intervals:total} and of
total weight at most $(2k+1)b\le3/2$. Removed vertices are handled
in Section~\ref{Intervals-5} with $D_v=0$. Otherwise for each remaining vertex $v$ select
a heaviest edge among its remaining neighbors. It bounds every
possible future incoming heavy weight at $v$. At a removed vertex
select its determined incoming edge.

\begin{lem}\label{Intervals:budget}
For each vertex with a selected edge let $z_v$ be its marginal at
that vertex and let $D_v=\max\{0,(k+1)r_v-kz_v\}$.
Then $\sum_v D_v\le1$ in each tree.
\end{lem}
\begin{proof}
Removed vertices contribute zero. If two or more vertices remain,
choose two leaves. Their terms are positive. Their selected edge
marginals sum to at least one, because the two original tree parts
on the leaf sides are disjoint, and the marginals are one minus
the respective masses. Summing only positive terms thus gives
at most $(k+1)\cdot1-k\cdot1=1$.
\end{proof}
\subsection{One shared slot per tree}\label{Intervals-5}
For each tree with at least two remaining vertices create one extra
slot, shared by the tree. At a vertex $v$ with a selected edge we
may send up to $D_v$ of its fractional light mass to this slot.
Keep a record of the contributing vertex of each piece. Only
remaining vertices have positive budget. If an integral matching
later puts a job from $v$ in this slot, make $v$ the root.
Lemma~\ref{Intervals:budget} ensures fractional capacity one.

Write $w$ for the selected heavy weight, $z$ for its marginal,
$D=D_v$, $p=1-w$ and $d=\lfloor p/b\rfloor$. We describe ordinary
slots at $v$ that cover the remaining light fractions and whose
maximum possible combined weight is at most
\[
                    kb+p=3/2-w.
\]
Here a slot has capacity one in number of jobs, and a job may use
it only if it contributed positive mass there. Its maximum weight
is therefore the largest size with positive contribution.
The distinction between mass and weight is essential.

\txt{Case $d=0$.}
Reserve one slot for light jobs of weight at most $p$, and $k$
unrestricted slots. We have
$N^+(p)\le k+D$ by~\eqref{Intervals:large} and
$M\le k+D+z\le k+D+1$ by~\eqref{Intervals:count}.
Move up to $D$ mass of the largest jobs to the shared slot.
The remaining jobs heavier than $p$ use at most $k$ slots.
Fill the unused space with the other jobs and put any remainder
in the reserved slot. The combined weight bound follows.

\txt{Case $d\ge2$.}
We show that $M\le k+d+D$. If $(d+1)z\le d$, this is
\eqref{Intervals:count}. Otherwise use $r\le1-z$ to obtain
\[
 M\le 2k+1-(2k-d)z
     < 2k+1-(2k-d)\frac{d}{d+1}\le k+d.
\]
The last comparison is equivalent to $k(d-1)\ge1$.
After moving up to $D$ mass to the shared slot, $k+d$
ordinary slots suffice and have total weight at most $kb+db$.

\txt{Case $d=1$.}
Order the fractional pieces of the light jobs by nonincreasing
weight. Move the first $\min(D,M)$ mass to the shared slot.
Pack the rest in order into slots of mass one, splitting a piece
when necessary. By~\eqref{Intervals:count} at most $k+2$ slots are used.
If at most $k+1$ are used the weight bound follows from $p\ge b$.

\subsection{The last three slots}\label{Intervals-6}
Suppose exactly $k+2$ ordinary slots are used in the case $d=1$.
Denote the maximum weights in the last three slots by $a,y,c$,
in that order. Since the first $k-1$ slots weigh at most $b$ each,
it suffices to show
\[
                    a+y+c\le b+p.
\]
Suppose the opposite. Each slot contains a positive piece of its
maximum weight. Counting the preceding slots gives the strict bounds
\begin{align*}
 N(a)&>D+k-1,& N(y)&>D+k,& N(c)&>D+k+1.
\end{align*}
These hold even with equal weights or a job split across slots.
If $c>p/2$, inequality~\eqref{Intervals:one} gives $N(c)\le k+D+z$,
which is impossible. Hence $c\le p/2$. As $a\le b$,
the supposed excess implies $y+c>p$. Also
$a+y>b+p-c\ge b+p/2$. If $p/2<u$ we would have
$c\le p/2<u$, impossible for a light job. Thus $a+y>b+u$.

Consequently~\eqref{Intervals:four} applies. Combining it with the three
strict bounds gives
\[
 4D+4k+1
 < N(a)+N(y)+2N(c)
 \le 4k+4kr-4(k-1)z.
\]
But
\[
 kr-(k-1)z-D\le\frac{1}{2k+1}.
\]
To check this, when $(k+1)r\le kz$, the left side is at most
$r/k$ and $r\le k/(2k+1)$ since $r+z\le1$. In the other case
the left side equals $z-r$, which is at most $z/(k+1)$, with
$z\le(k+1)/(2k+1)$. Since $k\ge2$, we obtain
$1<4/(2k+1)\le4/5$, the required contradiction.

\txt{Why the shared slot is safe.}
If the vertex is chosen as root, its ordinary slots still weigh
at most $3/2-w$. The one additional job weighs at most $b\le1/2<w$,
so the total is at most $3/2$. At any other vertex the incoming
heavy job has weight at most $w$, as required.

\subsection{Combining the assignments}\label{Intervals-7}
\begin{proof}[Proof of Theorem~\ref{Intervals:main}]
Use the feasible marginals from Sections~\ref{Intervals-2} and \ref{Intervals-3}. Form a bipartite
graph between the light jobs and all the slots. Each positive
fraction placed in a slot defines an edge. On an edge to a shared
slot remember the eligible vertex used by the fraction. Multiple
labels for one edge are harmless since we can use any one of them
if this edge is selected.

Every light job supplies one unit of mass, and each slot takes at
most one. For every set of jobs their total mass equals their
number and can enter only neighboring slots. Thus Hall's condition
holds. A polynomial matching algorithm assigns each light job
to a distinct slot.

Use the recorded label to choose the root of a tree with an occupied
shared slot. For a tree whose shared slot is unused choose any
remaining vertex. This determines all heavy orientations, as described
in Section~\ref{Intervals-4}. Sections~\ref{Intervals-5} and \ref{Intervals-6} give the bound at every vertex with
a selected edge. Singleton roots and components with a cycle were
handled directly in Section~\ref{Intervals-4}. Multiplying all weights by $T$
finishes the proof.
\end{proof}

\txt{Complexity.}
The inequalities have polynomial bit length. In particular we need
only the triples of sizes occurring in the input. Rational linear
programming gives a polynomial bit length solution whenever the
system is feasible. A slot with no positive mass is never constructed.
Even for $k$ encoded in binary the number of nonempty slots is
polynomial, since the total light mass is the number of light jobs
and each vertex uses only a constant number of partially filled
slots. The graph operations and matching are polynomial as well.

\txt{Scope of the proof.}
For a threshold test the integer $k$ is read off from any one
light size $s$ as $\lfloor T/(2s)\rfloor$, followed by checking
all the others. If there are no light jobs, the heavy graph alone
suffices. The common integer is used in the sum of the budgets
over a tree. The argument does not imply a general three-halves
bound when several intervals occur in one tree.

\clearpage\section{Reserving slots for selected light incidences}\label{ch:Reservations}
\subsection{Result}\label{Reservations-1}
Each job must go to one of two distinct vertices. Normalize the
trial height to one. A job of weight above $1/2$ is heavy and all
others are light. Fixed nonnegative loads are allowed. The jobs
between any two vertices can have arbitrary multiplicity. Let $L$
be the light multigraph. Write $d_v$ for the degree in $L$, and
$P_v(k)$ for the sum of the $k$ largest incident light weights,
using zeros to pad the list. We take $P_v(0)=0$.

\begin{thm}\label{Reservations:main}
There is a polynomial algorithm that either certifies that height
one is impossible, or gives an orientation of height at most $1+R$.
One may take
\[
 R=\max_v P_v(\lfloor\Delta/2\rfloor),\qquad
 \Delta=\max_v d_v.
\]
The algorithm actually minimizes $R$ under the sufficient linear
test in Section~\ref{Reservations-2}. In particular it gives the following guarantees.
\begin{enumerate}
\item If $\Delta\le2k+1$ and the $k$ heaviest light jobs at each
vertex weigh at most $1/2$ together, it gives $3/2$.
\item For arbitrary degrees the same guarantee holds if the local
budgets $k_v=\max\{j\le d_v:P_v(j)\le1/2\}$ pass the test.
In particular it suffices that every vertex subset $S$ spans at
most $\sum_{v\in S}k_v$ light jobs.
\end{enumerate}
\end{thm}

For instance degree five in the light graph allows weights $.31$
and $.19$ at the same vertex if no other incident light job is
heavier than $.19$. The heavy jobs can have arbitrary weights.
With no restriction on the degree, the theorem gives an
instance-dependent guarantee. A star of light jobs has no degree
restriction at its center in the second test, since each job can
be allocated to its leaf. 
The classical lower bound is due to Ebenlendr, Kr\v{c}'al and
Sgall~\cite{eks}.

\subsection{A satisfiability test followed by matching}\label{Reservations-2}
Reject a fixed load exceeding one. Introduce a direction bit for
each job. Forbid receiving any single job or any pair that together
with the fixed load would exceed one. These prohibitions are clauses
of length at most two, and every height-one solution satisfies them.
Reject an unsatisfiable formula. Otherwise use any satisfying assignment,
called the initial assignment. Keep its heavy jobs fixed.
There is at most one incoming heavy job per vertex.
At each vertex make one slot accessible only to light jobs initially
assigned there. Its occupant together with the heavy job, if present,
and the fixed load always fits within one.

\txt{Ordinary slots.}
Give vertex $v$ also $k_v$ slots open to every incident light job.
Any matching covering all light jobs gives height at most
$1+\max_v P_v(k_v)$ because these additional jobs are distinct.
For a proposed $R$ take the largest $k_v\le d_v$ with $P_v(k_v)\le R$.
Try the sorted list of all prefix sums, including zero.
The matching itself is polynomial. The following sufficient test
works independently of the satisfying assignment.

For each light job $e=uv$ use nonnegative $q_e,p_{ue},p_{ve}$ and
require
\begin{align*}
 q_e+p_{ue}+p_{ve}&=1,\\
 \sum_{e\ni v} q_e&\le1, &
 \sum_{e\ni v}p_{ve}&\le k_v .
\end{align*}
Send $q_e$ to the reserved slot at the initial head and the two
other fractions to the corresponding ordinary slots, distributing
them uniformly over these slots when present. This fractional
matching proves Hall's inequalities by summing over any job subset,
so a covering integral matching exists.

For $\Delta>0$ take $q_e=1/\Delta$ and split the rest equally.
The ordinary demand at a vertex is at most $(\Delta-1)/2$,
bounded by $\lfloor\Delta/2\rfloor$. If the vertex subset test
in Theorem~\ref{Reservations:main} holds, the ordinary slots alone suffice by
Hall's theorem applied to the endpoint set of any job subset.
This proves the theorem, with the edgeless case immediate.

\txt{An improvement after choosing the heavy jobs.}
Allow the reserved slot at each vertex to receive any light job
that fits there together with its fixed and heavy load. This includes
all initial choices. Run the same matching test and minimize $R$
once more. This step may improve a particular answer.

\subsection{An exact obstruction for the reserved slots}\label{Reservations-3}
For a set $F$ of light jobs let $V(F)$ be its endpoints.
A vertex cover is a set touching every job in $F$. Write $\tau(F)$
for its minimum size.

\begin{prop}
For given ordinary budgets the original reserved slots suffice for
\emph{every} initial direction of the light jobs if and only if
\[
       |F|\le\sum_{v\in V(F)}k_v+\tau(F)
          \qquad\text{for all }F\subseteq E(L).
\]
Here the quantifier includes orientations that fail the pair test.
\end{prop}
\begin{proof}
For fixed directions the reserved neighbors of $F$ are precisely
its different heads. They form a vertex cover. Conversely, for a
minimum cover, send each job of $F$ to a covering endpoint and
orient other jobs arbitrarily. The minimum possible number of
reserved neighbors is therefore $\tau(F)$. The result follows from
Hall's theorem in both directions.
\end{proof}
A failed matching for an actual satisfying assignment supplies a
violated inequality. Start an alternating search from the unmatched
jobs of a maximum matching. All neighboring slots of the reached
jobs are matched back to reached jobs, and at least one reached
job is unmatched. This gives a deficient set $F$ and its actual
head cover. There is no need to compute $\tau(F)$.

\txt{A limitation of the degree bound.}
For $k\ge2$ take the complete bipartite graph with $2k+2$ vertices
on each side and light weights $1/(2k)$. Give each vertex one
heavy job to its own private leaf, of weight $1-1/(2k)$ at left
vertices and one at right vertices. Send the heavy jobs to the
nonleaves and all light jobs left. The pair test passes. The
ordinary budget is $k$ for $R=1/2$, and the right side has no
available reserved slots even with the improvement. The total
capacity per left-right pair of vertices is $2k+1$ against $2k+2$
jobs per pair on average. On the other hand, sending all heavy
jobs to the leaves and splitting the light degrees evenly gives
height at most one. For example number both sides modulo $2k+2$
and use $k+1$ consecutive cyclic differences for each direction.
This is a limitation of fixing the heavy jobs arbitrarily.

\subsection{Two extensions to general inputs}\label{Reservations-4}
\txt{Eliminating paths.}
Let the branch vertices be those of total degree at least three.
Each component remaining after deleting them is a path, a cycle
or an isolated vertex with at most two jobs to branch vertices.
For each subset of these boundary jobs sent outside, check height
one inside. A path needs only the direction of the preceding job
as a state. For a cycle try both directions of the first job and
check the last vertex at closure. Store one witness per feasible
subset. Reject if there is no feasible subset.

Feasible outside subsets are upward closed. If there is a unique
minimal one, charge its jobs as fixed loads and use its witness.
Otherwise the two singleton subsets are minimal. If one boundary
job is light, take the witness sending just it outside, then move it
back inside. This gives height at most $3/2$ within the component
and frees both outside endpoints. If both jobs are heavy, keep one
binary choice between the two outside endpoints, with the appropriate
weight at each end. If the endpoints coincide, take the smaller one
as a fixed load. Every height-one solution can be projected to this
reduced test since a component sending both jobs out can instead
send just one. The pair test and matching apply unchanged, even
with different heavy endpoint weights. Recover each component
from its witness. Thus at $R=1/2$ the light-degree and density
conditions need only concern direct light jobs between branch vertices.

\txt{Exponential parameter.}
After this reduction one may set aside any $b$ light jobs, enumerate
their $2^b$ directions and charge them as fixed loads before the pair
test. If the remaining light graph passes the linear test at $1/2$,
the algorithm distinguishes height one from height above $3/2$
in $2^b$ times polynomial time. This works on every graph, and is
polynomial when $b$ is logarithmic. A failed matching is not a
certificate against height one unless a structural hypothesis
guarantees matching for a surviving branch. The method gives no
uniform polynomial improvement for the unrestricted problem.

\clearpage\section{Trees of heavy jobs with external light links}\label{ch:Trees}
\subsection{Two guarantees}\label{Trees-1}
A job has positive weight and exactly two distinct eligible endpoints.
Parallel jobs are allowed. Normalize a proposed makespan $T$ to one.
Call jobs above $1/2$ heavy and the rest light. A heavy component
containing an edge must be a tree or unicyclic in a feasible instance,
since each vertex receives at most one heavy job. A light job joining
a vertex in a heavy tree to an outside vertex is called a link.

\begin{thm}\label{Trees:main}
Assume the heavy jobs form trees and every light job has at least one
endpoint outside all nontrivial heavy trees. At each tree vertex $v$
let $s_v=1-\min_{e\ni v,\ e\text{ heavy}}w_e$, and put $s=\max_v s_v$.
Given feasibility of the configuration LP at one, one can orient
the graph at the following heights.
\begin{enumerate}
\item For $s\le 1/3$, the height is at most
$1+\max\{1/2,1/3+s\}$. In particular heavy weights in $[3/4,1]$
give $19/12$.
\item Suppose the incident heavy weights are equal at each vertex
with links. There is no lower bound on them beyond $1/2$.
The height is at most $3/2$ if each such vertex satisfies at least
one of the following local tests:
\begin{itemize}
\item $s_v\le1/6$ or the total weight of its links is at most $3/2$,
\item there are at most four links, or
\item the three smallest links have total weight greater than one,
or there are at most five links and $s_v\le1/4$.
\end{itemize}
\end{enumerate}
\end{thm}
The tests can differ between vertices. We prove the rounding with
a polynomial number of operations on explicit lists. For fixed
$\epsilon>0$ the corresponding integral promise tests with additive
$\epsilon$ in the ratio use polynomial time, including in
$1/\epsilon$. A feasible orientation at one guarantees success.

\note{Neither guarantee gives a uniform improvement for unrestricted
graphs. Section~\ref{Trees-7} removes the structural assumptions at a parameterized
running time. The classical hardness threshold is due to Ebenlendr,
Kr\v{c}'al and Sgall~\cite{eks}.}

\subsection{Fractional choices}\label{Trees-2}
Scale to the exact LP target for the proof. A configuration is a set
of incident jobs of total weight at most one. The LP supplies a
distribution at each vertex with inclusion probabilities summing
to one over the two ends of each job. Delete surplus inclusions if
necessary. The rounding needs only explicit lists of positive mass.

\txt{Root and additional lists.}
A tree has one unit of total probability without an incoming heavy
job, since it has one fewer heavy job than vertices. Combine all
such configurations into a single list for the tree. Each entry
$(v,C)$ chooses a root $v$ and a set $C$ of links there, of weight
at most one. Write $p_v$ for the mass at $v$. An integral choice of
root directs the heavy jobs away from it.

For each incident heavy edge $e$ at $v$, let $U_{ve}$ be the
component beyond $e$ after deleting $e$. Keep an additional list of
link sets at $v$ that accompanied $e$. Each weighs at most $1-w_e$.
Maintain its total mass at
\[
                 q_{ve}=\sum_{u\in U_{ve}}p_u .
\]
Indeed, all heavy edges internal to $U_{ve}$ consume $|U_{ve}|-1$
units of probability there. The remaining unit is divided between
the root mass there and the probability that $e$ enters that side.
This gives the identity. In case 2 pool the additional lists at each
vertex into one list of mass $1-p_v$. Every listed set fits with
any possible incoming edge there. Lists consisting of the empty set at vertices with
unequal incoming weights may use the same pooling.

\txt{Outside load rows.}
A link goes to the tree exactly when chosen. At its outside
vertex count its weight times the complementary probability.
Every light job between two outside vertices makes an independent
choice of endpoint. Initially the resulting load at every outside
vertex is at most one. Fixed loads there are allowed throughout.
The only inequalities retained during the rounding are these
outside load bounds. All other conditions on the masses are
equalities and nonnegativity. A choice here means a list of
alternatives with a specified total probability. We change the
probabilities by linear algebra and never need random sampling.

\subsection{Reduction rules and the dimension count}\label{Trees-3}
Discard zero masses permanently. Once $p_v=0$, merge the additional
lists at $v$ into an independent choice of total mass one. Its set
weighs at most $1/2$, so even a different incoming heavy job fits
at height $3/2$. At a possible root with just one positive additional
list consisting of one set $B$, immediately take all its links at
$v$. Remove them from the root entries, erase the list and remember
$B$. This only lowers outside loads. If $v$ is a nonroot later,
$B$ fits with the incoming heavy job, because the possible roots
only decrease and, in case 2, the pooled lists are compatible.
If it becomes the root, $B$ weighs at most $1/2$. Process each
such vertex once. A unique remaining root entry can be finalized.

\txt{Counting possible increases.}
For each live outside row let $b$ be the sum over its undecided jobs
of weight times current probability at the other endpoint.
The row can increase by at most $b$ in all future steps, provided
integral decisions are kept. Put $a=\max(1/2,1/3+s)$ in case 1
and $a=1/2$ in case 2. A row with $b\le a$ may be dropped.
We will ensure that the sum of all $b$ is at most $a$ times
the dimension before the live rows are imposed.
An independent choice of $l\ge2$ sets, each weighing at most
$a$, contributes at most $a$ and has $l-1$ degrees of freedom.
A fractional outside job contributes at most its weight over both
rows with one degree of freedom.

For a tree let $m$ count its root entries. Write $t$ for the sum of
list sizes minus one per remaining additional list. The dimension is
$m-1+t$ since list totals are prescribed by root masses. In case 2
the contribution is at most $1+t/2$, as every remaining additional
list has at least two entries. This suffices for $m\ge3$.
In case 1 let $b'$ count possible roots with two or more positive
additional lists. Then $b'\le m-2$ for $m\ge2$: leaves of the minimal
subtree on possible roots have only one relevant incoming direction,
and with one possible root $b'=0$. The bound is $1+(b'+t)s$.
For $m\ge4$ this is at most $a(m-1+t)$, since
$1+2s\le3a$ and $s\le a$. For $m=3$ only $b'=1,t=0$ needs
attention since $1+2s\le3a$. For $m=2$, $t\ge2$ suffices in
both cases. We treat all exceptions next.

\subsection{Two root entries and no additional lists}\label{Trees-4}
Any set of light jobs of weight at most one fits in three half-unit
bins. Insert items into the first bin in which they fit. Opening
a fourth would make bins one and two together heavier than $1/2$,
and similarly bins three and four, a contradiction.

\txt{Different vertices.}
Pack the two root sets separately into three bins each, allowing
empty bins. For each of the three positions make an independent
choice of its two bins using the original root probabilities.
This preserves all link marginals. Root at the vertex chosen at
least twice. The other receives at most one bin on top of its
compatible fixed set. The root receives a subset of its original
set and any fixed set. Both loads are at most $3/2$.

\txt{Same vertex.}
Both entries now belong to the unique possible root. Its remembered
set $B$ may be nonempty. Fix the intersection of the entries and
write $c$ for its weight. Divide each difference into three bins,
sort by decreasing bin weight and pair equal ranks as above.
The root receives at most
\[
              w(B)+c+\sum_{i=1}^3\max(d_i,f_i),
\]
where $d,f$ are the two sorted weight triples.
This is at most $w(B)+1+1/3$. Indeed enlarge each triple to
sum $L=1-c$, filling earlier coordinates first up to $1/2$.
The first coordinates lie between $L/3$ and $\min(L,1/2)$.
The second lie between $\max(0,(L-1/2)/2)$ and $L/2$, and the
last between zero and $L/3$. Each coordinate difference is at
most $1/3$ in absolute value. Three differences summing to zero
have sum of positive parts at most their largest absolute
value. This proves case 1 and the first small-$s_v$ test in case 2.

For case 2 the total-link test is immediate. Whenever each entry
has at most two jobs, pair the jobs singly in two bins, putting
a shared job at the same index and padding by empties. At most
one unit of weight can be taken from the bins. This applies when
the three smallest links exceed one in total. With at most four
links and $B$ nonempty, at most three remain. If the union fits
within one, use the union as an upper bound. Otherwise neither
entry contains the entire union, so each has at most two links.
If $B$ is empty the general estimate already suffices.

\subsection{One additional degree of freedom}\label{Trees-5}
\txt{Five links and $s_v\le1/4$.}
A nonempty $B$ leaves at most four links. Only incomparable sets
need attention, since otherwise their union has weight at most
one. By the two-bin argument of Section~\ref{Trees-4}, we may assume that one entry contains
three links. If there are two common links, there is at most one
other per entry and the larger entry weight bounds the result.
If there is just one common link, of weight $c$, pair the two
remaining links of the first set in decreasing order with the one
remaining link and an empty bin of the second. The weight including
the intersection is at most $c+1/2+(1-c)/2\le5/4$.
If disjoint, pair the single link with the largest of the three.
The two others sum to at most $2/3$, giving at most $7/6$.
Adding $B$ proves the claim.

\txt{Two distinct roots and $t=1$.}
Denote the root sets by $C$ at $u$ and $D$ at $v$. Suppose the
one outstanding two-entry list is at $v$, with sets $A,B$ of
masses $\alpha,\beta$ summing to $p_u$. This is the only possibility
up to symmetry since there are two possible roots.
Put $D\cap(A\cup B)$ in the first bin of $D$. If this weighs
at most $1/2$, keep filling by first fit into three half bins.
Otherwise leave this bin unchanged and place the remainder in
another bin. Divide $C$ into three half bins.
For indices two and three make the usual paired choices. At index one
use the alternatives
\[
 \begin{array}{c|ccc}
 &D_1&C_1\cup A&C_1\cup B\\ \hline
 \text{mass}&p_v&\alpha&\beta
 \end{array}.
\]
Each link occurs in just one index and its total marginal is preserved.
All alternatives weigh at most one, so two degrees of freedom suffice.
When only two remain, either fix $C_1$ if common, or fix the
surviving additional set, deleting its links from $D_1$.
What remains on either side weighs at most $1/2$: an oversized
$D_1$ then retains only links of the deleted alternative's additional
set. Count the first label as $v$ for $D_1$ and $u$ otherwise.
The majority label is the root. A nonroot $v$ either has one ordinary
bin plus a compatible additional set or takes $D_1$ alone before
any fixing. After fixing an additional set, its union with the
remaining first bin still fits with the heavy job. A root $v$ takes
at most $D$ and one additional set. The other vertex obeys the
ordinary bin bound.

\subsection{Three roots on a path and completion}\label{Trees-6}
In case 1 the remaining exception is $m=3,b'=1,t=0$.
There are three distinct roots $u,v,w$ in path order, with link
sets $C,D,F$. The middle vertex has one set $A$ when the root
is $u$ and one set $B$ when the root is $w$. Use the same packing
for $D$ as in Section~\ref{Trees-5}. Take lightest bins $C_1,F_1$ in the
other two packings. Use one choice per index with the three root
probabilities. The first choice is
\[
               C_1\cup A,\qquad D_1,\qquad F_1\cup B .
\]
Every alternative weighs at most $a$ since $2s\le1/3+s$ and
each lightest bin weighs at most $1/3$. Other indices use ordinary
bins. No job is duplicated between indices. Use the majority label
as root, breaking a three-way tie in favor of $v$.
If $v$ receives a bin and $u$ is root, the labels must be $u,u,v$.
Hence the only possible additional set is $A$, which fits with
the incoming edge. If the bin is the oversized first one, no
additional set is taken and its weight is at most $a$.
The argument for $w$ is identical. With no bin either additional
set alone is safe. A root gets a subset of its link set and at
most one additional set.

\txt{Finishing the rounding.}
After the stated replacements the bound on total possible increases
holds. In counting, a job present in all alternatives of a choice
is already integral. Keep it at the tree, removing it from the
probability accounting without changing its realized load. The
replacements preserve every integral decision because an incident
job used with probability one appears in every relevant alternative
of its index, or was fixed explicitly. In particular at the middle
vertex in the three-root case any such job is in $D_1,A,B$.

If the dimension is positive, dropping rows with $b\le a$ leaves
strictly fewer rows than degrees of freedom. Move along a nonzero
null vector preserving each remaining load and every defining
equality until a positive mass reaches zero. The move is bounded
because the masses lie in $[0,1]$. Repeat. Each tree is split only
once and lists only shrink, so the number of moves is polynomial.
For bit complexity use an integral null direction obtained by
clearing denominators and taking minors. Its bit length is polynomial
independently of the current masses. The common denominator grows
by at most a factor equal to one nonzero direction coordinate per
move. The final assignment proves Theorem~\ref{Trees:main}.

\subsection{An algorithm for unrestricted inputs}\label{Trees-7}
\txt{Computing the lists.}
Let $0<\epsilon\le1$, $\eta=\epsilon/12$ and
$\gamma=\eta/(|E|+1)$. Use actual heavy weights. Build a layered
knapsack network for the links at each root entry location
or additional list. Use one layer per link, storing the total of
the selected weights rounded down individually in units of $\gamma$.
Allow totals up to the floor of the original residual capacity
divided by $\gamma$. If the three smallest links exceed one in
total and this test is used, also limit the count to two.
Route each list mass through its network, count inclusion by the
flow on take arcs and keep actual weights at outside rows.
Any solution at one gives feasible flows. Path decomposition
gives polynomial lists with weights exceeding the stated capacities
by at most $\eta$.

For the proof divide all weights by $H=1+6\eta$ but retain
the classification, tree directions and lists. Additional sets have
scaled weights at most $(s_v+\eta)/H\le1/2$ and fit with their
original heavy edge after scaling. This bound is at most $1/6$
when $s_v\le1/6$ and at most $s_v$ otherwise. Thus every numerical
bound used above holds with $s_v$ replaced by
$\max(s_v,1/6)$, which does not increase $a$. The four and five
link tests retain their counts, and the two-job test was enforced.
The proof uses no heavy lower bound after forming the lists.
Scaling back costs at most $(5/3)6\eta\le\epsilon$.

\txt{Branching for arbitrary graphs.}
A unicyclic heavy component has exactly two cycle directions
and all other heavy edges point away from the cycle.
Enumerate its two possible directions, or one if both give
the same loads, and move all its vertices outside with heavy
loads fixed. Reject components with more edges than vertices.
For each remaining tree choose between fixing its root explicitly
or keeping its root open. Choose a collection of trees to fix
that includes every tree violating the chosen theorem and covers
all light edges between or within the remaining original trees.
Use one branch per root of every fixed tree. Fixed trees are
outside vertices with fixed heavy loads. Every strong solution
survives in one branch. If $q$ cycles require enumeration and
$\mathcal F$ is the collection fixed, the number of trials is
\[
                 2^q\prod_{D\in\mathcal F}|V(D)|.
\]
This applies to arbitrary graphs. The bound can be exponential.

\paragraph{Funding.} Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) -- Project number 453769249, Fine-grained complexity and algorithms for scheduling and packing.

\paragraph{Use of AI.} The author developed these results in collaboration with ChatGPT. AI assistance included exploring proof strategies, checking inequalities and examples, and preparing the exposition. These checks do not constitute independent verification. The results are presented for review.

\end{document}